\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\pr}{\operatorname{proj}}
\newcommand{\rest}{\mathbin{\upharpoonright}}
\newcommand{\indic}{\mathbf{1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}

\newcommand{\Sph}{\mathbb S}
\newcommand{\Vol}{\operatorname{vol}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}

\newcommand{\cI}{\mathcal I}

\newcommand{\program}{\texttt{sausage4\_short\_verify.py}}

\title{Finite Local Balance and the Strong Sausage Conjecture in Dimension Four and in High Dimensions}
\author{Zihan Liu\\Capital Normal University}
\date{28 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We establish finite local balance for Euclidean ball packings in
dimension four and in all dimensions $d\ge280$. Within this
framework, we give a computer-assisted proof of the full strong
sausage conjecture in these dimensions, for every finite number
of balls and every positive parameter. By adapting the spherical
flux method developed in our earlier work \cite{LiuS}, we establish
a local chain bound for truncated Voronoi cells. This yields a new,
fully analytic proof of the ordinary sausage conjecture in every
dimension $d\ge5$.

\medskip
\noindent\textbf{2020 Mathematics Subject Classification.} Primary 52C17. Secondary 52A40.

\noindent\textbf{Keywords.} Finite sphere packings, local balance, parallel volume,
Voronoi cells, strong sausage conjecture.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}
For $d\ge2$, let $X\subset\R^d$ consist of $n\ge1$ sites at mutual
distances at least one. Write $K=\conv X$, $B$ for the closed unit
ball, $B_u(p)=p+uB$, and $\kappa_i$ for the volume of the unit
$i$-ball, with $\kappa_0=1$. For $v>0$ put
\[
 K_v=K+vB,\quad W(v)=|K_v|,\quad A_v=\kappa_{d-1}v^{d-1},
 \quad L_n(v)=(n-1)A_v+\kappa_d v^d .
\]
Here $|\cdot|$ denotes volume and $K_0=K$. A straight unit chain
has collinear sites with consecutive gaps one. Its parallel volume is
$L_n(v)$. Let $\rho=\rho_d$ be the supremum of the upper number
densities of unit-separated sets in expanding cubes. Define
\begin{equation}\label{scale}
 r=\left(\frac{1}{\rho\kappa_{d-1}}\right)^{\frac{1}{d-1}},
 \quad A=A_r=\frac{1}{\rho},\qquad V=\kappa_d r^d,\qquad k=\frac{V}{A}.
\end{equation}
Thus $\lim_{n\to\infty}\frac{n}{L_n(r)}=\rho$.

\pdfbookmark[2]{Theorem A. Finite local balance}{bookmark-a}
\begin{mainthm}[Finite local balance]\label{thm:balance}
Let $d\ge280$ and $n\ge2$. Fix a diameter segment of $K$.
For some subset $\mathcal J$ of its two endpoints there exist pairwise
disjoint measurable sets $E_p$, $p\in X$, such that
\begin{equation}\label{quota}
 E_p\subset K_r\cap B_{R_d}(p),\qquad
 |E_p|=\begin{cases}
 A & p\notin\mathcal J,\\
 \displaystyle\frac{A+V}{2} & p\in\mathcal J.
 \end{cases}
\end{equation}
One may take $R_d=1000d+26$ for $d\ge500$, $R_d=3\cdot10^{26}$
for $300\le d<500$ and $R_d=3\cdot10^{34}$ for $280\le d<300$.
In particular $\sum_p|E_p|\ge L_n(r)$. Both endpoint corrections
are necessary for a straight unit chain.
\end{mainthm}

Locality refers to the support of the allocation. The choice of
the regions can depend on the entire set $X$.

\pdfbookmark[2]{Theorem B. Finite local balance in dimension four}{bookmark-b}
\begin{mainthm}[Finite local balance in dimension four]\label{four:balance}
Let $d=4$ and put
\[
 U=X+\frac{1}{\sqrt2}B,\qquad
 w(l)=\left(\frac{(\sqrt2-l)_+}{\sqrt2-1}\right)^3,\qquad
 m_p=\sum_{q\ne p}w(|q-p|).
\]
Then $m_p\le24$ and, with the nonnegative sector scores $\gamma_C$
of \eqref{four:bal},
\[
 2|U|-n\ge\frac{1}{48}\sum_{p\in X}(24-m_p)+\sum_C\gamma_C.
\]
At $r_*=(\frac{3}{8\pi})^{\frac{1}{3}}$ one has
\[
 2W(r_*)\ge n-1+\pi^2r_*^4,
\]
with equality on a straight unit chain. For $n\ge4$ the site
contributions $Q_p$ in \eqref{four:main} at $r_*$ can all be taken
nonnegative.
\end{mainthm}

The sector bound in Theorem~\ref{four:balance} follows from
Li~\cite[Propositions 2.1, 3.1, 4.1 and 5.1, and Section 4]{Li}.
Appendix~\ref{app:four} gives the proofs of Theorems~\ref{four:balance}
and~\ref{four:th}.

For the strong sausage problem the relevant finite radius $r_n$ is defined by
$L_n(r_n)=\frac{n}{\rho}$. In the dimensions of Theorem~\ref{thm:balance}
one has $r_n>r$. Theorems~\ref{thm:balance} and~\ref{thm:sausage} share geometric
estimates. The volume bound at $r$ alone does not settle the
comparison at $r_n$.

\pdfbookmark[2]{Theorem C. Strong sausage inequality}{bookmark-c}
\begin{mainthm}[Strong sausage inequality]\label{thm:sausage}
Suppose $d\ge280$. For every $n\ge1$ and every $v>0$,
\begin{equation}\label{alt}
 W(v)\ge L_n(v)\qquad\text{or}\qquad W(v)>\frac{n}{\rho} .
\end{equation}
For $0<v\le r_n$, the first inequality holds, with equality
exactly for straight unit chains. For $v>r_n$ one has
\[
 W(v)\ge\frac{n}{\rho}+\kappa_d(v^d-r_n^d).
\]
\end{mainthm}

\pdfbookmark[2]{Theorem D. Strong sausage inequality in dimension four}{bookmark-d}
\begin{mainthm}[Strong sausage inequality in dimension four]\label{four:th}
Let $d=4$. For every $n\ge1$ and every $v>0$ one has
\[
 \qquad W(v)\ge L_n(v)\quad\text{or}\quad W(v)>\frac{n}{2}.\qquad
\]
Equality holds in the first inequality for every straight unit chain.
\end{mainthm}

\subsection{An analytic local inequality}
For any $p\in X$ let $H_p$ be its closed Voronoi cell in $X$.
With $\mu$ the uniform probability measure on $S^{d-1}$ put
\[
 N_p=\mu\{u:u\cdot(x-p)\le0\text{ for all }x\in X\}.
\]
Almost every linear functional has a unique maximizing site, so
$\sum_pN_p=1$. To state the radius range, take $\lambda$ uniform
on the simplex $\lambda_i\ge0$, $\sum_{i=1}^d\lambda_i=1$, and put
\begin{equation}\label{defs}
 \begin{aligned}
 t_i&=\frac{i}{2(i+1)},&
 T_d&=\sum_{i,j=1}^d t_{\min(i,j)}\lambda_i\lambda_j,\\
 \mathcal R_d&=\frac{\kappa_d}{\mathbb E T_d^{-\frac{d}{2}}},&
 s_d&=\left(\frac{\mathcal R_d}{\kappa_{d-1}}\right)^{\frac{1}{d-1}} .
 \end{aligned}
\end{equation}
The simplex density of Rogers \cite{Rogers} is
$\frac{\kappa_d}{2^d\mathcal R_d}$. At a variable radius $v$ let
$a=A_v$, $b=\kappa_d v^d$ and $R=\sqrt{\frac{1}{4}+v^2}$.

\begin{mainthm}[Local chain bound]\label{thm:chain}
\pdfbookmark[3]{Theorem E. Local chain bound}{bookmark-e}%
For $d\ge4$ and $0<v\le s_d$ one has
\begin{equation}\label{chainquota}
 |H_p\cap K_v\cap B_R(p)|\ \ge\ a(1-N_p)+bN_p\qquad(p\in X).
\end{equation}
Consequently $W(v)\ge L_n(v)$. For $0<v<s_d$, equality in this
last inequality holds exactly for straight unit chains.
One has $s_4>0.48$ and $s_d>0.501$ for all $d\ge5$.
\end{mainthm}

Theorem~\ref{thm:chain} divides the total correction $a-b$ among
the sites according to their outer angles. Theorem~\ref{thm:balance}
uses the volume $A$ fixed by the infinite packing problem and permits
corrections only at two specified sites. The analytic proof of
Theorem~\ref{thm:chain} uses neither this allocation nor the
numerical certificates.

\begin{cor}[Ordinary sausage inequality]\label{ordinary}
If $d\ge5$ and $C$ is a set of $n$ points at mutual distances at
least two, then
\[
 |\conv C+B|\ge 2(n-1)\kappa_{d-1}+\kappa_d.
\]
Equality holds precisely for collinear centers with consecutive
gaps two, including a singleton.
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:chain} to $X=\frac{1}{2} C$ at
$v=\frac{1}{2}<s_d$ and multiply both volumes by $2^d$.
\end{proof}

\subsection{All radii in dimensions four through 279}
The next two results concern \eqref{alt} for a given configuration.
They do not require knowledge of the value of $\rho_d$.
\pdfbookmark[3]{Theorem F. Geometric restrictions}{bookmark-f}
\begin{mainthm}[All radii under geometric restrictions]\label{thmb}
For $4\le d\le279$ set
\[
 m_d=\begin{cases}d-1& (4\le d\le9),\\
 \lfloor\frac{2d}{3}\rfloor &(10\le d\le279).\end{cases}
\]
Then \eqref{alt} holds for every $v>0$ under any one
of the following hypotheses.
\begin{enumerate}
\item $\dim K\le m_d$. This includes every $n\le m_d+1$.
\item There is an orthogonal projection to an $m_d$-space under
which every distinct pair of sites has projected distance at least
$0.99995$. In particular it suffices that the projection onto the
orthogonal complement have diameter at most $0.0099$.
\item $10\le d\le279$ and for every $p\in X$ the sites of
$X\cap(p+\sqrt5 B)$ lie in an affine $m_d$-space, which may depend on $p$.
\item For every $x$ at distance less than $\frac{\sqrt5}{2}$ from $X$,
the sites nearest to $x$ have affine dimension at most
$\max\{1,\lfloor\frac{d}{8}\rfloor\}$.
\end{enumerate}
\end{mainthm}
The fourth condition is strengthened in Section~\ref{sec:nearest}.
All these conclusions use explicit packings only as lower bounds on
$\rho_d$. The rational calculations for this theorem are in
\texttt{verify\_flux.py}. Theorem~\ref{thm:chain} is independent of them.
The finite tests reach dimension 279, immediately below the range of
Theorem~\ref{thm:sausage}.

\pdfbookmark[3]{Theorem G. Local counts}{bookmark-g}
\begin{mainthm}[All radii with a local bound on the number of sites]\label{thmc}
Suppose each site has at most $M$ other sites at distance less
than $\sqrt5$. Then \eqref{alt} holds at every positive
radius for the following values of $M$.
\[
\begin{array}{c|rrrrrr|cc}
d&4&5&6&7&8&9&36\text{--}59&60\text{--}279\\ \hline
M&4&6&7&12&18&16&2^{\frac{d}{7}}&1.143^d
\end{array}
\]
In particular no geometric condition is needed if $n\le M+1$.
\end{mainthm}
Sections~\ref{sec:annulus} and \ref{sec:sparse} give smaller
distance cutoffs. The two estimates are independent. For $60\le d\le279$, Proposition~\ref{visibility} gives
a stronger criterion in terms of the visible spherical area.

For arbitrary configurations in dimensions five through 279 the
all-radius problem remains open in this paper.

\subsection{A measure formulation of the balance}
Suppose $d\ge280$ and $n\ge2$. Let $\lambda$ be Lebesgue measure, $\delta_p$ the unit mass at $p$
and $\mu_X=\sum_{p\in X}\delta_p$. Theorem~\ref{thm:balance} gives
a signed measure of total mass zero for each site. Indeed, put
\[
 c_p=\frac{1-k}{2}\indic_{\mathcal J}(p),\qquad
 \nu_p=(1-c_p)\delta_p-\rho\,\lambda\rest E_p,\qquad
 \Delta_X=\rho\,\lambda\rest\left(K_r\setminus\bigcup_{p\in X}E_p\right).
\]
Then $\Delta_X\ge0$ and
\begin{equation}\label{marked}
 \mu_X-\rho\,\lambda\rest K_r+\Delta_X
 =\sum_{p\in X}\nu_p+\frac{1-k}{2}\sum_{p\in\mathcal J}\delta_p,
 \qquad \nu_p(\R^d)=0 .
\end{equation}
Each $\nu_p$ is supported in $B_{R_d}(p)$ and has total
variation $2(1-c_p)$. For a measurable set $G$ one has
$|\nu_p(G)|\le1-c_p$, and $\nu_p(G)$ vanishes unless the supporting
ball meets both $G$ and its complement. The separate endpoint
corrections have total mass at most $1-k$.

\subsection{Relation to earlier work}
Betke, Henk and Wills introduced the parametric density for finite
packings \cite{BHW}. For balls of radius $\frac{1}{2}$ the parameter
of \cite{BHW,HW} is $2v$, the finite density is
$\frac{n\kappa_d}{2^d W(v)}$, and the optimal infinite packing density
is $\frac{\rho\kappa_d}{2^d}$. In this convention \eqref{alt} gives
the alternative in \cite[Conjecture 3.5]{HW}, including strictness
after taking the supremum over $X$ of cardinality $n$.
Betke, Henk and Wills \cite[Theorem 1.1]{BHW2} proved optimality of
chains for each fixed parameter below $\sqrt2$ in sufficiently high
dimension. At parameter one, Betke and Henk \cite{BH} proved the
ordinary sausage conjecture for $d\ge42$, and Chun and Henk
\cite[Part II]{Chun} lowered this threshold to $d\ge40$.
Stolzenberg \cite{St} proves the ordinary sausage conjecture
at parameter one for all $d\ge5$ by a Voronoi cell inequality.

The three-dimensional finite local balance of Liu
\cite[Proposition 2.1 and Sections 8--10]{LiuK} represents the
discrepancy between a point measure and the optimal volume density
by local signed terms and a nonnegative loss measure. Its applications
include an Oler inequality and a quantitative form of the strong
Kepler conjecture \cite[Theorems 1.1 and 1.2]{LiuK}.
Liu \cite[Proposition 2.1]{LiuS} gives both scalar and marked forms
of that balance and applies them to the linear Oler remainder and
the three-dimensional strong sausage problem
\cite[Theorems A and B]{LiuS}. The finite crossing in
\cite[Section 7]{LiuS} also explains the role of the coefficient of
the first intrinsic volume in a sharp chain bound.

Eriksson \cite[Theorem 1]{ErikssonD4} proves the finite strong
sausage alternative for finite subsets of the four-dimensional
checkerboard lattice. In our unit-separation normalization, his
result applies to subsets of $D_4/\sqrt2$.

In \eqref{marked} the signed terms correspond directly to sites.
The reference volume is restricted to $K_r$, and the only permitted
point deficits are explicit endpoint terms. The three-dimensional
balance in \cite{LiuK,LiuS} also provides a local rule for its marks
and estimates the loss on exposed surface patches. Those features
are not assumed here. The spherical argument in
Sections~\ref{sec:sph}--\ref{sec:rog} adapts the flux method
of \cite{LiuS}.
In place of a sharp bound on the density, we compare the flat
parts of the cells with the orthoschemes of Rogers \cite{Rogers}.

\subsection{Outline of the proofs}
For $d\ge280$ call a ball of radius $2.15$ \emph{crowded} if it
contains at least $M$ sites of $X$, where
\[
 M=\begin{cases}
 \lceil 1.09^d\rceil&d\ge300,\\
 \lceil 1.094^d\rceil&280\le d<300.
 \end{cases}
\]
A site $p$ is a crowded center if $B_{2.15}(p)$ is crowded.
The threshold here is independent of the counting bound in
Theorem~\ref{thmc}. The presence of a crowded ball determines
which radius we use for the comparison. In the absence of a crowded
ball we can compare individual cells with those of the chain
up to radius one. A single crowded ball suffices for the strict
inequality $W(r)>nA$. Either conclusion settles the comparison
at the finite crossing $r_n$.

For Theorem~\ref{thm:balance} we need a stronger form of control
at $r$. Each subset of sites must have enough volume within a
uniform distance. We first reserve pieces of individual cells.
For the remaining sites we integrate a volume comparison in
moving balls and apply a finite flow argument. For $d\ge500$ the
support radius grows linearly with $d$. For $280\le d<500$ we
apply the whole-space estimate to the hull of sites in a ball
whose radius is selected by a simultaneous growth estimate for
four measures. The polynomial weight in Section~\ref{sec:weighted280}
improves the comparison along normal rays.

The proof of Theorem~\ref{thm:chain} starts with the cell
of one site. Its boundary inside a truncating ball contains flat
facets. We estimate the contribution in the remaining directions
by integrating a vector field on the sphere. Selected cones over the flat facets
compensate for the boundary flux. A subdivision
into simplices then gives the stated range of radii. For
Theorems~\ref{thmb} and~\ref{thmc} we use additional information
on the geometry of the sites to reach the finite crossing.

\begin{center}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Sections & Argument & Page\\
\midrule
\ref{sec:tools}--\ref{sec:window} & Parallel volumes, allocation, cells and multiplicity & \pageref{sec:tools}\\
\ref{sec:slow}--\ref{sec:balance} & Normal rays and allocation for $d\ge500$ & \pageref{sec:slow}\\
\ref{sec:finite}--\ref{sec:weighted280} & Binomial comparison and allocation for $280\le d<500$ & \pageref{sec:finite}\\
\ref{sec:strong} & Strong inequality and limiting parameters & \pageref{sec:strong}\\
\ref{sec:sph}--\ref{sec:rog} & Spherical flux and the ordinary inequality & \pageref{sec:sph}\\
\ref{sec:transfer}--\ref{sec:sparse} & Geometric conditions for all radii & \pageref{sec:transfer}\\
\ref{sec:obstruction}--\ref{sec:checks} & Remaining deficits and numerical verification & \pageref{sec:obstruction}\\
\ref{app:four} & Finite local balance and the strong inequality in dimension four & \pageref{app:four}\\
\bottomrule
\end{tabular}
\end{center}

\section{Volume and allocation preliminaries}\label{sec:tools}

All terminating decimals
in the inequalities denote exact rational numbers. We use the
Brunn--Minkowski inequality and the Steiner convention for intrinsic
volumes \cite[Chapters 4--7]{Schneider},
\begin{equation}\label{steiner}
 W(v)=\sum_{i=0}^d\kappa_{d-i}V_i(K)v^{d-i},\qquad V_0(K)=1 .
\end{equation}
In particular all coefficients are nonnegative, including for a
lower-dimensional hull. For $0<t<r$,
\begin{equation}\label{shell}
 W(t)-W(0)\le\frac{t}{r}[W(r)-W(0)] .
\end{equation}

\subsection{Reduction to the finite crossing}
Subtracting the contribution of the chain in \eqref{steiner} gives
\begin{equation}\label{normalized}
 \frac{W(v)-L_n(v)}{A_v}
 =\sum_{i=1}^{d}\frac{\kappa_{d-i} V_i(K)}
                       {\kappa_{d-1}v^{i-1}}-(n-1).
\end{equation}
This is nonincreasing, and strictly decreasing if $\dim K\ge2$,
since then $V_2(K)>0$. Moreover, for $v>t>0$ one has
\begin{equation}\label{growth}
 W(v)\ge W(t)+\kappa_d(v^d-t^d).
\end{equation}
Consequently \eqref{alt} holds for all $v>0$ if and only if
$W(r_n)\ge L_n(r_n)$. Necessity follows by taking $v=r_n$,
and sufficiency follows by using \eqref{normalized} below the
crossing and \eqref{growth} above it. More generally, if
$0<h_d\le\rho_d$ and a test radius $T$ satisfies
$h_d L_n(T)\ge n$, then $T\ge r_n$. It suffices to prove
$W(T)\ge L_n(T)$.

\subsection{Allocating a prescribed volume to each site}
\begin{lemma}[Volume allocation]\label{flow}
Let $I$ be finite. For each $p\in I$ let $F_p$ be a bounded measurable
set and $a_p\ge0$. Let $0\le w\le1$ be measurable.
There are disjoint measurable sets $E_p\subset F_p$ with
$|E_p|=a_p$ whenever
\begin{equation}\label{cut}
 \sum_{p\in Y} a_p\le\int_{\bigcup_{p\in Y} F_p}w(x)\dd x
 \qquad (Y\subseteq I).
\end{equation}
If $w$ is constant on each part of a finite measurable partition,
the total volume assigned in each part can be bounded by the
integral of $w$ there.
\end{lemma}
\begin{proof}
Partition $\bigcup F_p$ by membership in the $F_p$ and refine by
the given partition when applicable. Connect a source to the
indices with capacities $a_p$, each index to the parts it contains
with capacity greater than $\sum a_p$, and each part $Q$ to the
sink with capacity $\int_Q w$. The cut conditions for saturating
all the source edges are precisely \eqref{cut}. Apply the max-flow
min-cut theorem \cite{FF}. The outgoing flow from each part is
at most its volume. Nonatomicity of Lebesgue measure permits the
assigned volumes to be cut out disjointly within the part.
\end{proof}

\begin{lemma}[Replacement]\label{torus}
For every finite unit-separated set $Z\subset\R^d$,
\[
 \#Z\le\rho\,|Z+B|,\qquad \rho\kappa_d\ge1.
\]
Consequently, for any $Y\subseteq X$ there are measures $\mu_p$ of
mass $A$ supported in $p+B$, $p\in Y$, with
$\mu=\sum_{p\in Y}\mu_p\le\lambda$.
\end{lemma}
\begin{proof}
We use a torus version of the averaging argument discussed in
\cite[discussion of Theorem 6.1]{HW}. Choose a cubic flat torus large enough that
$Z+B$ embeds isometrically. A maximum cardinality unit-separated
set on the torus has number density at most $\rho$ by periodic
lifting. Its unit balls cover the torus, proving the second bound.
Translate this set uniformly on the torus. Delete the sites in
$Z+B$ and insert $Z$. The new configuration is unit separated,
so at least $\#Z$ sites were deleted. The expected number deleted
is at most $\rho|Z+B|$. Apply the resulting inequality to all
subsets of $Y$, and use Lemma~\ref{flow} with $F_p=p+B$, $a_p=A$
and $w=1$. Restricting Lebesgue measure to the resulting sets
gives the measures.
\end{proof}

\subsection{Normal coordinates and the ratio of ball volumes}
Let $y=\pr_K x$ be the nearest point of $K$ to $x\notin K$.
The point $y$ belongs to the relative interior of a unique face
of codimension $m\ge1$ in $\R^d$, with $K$ itself counted as a face.
Over such a face, points exterior to $K$ are uniquely parametrized
by $y+u\omega$, where $u>0$ and $\omega$ is a unit vector of the
outer normal cone. By polar coordinates in the normal space the radial
factor of volume is $u^{m-1}\dd u$. In particular the fraction of
a ray's volume for $0<u\le r$ lying in $0<u\le t$ is
$(\frac{t}{r})^m\le\frac{t}{r}$ for $0<t<r$. These formulas hold also
for lower-dimensional polytopes.

The ball volume recurrence and log convexity of the gamma function
give \begin{equation}\label{range}
\sqrt{\frac{2\pi}{d+1}}\le\frac{\kappa_d}{\kappa_{d-1}}
\le\sqrt{\frac{2\pi}{d}}. \end{equation}
For the upper bound use $\Gamma(x+\frac{1}{2})^2\le
\Gamma(x)\Gamma(x+1)$ at $x=\frac{d}{2}$. For the lower bound apply
the upper bound in dimension $d+1$ and the recurrence.
For $d\ge280$ this gives $A\le\kappa_d<\kappa_{d-1}$ by Lemma~\ref{torus}, so $r<1$,
$k=r\frac{\kappa_d}{\kappa_{d-1}}<1$.

Sections~\ref{sec:cells}--\ref{sec:local300} treat $d\ge300$
unless otherwise stated. Their general formulas for normal
coordinates, allocation and multiplicity will also be used in
Section~\ref{sec:weighted280}.

\section{Individual Voronoi cells}\label{sec:cells}

Fix a diameter segment $ab$ of $K$, where $n\ge2$, and assume $d\ge300$.
The endpoints belong to $X$, since a diameter endpoint is extreme by strict convexity of squared distance. Recall $M=\lceil1.09^d\rceil$ for the crowding threshold at radius $2.15$.
Call a site other than $a,b$ \emph{wide} if it sees two other sites
under an angle in $[\frac{\pi}{3},\pi-0.225]$, and \emph{narrow}
otherwise. We treat the endpoints separately. Let $H_p$ denote
the closed Voronoi cell of $p$ for $X$.

\begin{lemma}\label{newcells}
For $0<v\le1$ put $J_p=|H_p\cap K_v\cap B_{1.4}(p)|$.
\begin{enumerate}
\item At a narrow site, $J_p\ge A_v$, strictly if $p$ is a vertex of $K$.
The projections of the narrow sites and the two endpoints onto $ab$
are pairwise separated by at least $\frac{1}{2}$.
\item If $\#(X\cap B_{2.15}(p))<M$, then at a wide site
$J_p>1.08 A_v$, and at an endpoint
$J_p\ge\frac{1}{2}(A_v+\kappa_d v^d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Translate $p$ to the origin. The gamma ratio estimates give
$\frac{\kappa_{d-2}}{\kappa_{d-1}}>6.89$ and
$\frac{\kappa_d}{\kappa_{d-1}}<0.145$.

\smallskip
A site at distance $\ell$ in direction
$u$ imposes $x\cdot u\le\frac{\ell}{2}$. In any class of rays of angular diameter below $\omega=0.45$, choose a
nearest site. Every other site in that class, at distance $\ell$
and making angle $\xi$ with the chosen site at distance $a$,
satisfies $\ell\ge2\cos\xi$. In fact $1\le a\le\ell$ and convexity
in $a$ gives
\[
 1\le\ell^2+a^2-2a\ell\cos\xi
 \le\max\{\ell^2+1-2\ell\cos\xi,\,2\ell^2(1-\cos\xi)\}.
\]
If $\ell<2\cos\xi$, the first term is less than one, and the
second is at most $8(1-\cos\omega)<1$.

\smallskip
\noindent\emph{One class.}
If all rays form such a class, then for the chosen direction $u$, take the union
\[
 \left(\left[0,\frac{1}{2}\right]u+v(B\cap u^\perp)\right)
 \ \cup\ \{x\in vB:x\cdot u\le0\}.
\]
It lies in $K_v\cap B_{1.4}(0)$, satisfies the nearest constraint,
and has volume $\frac{1}{2}(A_v+\kappa_d v^d)$. In a different direction of the
class the half-ball has support at most $v\sin\xi$. The cylinder
has support $\frac{1}{2}\cos\xi+v\sin\xi\le\cos\xi\le\frac{\ell}{2}$
since $\tan\omega<\frac{1}{2}$. Thus both pieces are in $H_p$.

\smallskip
\noindent\emph{Narrow sites.}
The angle between $a$ and $b$ at a narrow site is at least
$\frac{\pi}{3}$ since $ab$ is a longest side, so it exceeds
$\pi-0.225$. Every ray to another site makes an angle at least
$\frac{\pi}{3}$ with at least one of these two rays, hence greater
than $\pi-0.225$ with that ray. The two resulting classes have
angles below $0.45$ within classes and above $\pi-0.225$ across
classes, the latter by the exclusion of the wide interval.
The line from $p$ to $a$ is within angle $0.225$ of $ab$, and all
joining lines from $p$ are within $0.45$ of this line, with angles
taken without orientation. Thus each relevant projection has length
at least $\cos(0.675)>\frac{1}{2}$.

Choose orthonormal vectors $e,f$ in the plane of the two nearest directions, extending their span if they are opposite.
Write the nearest directions in the classes as
$u_\pm=\pm\cos h\,e+\sin h\,f$ with $2h=\gamma\le0.225$ (take any $f\perp e$ when $h=0$).
With $c=\frac{1}{2}-0.56\gamma$ take
\[
 Q=[-c,c]e+\left[\frac{1}{2}\tan h,\sin h\right]f
       +v(B\cap e^\perp).
\]
Its rectangular base is in the triangle with vertices $0,u_+,u_-$,
since $|x|\le c$ implies $|x|\tan h\le\frac{1}{2}\tan h$
and $c\le\cos h$. Also $Q\subset K_v\cap B_{1.4}(0)$ since
$\frac{1}{4}+(1+h)^2<1.4^2$.
In the two nearest directions its support is at most
$c+(1+h)h\le\frac{1}{2}$. Every other site has distance at least
$2\cos(0.45)$ by the same-class distance estimate above.
Its direction is within $0.225+h$ of one of the two axial
directions $\pm e$, by comparison with the opposite class.
The support in this direction is at most
\[
 \frac{1}{2}+(1+h)(0.225+h)<\cos(0.45).
\]
Consequently $Q\subset H_p$. The length of the base in direction $f$ is at least $0.23\gamma$ since
\[
 \sin h-\frac{1}{2}\tan h
 \ge h\left(1-\frac{h^2}{6}\right)\left(1-\frac{1}{2-h^2}\right)
 \ge0.46h.
\]
Adding that segment to the transverse disk adds its length times
$\kappa_{d-2}v^{d-2}$. Thus
\[
 \frac{|Q|}{A_v}\ge
 (1-1.12\gamma)(1+6.89\cdot0.23\gamma)\ge1 .
\]
The last quadratic is concave and exceeds one at $0.225$.
At a vertex $\gamma>0$, giving strictness.

\smallskip
\noindent\emph{Cutting a disk.}
For $0<h<1$, the fraction of an $m$-dimensional unit ball
in a cap starting at height $h$, where $m=d-2$ or $d-1$, is at most
\[
 C_d(h)=\frac{(1-h^2)^{\frac{d-1}{2}}}{h\sqrt{6.28(d-1)}}.
\]
Indeed multiply the slice integrand on $[h,1]$ by $\frac{t}{h}\ge1$
and use $\frac{\kappa_{m-1}}{\kappa_m}\le\sqrt{\frac{m+1}{2\pi}}$.
For a disk of radius at most one in a linear subspace $F^\perp$
translated by $y\in F$, $|y|\le s$, a site $\ell u$ with $|u|=1$
can cut the disk only if $\ell\le2\sqrt{1+s^2}$.
If $\ell>2s$, the cut fraction is at most
$C_d(\sqrt{\frac{\ell^2}{4}-s^2})$, taken to be zero for
arguments at least one. In fact, for a removed point $y+z$,
Cauchy--Schwarz gives
$\frac{\ell}{2}<(y+z)\cdot u\le
\sqrt{s^2+(z\cdot e)_+^2}$, where $e$ is the unit direction of the
$F^\perp$ component of $u$. A vanishing component makes no cut.

\smallskip
\noindent\emph{Many short directions.}
Assume now that $p$ does not center a crowded ball. If at least
$26$ other sites are within distance $1.2$, choose $26$ such directions
$u_i$. Their mutual angles $\xi$ satisfy
$\tan(\frac{\xi}{2})\ge\frac{1}{\sqrt{4.76}}$ for $\xi<\pi$.
Indeed the cosine bound
$\frac{x^2+y^2-1}{2xy}$ increases in both radii on $[1,1.2]^2$.
Use the cylinders
\[
 x=t u_i+z,\qquad 0.20\le t\le0.33,\qquad
 z\perp u_i,\quad |z|\le v .
\]
They lie in $K_v\cap B_{1.4}(0)$. Keep only points of $H_p$
where $x\cdot u_i$ is maximal among the $26$ scalar products.
These parts are disjoint up to ties on null sets.
Failure against another direction removes at most a cap starting
at $t\tan(\frac{\xi}{2})$ in the transverse disk, with no loss
for opposite rays.
Since $2\sqrt{1+0.33^2}<2.15$, let $t_i=0.20+0.002i$ for
$0\le i\le65$. For $t_i\le t\le t_{i+1}$ the lost fraction
is bounded by
\[
 B_i=25 C_d\left(\frac{t_i}{\sqrt{4.76}}\right)
      +1.09^d C_d\left(\sqrt{0.25-t_{i+1}^2}\right).
\]
We have
\[
 \frac{J_p}{A_v}\ge26\cdot0.002\sum_{i=0}^{64}(1-B_i)_+>1.08 .
\]
For the last arithmetic check, use the dimension ranges
$[300,320]$, $[320,360]$ and $[360,\infty)$.
In $m^d C_d(h)$ evaluate the denominator at the left endpoint
and the factor $[m^2(1-h^2)]^{\frac{d-1}{2}}$ at the endpoint
giving the larger value. On an unbounded range use zero for the entire retained fraction
of a slab if any loss bound there is unbounded. Squaring the resulting terms gives
rational numbers, so integer square roots give the required bounds.

\smallskip
\noindent\emph{Few short directions.}
Suppose there are at most $25$ other sites within distance $1.2$.
At a wide site take a witnessing pair $u_1,u_2$ of unit directions.
At an endpoint, if all angles are below $0.45$, the one-class
construction above gives the claimed bound. Otherwise choose two rays making
an angle in $[0.45,\pi-0.225]$. If the initial pair makes an angle
above $\pi-0.225$, one ray makes an angle above $0.45$ and at most
$\frac{\pi}{2}$ with the diameter ray, so such a choice exists.
Let $\phi$ denote the chosen angle, $F$ the plane of the rays,
$s=0.43$, and $T=\operatorname{conv}\{0,u_1,u_2\}$. Use the prism
\[
 (T\cap sB)+v(B\cap F^\perp)
\]
and, along each edge from $0$, the part of the outer half-cylinder
\[
 x=t u_i+z w_i+Z,\quad
 z\ge0,\quad t\ge0,\quad t^2+z^2\le s^2,\quad
 Z\in F^\perp,\quad z^2+|Z|^2\le v^2,
\]
where $w_i$ is the outward unit normal to the edge in $F$.
Their planar projections have disjoint interiors.
All three pieces lie in $K_v\cap B_{1.4}(0)$, and their planar
coordinates have norm at most $s$.

Only sites at distance below $2.18$ can cut these pieces.
There are at most $5.36^d$ such sites by packing disjoint balls
of radius $\frac{1}{2}$. Splitting at distances $1.2$ and $2.15$,
the total loss fraction on each disk parallel to $F^\perp$ is at most
\[
 25 C_d\left(\sqrt{0.25-s^2}\right)
 +1.09^d C_d\left(\sqrt{0.36-s^2}\right)
 +5.36^d C_d\left(\sqrt{1.075^2-s^2}\right)<0.004 .
\]
Before cutting, the half-cylinders together supply at least
$(s-\frac{1}{s(d+1)})A_v$, since the available length
$\sqrt{(s^2-z^2)_+}$ is at least $s-\frac{z^2}{s}$ and the
mean of $z^2$ in a $(d-1)$-ball of radius $v$ is $\frac{v^2}{d+1}$.

Finally put $\psi=\frac{\phi}{2}$ and let $I(\psi)$ be the area of
$T\cap sB$. For $\cos\psi\ge s$ we have $I=s^2\psi$.
Otherwise subtract the circular segment beyond the chord to get
\[
 I=s^2\left[\psi-\arccos\left(\frac{\cos\psi}{s}\right)\right]
   +\cos\psi\sqrt{s^2-\cos^2\psi}.
\]
On the latter interval $I'=s^2-2\sin\psi\sqrt{s^2-\cos^2\psi}$
is decreasing. Hence the minimum occurs at an endpoint of the
allowed range. At the largest angle
put $h=0.1125$ and $y=\sin h$. Then
\[
 I\ge y(s+\sqrt{s^2-y^2})-s^2h
 >0.1122\cdot0.845-s^2h>0.074
\]
by $\arcsin x\ge x$. Hence at an endpoint site $I\ge0.225s^2>0.041$.
For a wide site with $\cos\psi\ge0.16$ we have $I>0.0967$.
Indeed $s^2\frac{\pi}{6}>0.0967$, and at $\cos\psi=0.16$
use the preceding estimate with $y=0.16$, $h=\arcsin(0.16)<0.161$.

At a wide site with $\cos\psi<0.16$ we also use an outer
half-cylinder along the chord $[u_1,u_2]$. With $e$ parallel to
the chord and $f$ the unit angular bisector, take
\[
 t e+(\cos\psi+z)f+Z,\qquad
 |t|\le0.30,\quad 0\le z\le0.14,\quad Z\in F^\perp,\quad
 z^2+|Z|^2\le v^2 .
\]
Its base lies on the chord since $\sin\psi>0.30$.
The new piece projects inside the sector between the rays beyond
the chord and has planar radius at most $0.30\sqrt{2}<s$.
Thus it adds disjoint volume with the same cut estimate. Its
volume before cutting is at least
\[
 0.30\left(1-\frac{1}{301\cdot0.14^2}\right)A_v>0.24A_v
\]
by the second moment bound on the transverse coordinate.
In summary
\[
 \frac{J_p}{A_v}\ge0.996
 \left(6.89I+s-\frac{1}{301s}+b_0\right),
\]
where $b_0=0.24$ for a wide site with $\cos\psi<0.16$ and $b_0=0$
otherwise. This exceeds $1.08$ at a wide site and $0.60$ at an endpoint in this two-ray case.
\end{proof}

\begin{cor}[The sparse case]\label{sparse}
If $n\ge2$ and no site is a crowded center, then $W(v)\ge L_n(v)$
for $0<v\le1$, with equality precisely for straight unit chains.
\end{cor}
\begin{proof}
For such a set, summing these bounds over the
Voronoi cells gives $W(v)\ge L_n(v)$ for $0<v\le1$. Strictness
for noncollinear sets follows at a vertex distinct from the two
diameter endpoints. For a collinear set the length of the hull is at least $n-1$,
with equality exactly when each consecutive gap is one.
\end{proof}

\section{Local volumes and multiplicity bounds}\label{sec:window}
Fix $Y\subseteq X$ and choose the measures of Lemma~\ref{torus}
for $Y$. Let $L=500d$, $b=2.4$, and either $C_j=B_{L+j}(z)$
at a common center $z$ or $C_j=\R^d$ for all $j\ge0$. Put
\[
 \begin{aligned}
 Y'&=Y\cap C_1,& U(v)&=|K_v\cap C_b|,&
 D_j&=|(K_r\setminus K)\cap C_j|,\\
 D&=D_b,& D(T)&=U(T)-U(0),&
 e_j&=\mu(C_j\setminus K_r).
 \end{aligned}
\]
Throughout this section assume $Y'\ne\varnothing$.
Then $U(r)>0$. The sets $K_v\cap C_b$ are nonempty, and convex
combinations of any two are contained in the intermediate set with
the same weights. By Brunn--Minkowski, $U^{\frac{1}{d}}$ is concave.
Choose a supporting line from above at $r$, normalized so that
\begin{equation}\label{tangent}
 U(v)\le U(r)P_\alpha(v)^d,\quad
 P_\alpha(v)=1-\alpha+\alpha\frac{v}{r},\quad
 D\ge[1-(1-\alpha)^d]U(r).
\end{equation}
The slope parameter satisfies $0\le\alpha\le1$ by monotonicity
and the value of the supporting line at zero. This definition
works even if $U$ is not differentiable at $r$. In the whole
space $\alpha=\frac{rW'(r)}{dW(r)}$. In this case $d\alpha$ is the
mean codimension of the nearest face for a uniformly chosen point
of $K_r$. Indeed the contribution of each face of codimension $m$
scales as $r^m$, with the interior contributing a constant.

\subsection{Sites near the boundary}
Let $0<t<r$ and $Y_0=\{p\in Y':\dist(p,K^c)\le1-t\}$. We have
\begin{equation}\label{near}
 \#Y_0\,A\le e_2+\min\left\{U(r),D+\frac{2-t}{r}D_5\right\}.
\end{equation}
Indeed, the initial measures for $Y_0$ are in $C_2$. Their part
inside $K_r$ has mass at most $U(r)$. More precisely, their part in
$K_r\setminus K$ has mass at most $D$, and any part in $K$ lies in
the inner layer of depth at most $2-t$ within $C_2$.
In full dimension, write $K$ as the intersection of its facet
half-spaces with unit normals. The distance to the complement is
the minimum slack in these inequalities. Projection to a minimizing
facet along its normal thus has its foot on that facet, within
$C_4$. The inner layer is covered by the inward prisms of height
$2-t$ on these facet portions. The corresponding outward prisms
of height $r$ have disjoint interiors by uniqueness of projection.
They lie in $K_r\cap C_5$ and outside $K$ up to null sets.
Consequently the inner layer has volume at most
$\frac{2-t}{r}D_5$. In lower dimension it has zero volume.

\subsection{Ball counts from spherical codes}
Let $N_d(w)$ be the maximum possible number of unit-separated
points in a closed ball of radius $w$ in $\R^d$. If $2w^2<1$ then
$N_d(w)\le(1-2w^2)^{-1}$. Indeed for $l$ sites centered about
their centroid the sum of the squared pair distances is at most
$l^2w^2$ and at least $\binom l2$.

For $w<\frac{1}{2}$ use $N_d(w)=1$.
For $w\ge\frac{1}{2}$ put $z=1-\frac{1}{2w^2}$. If $w<1$,
radial projection about the center gives a spherical code with
inner products at most $z$ in dimension $d$. Indeed, the function
$\frac{u^2+v^2-1}{2uv}$ is nondecreasing in both variables on
$(0,w]^2$. The center cannot occur in such a nonsingleton set. For $w\ge1$ use the lift to dimension $d+1$, adjoining the coordinate
$\sqrt{w^2-|p|^2}$. In either case let $N_i$ be the integer part of
Levenshtein's upper bound at the resulting dimension and value of $z$
for $w=w_i$, as in \cite[Section 2.3, Eq.~(16) of the arXiv version]{BDHSS}.

To specify the exact computation, in ambient dimension $b$ let $P_j$
be the Gegenbauer polynomial normalized by $P_j(1)=1$.
The signs determining the two successive endpoints at index $j$ are
those of $P_j(z)-P_{j+1}(z)$ and $P_j(z)-zP_{j+1}(z)$.
Indeed, dividing by $1-z$ and $1-z^2$, respectively, gives positive
multiples of the adjacent Jacobi polynomials of types $(1,0)$ and
$(1,1)$ by orthogonality, or the Gegenbauer derivative identity.
Their interlacing yields the first nonpositive test in the ordered list
as the desired interval, with agreement at shared endpoints.
At $z=-1$ use the first interval. For $z=\frac{a}{c}$ the values
$E_j=c^j(b-2)_jP_j(z)$ with rising factorial $(b-2)_j$
satisfy the integer recurrence
\[
 E_0=1,\quad E_1=(b-2)a,\quad
 E_{j+1}=(2j+b-2)aE_j-j(j+b-3)c^2E_{j-1}.
\]

For a second estimate, denote the largest zero of $P_j$ in
ambient dimension $n_*$ by $z_j$. For $z\le z_j$ the cardinality
of a spherical code of maximal inner product at most $z$ is at most
\begin{equation}\label{kl}
 \frac{4}{1-z_{j+1}}\binom{n_*+j-2}{j}
\end{equation}
by the finite Kabatiansky--Levenshtein bound \cite[Eq.~(52)]{KL}
in the form of \cite[Appendix A]{CZ}. The symmetric Jacobi matrix
of order $j$ for $P_j$ has zero diagonal and positive off-diagonals.
Its largest eigenvalue is $z_j$ by the three-term recurrence
\cite[Section 18.9(i)]{DLMF}. We give its entries below for $n_*=d+1$.

\subsection{Integrating the counts}
Take $0<s\le1.4$ and radii $0=w_0<w_1<\cdots<w_j$ with $w_j\ge s$.
Given $N_i\ge N_d(w_i)$, put $u_i=\sqrt{s^2-w_{i-1}^2}$ when
$w_{i-1}<s$. Then
\begin{equation}\label{mult}
 \frac{\#Y'\,\kappa_dr^d}{U(r)}
 \le\sum_{w_{i-1}<s} N_i
 \left(\frac{(1-\alpha)r+\alpha u_i}{s}\right)^d .
\end{equation}
Indeed the balls of radius $s$ about $Y'$ lie in $C_b$.
By the projection inequality, at a point of distance $u\le s$
from $K$ the contributing centers lie within distance
$\sqrt{s^2-u^2}$ of the projection. For $w_{i-1}<\sqrt{s^2-u^2}\le w_i$
their number is at most $N_i$, on a set of volume at most $U(u_i)$.
The boundary $u=s$ is null. Integrate and use \eqref{tangent}.
For nondecreasing $N_i$ we can replace $N_i$ on the right by
$N_i-N_{i-1}$, setting $N_0=0$, since the nested sets $K_{u_i}$
then give a telescoping pointwise majorant.

\subsection{A uniform multiplicity estimate}
Suppose $d\ge D_*=500$, $0.72\le r\le1$, and
$0.385\le\alpha\le0.981$. We claim that
\begin{equation}\label{high-multiplicity}
 \frac{\#Y'\,\kappa_d r^d}{U(r)}\le 0.067^{\frac{d}{D_*}},
 \qquad
 \frac{\#Y'\, A}{U(r)}<0.84 .
\end{equation}

We first give a list of radii $w_i$ with bounds $N_d(w_i)\le C_i H_i^d$,
where $C_i\ge1$. Start with
$0.49999,0.65,0.69,0.70,0.707$. At these radii use $H_i=1$ and
$C_i=\lfloor(1-2w_i^2)^{-1}\rfloor$ by the variance identity.
For the remaining entries, indexed by $2\le j\le160$, set
\[
 x=\frac{j}{D_*},\qquad C_i=\frac{20}{x},\qquad
 H_i=\frac{(1+x)^{1+x}}{x^x}.
\]
The radius $w_i$ is obtained as follows. Form a symmetric tridiagonal
matrix of zero diagonal whose successive squared off-diagonal entries are
\[
 B_h=\frac{h(D_*+h)}{(D_*+2h)^2},\qquad
 h=\max\{1,j-23\},\ldots,j-1 .
\]
Use the positive square roots. Take the largest multiple of $10^{-5}$
in $(0,2)$ such that $1-\frac{1}{2w_i^2}$ does not exceed its largest
eigenvalue. This comparison uses only leading principal minors and
Sylvester's criterion. The radii increase strictly and the last exceeds
$1.4$.

To justify the count, lift the ball of radius $w_i$ to the sphere of
the same radius in dimension $n_*=d+1$ by appending the coordinate
$\sqrt{w_i^2-|p|^2}$. Distances cannot decrease. In the Gegenbauer
matrix for dimension $n_*$ use $m=\lfloor xd\rfloor$, $k_*=m+1$.
Writing $f(y)=\frac{y(1+y)}{(1+2y)^2}$, its squared off-diagonal entries
satisfy
\[
 b_l^2=\frac{l(l+d-2)}{(2l+d-3)(2l+d-1)}
 \ge f\left(\frac{l}{d-1}\right).
\]
In the trailing block of the matrix of order $k_*$ the edge corresponding to $h$ has
$l=m+1-j+h$, so $\frac{l}{d}\ge\frac{h}{D_*}$. As $f$ is increasing,
$b_l^2\ge B_h$. Thus the largest root at degree $k_*$ is at least
$1-\frac{1}{2w_i^2}$, by the Rayleigh quotient on nonnegative vectors.
For $1\le l\le k_*$, we also have
\[
 b_l^2\le\frac{d-1}{d-2}f\left(\frac{l}{d-3}\right)
 \le\frac{D_*-1}{D_*-2}f\left(\frac{161}{D_*-3}\right)
 <\frac{0.8^2}{4}.
\]
The largest root at degree $k_*+1$ is therefore below $0.8$ by the
row-sum bound. The finite Kabatiansky--Levenshtein estimate gives
\[
 N_d(w_i)\le20\binom{d+m}{m+1}
 =20\frac{d}{m+1}\binom{d+m}{m}
 \le\frac{20}{x}H_i^d .
\]
For the last step use $m\le xd$ and
$\binom{d+m}{m}x^m\le(1+x)^{d+m}$.

Set $w_0=0$ and choose $s$ according to the interval containing $\alpha$,
\[
 (1.015,[0.385,0.55]),\qquad (1.21,[0.55,0.9]),\qquad
 (1.4,[0.9,0.981]).
\]
Using \eqref{mult} and $r\le1$ gives
\[
 \frac{\#Y'\,\kappa_d r^d}{U(r)}
 \le \sum_{w_{i-1}<s} C_i
 \left[H_i\frac{1-\alpha+\alpha\sqrt{s^2-w_{i-1}^2}}{s}\right]^d.
\]
At $d=D_*$ this sum is convex in $\alpha$. Its values at the endpoints
are bounded respectively by
\[
 (0.047,0.036),\qquad (10^{-8},0.00016),\qquad
 (0.0014,0.067).
\]
These are rational checks since
$H_i^{D_*}=\frac{(D_*+j)^{D_*+j}}{D_*^{D_*} j^j}$ on the code rows.
The program rounds each square root upwards to the next multiple of
$10^{-5}$ and each summand upwards to a multiple of $10^{-12}$.
Since $C_i\ge1$, the sum in dimension $d$ is at most the sum for $D_*$
raised to the power $\frac{d}{D_*}$. Finally
$k=\frac{\kappa_d r}{\kappa_{d-1}}\ge0.72\cdot0.111\sqrt{\frac{D_*}{d}}$
and $0.067^{x-1}\sqrt{x}\le1$ for $x\ge1$, proving
\eqref{high-multiplicity}.

\subsection{Shorter radii and a lower bound on the scale}\label{sec:radius}
For $d\ge500$ we use the following table of inequalities
$N_d(w_i)\le b_i^d$. Each entry is a triple
$(10^4w_i,10^6b_i,j_i)$. The last index is used for the infinite
range of dimensions.
\begin{center}\small
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
$10^4w_i$&$10^6 b_i$&$j_i$&
$10^4w_i$&$10^6 b_i$&$j_i$&
$10^4w_i$&$10^6 b_i$&$j_i$\\
\midrule
6000 & 1016241 & 0 & 8550 & 1173054 & 49 & 9100 & 1246307 & 77\\
7000 & 1016241 & 0 & 8650 & 1185728 & 54 & 9150 & 1253059 & 80\\
7300 & 1029498 & 5 & 8750 & 1198901 & 59 & 9180 & 1256996 & 81\\
7700 & 1068741 & 15 & 8830 & 1209897 & 63 & 9210 & 1261400 & 83\\
8000 & 1103421 & 25 & 8900 & 1219321 & 66 & 9230 & 1263876 & 84\\
8200 & 1127990 & 33 & 8950 & 1226117 & 69 & 9245 & 1265840 & 85\\
8350 & 1146692 & 40 & 9000 & 1232893 & 72 & 9250 & 1266625 & 85\\
8450 & 1159755 & 44 & 9050 & 1239605 & 74\\
\bottomrule
\end{tabular}
\end{center}
For $j_i=0$ use the variance bound. For the remaining entries
use Levenshtein's bound for each $500\le d<1500$. For $d\ge1500$
repeat the trailing block argument with $D_*=1500$, $j=j_i$,
$h=\max\{1,j-30\},\ldots,j-1$. The row sum bound still holds since
$j\le85$. With $x=\frac{j}{1500}$ the block test at $w_i$ and the check
$\frac{20}{x}H_i^{1500}\le b_i^{1500}$ suffice for all such $d$.

Integrating counts in balls over a cube enlarged by $w$ on each
side and passing to upper densities gives
\begin{equation}\label{averaging}
 \rho\kappa_d w^d\le N_d(w).
\end{equation}
Hence $r>r_0$ if
$N_d(w)(\frac{r_0}{w})^d<r_0\sqrt{\frac{6.28}{d+1}}$.
For $300\le d<500$ the program checks this with $w=0.915$ and
$r_0=0.7$. For $d\ge500$ it checks
\[
 \left(\frac{1.266625\cdot0.7265}{0.925}\right)^{500}
 <0.111\cdot0.7265.
\]
Raising to the power $\frac{d}{500}$ reduces the right side
by at least the factor $\sqrt{\frac{500}{d}}$ in the sense that the
new value is at most $0.111\cdot0.7265\sqrt{\frac{500}{d}}$.
We have proved
\begin{equation}\label{radii}
 r>0.7\quad(d\ge300),\qquad
 r>0.7265,\quad 0.111\sqrt{\frac{500}{d}}\le\frac{k}{r}<0.113
 \quad(d\ge500).
\end{equation}

\subsection{Crowded balls at large slopes}\label{sec:steep}
Assume $\alpha\ge0.976$. In a finite window require the original
crowded ball below to be centered at a site of $Y'$. In the
whole space the center is unrestricted.
Suppose there are $\lceil1.09^d\rceil$ sites in a ball of radius
$2.15$. If one of these sites has at least $\lceil1.066^d\rceil$
sites within distance $1.2$, including itself, take that smaller
ball. Otherwise retain the original ball. In the two cases
let $(R,\beta,q)$ be respectively
\[
 (1.2,1.066,0.3033)\quad\text{or}\quad(2.15,1.09,0.2332).
\]
Write $z_0$ for the chosen center and $Z$ for $\lceil\beta^d\rceil$
sites in that ball. At each $p\in Y'$ use the centers
$c_{p,y}=(1-\theta)p+\theta y$, $y\in Z$, with $\theta=0.694q$.
In the radius-$q$ ball about $c_{p,y}$ take the closed half-ball
facing $c_p=(1-\theta)p+\theta z_0$, given by
$(x-c_{p,y})\cdot(c_{p,y}-c_p)\le0$.
If both centers coincide, either half-ball will do.
By convexity these sets lie in $K_q$, and they are within distance
$\sqrt{q^2+\theta^2R^2}<\frac{1-\theta}{2}$ of $c_p$.
Thus the families for distinct $p$ are disjoint. For a window
application, all these sets also lie in $C_b$ whenever the original
radius-$2.15$ ball is centered at a site of $Y'$ because
$1+2.15\theta+\frac{1-\theta}{2}<2.4$.

Within one family an intersecting pair of full balls at center
separation at least $2qh$ has intersection volume at most
$\frac{2\kappa_d q^d (1-h^2)^{\frac{d}{2}}}{43h}$ by slicing as in Lemma~\ref{newcells}, now using $\sqrt{6.28(d+1)}>43$.
Each site in $Z$ has fewer than $1.066^d$ other sites at distance
at most $1.2$ by the choice of ball or by the size of the smaller group. The number of remaining sites is less than $1.09^d$.
Count pairs once, with $h=0.347$ and $h=0.4164$, respectively.
Their total cost per site in units of $\kappa_d q^d$ is at most
\[
 \frac{1.066^d(1-0.347^2)^{\frac{d}{2}}}{43\cdot0.347}
 +\frac{1.09^d(1-0.4164^2)^{\frac{d}{2}}}{43\cdot0.4164}
 <0.063+0.004.
\]
Both terms decrease for $d\ge300$. Subtracting all pairwise
intersections from the sum of half-ball volumes gives
\[
  U(q)\ge0.432\,\#Y'\,\beta^d\,\kappa_d q^d .
\]
Combining this with the tangent bound at $q$ gives
\[
 \frac{\#Y'A}{U(r)}
 \le\frac{\kappa_{d-1}}{0.432\,r\kappa_d}
 \left(\frac{1+0.024(\frac{r}{q}-1)}{\beta}\right)^d<0.8 .
\]
Indeed this bound increases with $r$ on $[0.7,1]$. At $r=1$
use $\frac{\kappa_d}{\kappa_{d-1}}>0.144\sqrt{\frac{300}{d}}$
and check the resulting decreasing expression at $d=300$.

\section{The estimates for slow growth in dimensions at least 500}
\label{sec:slow}
Take $d\ge500$. We continue to allow either a finite window or
the whole space. In this section $t=\tau r$ and we use the mass
$E_t=\mu(C_0\setminus K_t)$.
\subsection{A power map along normal rays}

Let $E=(Y_0+B)\cap(C_0\setminus K_t)$. A point of this window outside $K_t$ within one unit of a site
of $Y$ is within one unit of a site of $Y_0$. Indeed the segment
from that site to the point has length greater than $t$ outside
$K$. Hence $E_t\le|E|$.
For $T\ge1$, $\max\{1,T-t\}\le b$ and $\theta>0$ set
\[
 q^2=\max\left\{1-t^2+t^2\left(\frac{t}{T}\right)^{2\theta},
                       T^{-2\theta}\right\}.
\]
Then
\begin{equation}\label{powernormal}
 E_t^{1+\theta}\le
 \#Y_0\,\kappa_d q^d D(T)^\theta .
\end{equation}
Indeed, on each normal ray $y+u\omega$ of $K$ map $u$ to
$f(u)=u^{1+\theta}T^{-\theta}$. The nearest point $y$ is preserved.
For $x=y+u\omega\in E$ take $p\in Y_0$ with $|x-p|\le1$.
Since $(y-p)\cdot\omega\ge0$ and $t<u\le1$, the squared distance
of the image from $p$ is at most
\[
 1-u^2+T^{-2\theta}(u^2)^{1+\theta}\le q^2
\]
by convexity in $u^2$. Thus the volume of the image is at most
$\#Y_0\,\kappa_d q^d$.

On the rays over each face of codimension $m$ use $z=u^m$ as radial
coordinate. Write $\dd\sigma$ for the product of the face volume
and angular measure divided by $m$, summed over all faces of positive
codimension. In these coordinates volume is $\dd z\dd\sigma$.
For each ray meeting $E$ let $h$ be the length of its $z$-section
in $E$. Under the map $z\mapsto z^{1+\theta}T^{-m\theta}$ this
section has image of length at least $h^{1+\theta}T^{-m\theta}$,
since the derivative is nondecreasing and its integral is smallest
on $[0,h]$. Every such ray up to distance $T$ lies in $C_b$, as
it contains a point of $C_0$ at a distance in $(t,1]$ from $K$.
Restricting the integrals to these rays, H\"older's inequality gives
\[
 E_t^{1+\theta}\le |E|^{1+\theta}
 \le\left(\int \frac{h^{1+\theta}}{T^{m\theta}}\dd\sigma\right)
    \left(\int T^m\dd\sigma\right)^\theta
 \le \#Y_0\,\kappa_d q^d D(T)^\theta .
\]

\subsection{An estimate uniform in the slope and radius}
\begin{lemma}\label{grid}
If $0\le\alpha\le0.385$, then either $\#Y'A\le0.935D$ or
there exists $\tau\in[0.988,0.993]$ such that
\begin{equation}\label{low}
 |(K_t\setminus K)\cap C_0|+1.05 E_t
 \le0.985 D+0.0097 D_5+0.04e_2 .
\end{equation}
\end{lemma}
\begin{proof}
The list \texttt{ROWS} in the accompanying program partitions
$[0.7265,1]$ into 258 intervals $[u,v]$. The first two entries of
each row, in units of $10^{-5}$, specify $v$ and a dividing slope
$a_*$. If $a_*<0.385$, put $s=0.925$ and use the short-radius
table of Section~\ref{sec:radius}, with $w_0=0$.
At $x=a_*,0.385$ the program verifies
\[
 \sum_i\left[b_i\frac{(1-x)v+x\sqrt{s^2-w_{i-1}^2}}{s}\right]^{500}
 <0.935\cdot0.111\,u[1-(1-a_*)^{500}] .
\]
By convexity the check holds throughout $[a_*,0.385]$.
Use \eqref{mult} and raise the sum to the power $\frac{d}{500}$
as in \eqref{high-multiplicity}. The right side acquires a factor
at most $\sqrt{\frac{500}{d}}$. With \eqref{radii} and
\eqref{tangent} this proves $\#Y'A\le0.935D$ there.

Subdivide $[0,a_*]$ at the interior entries of \texttt{divisions}
in units of $10^{-5}$. This gives 8477 rectangles in total.
On each $[u,v]\times[l,a]$ we use an integer $m\in\{1,\ldots,5\}$
for $\theta$ in \eqref{powernormal}, $1<T\le3.1$ and
$0.988\le\tau\le0.993$. In particular $T-t<2.4$. Define
\[
 \begin{aligned}
 h&=\max\{1-\tau,1-[1-l(1-\tau)]^{500}\},&
 B_0&=\min\left\{3,\frac{1}{1-(1-l)^{500}}\right\},\\
 Z&=1-(1-a)^{500},&
 g&=1+a\left(\frac{T}{u}-1\right).
 \end{aligned}
\]
Use $B_0=3$ at $l=0$. Write $I=\indic_{\{B_0=3\}}$.
We have
\begin{align}
 |(K_t\setminus K)\cap C_0|&\le(1-h)D, \label{innerpart}\\
 \#Y_0 A&\le B_0D+e_2+2I(D_5-D),\label{nearsplit}\\
 D(T)&\le\frac{g^d}{Z}D . \label{dilate}
\end{align}
For \eqref{innerpart} extend the rays meeting the indicated set
up to $r$ inside $C_b$, obtaining the factor $\tau$. Alternatively,
$U(t)-U(0)\le P_\alpha(t)^d D$ by \eqref{tangent}.
For \eqref{nearsplit} use \eqref{near} with $\frac{2-t}{r}<2$
or bound $U(r)$ by \eqref{tangent}. For \eqref{dilate}, if
$\alpha>0$, use
\[
 \frac{D(T)}{D}\le
 1+\frac{P_\alpha(T)^d-1}{1-(1-\alpha)^d}.
\]
The fraction is nondecreasing in $\alpha$ because its numerator
is convex and its denominator concave, both vanishing at zero.
Set $\alpha=a$ in this bound and use $r\ge u$, $d\ge500$.
If $\alpha=0$, then $D(T)=D$.

For $q$ as in \eqref{powernormal}, set
\[
 Q_*=\max_{r\in\{u,v\}}\frac{q}{r},\qquad
 C^{m+1}=\frac{0.113\,vB_0}{Z^m}(Q_*g^m)^{500}.
\]
Indeed $\frac{q^2}{r^2}$ is the maximum of two convex functions of $r$,
so $\frac{q}{r}\le Q_*$ throughout. The program finds choices on each
rectangle satisfying
\begin{equation}\label{gridchecks}
 Q_*g^m<1,\quad 1.05 C\le h-0.0053,\quad
 \frac{C}{(m+1)B_0}\le0.038,\quad
 \frac{2I(h-0.0053)}{3(m+1)}\le0.0097.
\end{equation}
For precision, lower bounds for $Z,h$ and an upper bound for $B_0$
are used consistently in the definitions and estimates, including
the choice of $I$. The program rounds the bases and results of the 500th
powers in the slope and multiplicity bounds upwards on a grid of
mesh $10^{-12}$. In the last comparison it rounds the base
$Q_*g^m$ upwards before taking its exact 500th power.
The square roots are rounded upwards on the same grid.
The test for $C$ uses its $(m+1)$st power.

Now $\#Y_0\kappa_d q^d=\#Y_0 A\,k(\frac{q}{r})^d$.
Substituting \eqref{nearsplit} and \eqref{dilate} in
\eqref{powernormal} and using $k\le0.113v$ gives, by concavity
of the $(m+1)$st root,
\[
 E_t\le C\left[D+\frac{e_2+2I(D_5-D)}{(m+1)B_0}\right].
\]
If $D=0$, \eqref{dilate} and \eqref{powernormal} give $E_t=0$.
Together with \eqref{innerpart} and \eqref{gridchecks} this yields
\eqref{low}, since $1.05\cdot0.038<0.04$ and
$1-0.0053=0.985+0.0097$.
\end{proof}

\begin{prop}\label{largeglobal}
If $d\ge500$ and a crowded ball exists, $W(r)>nA$.
\end{prop}
\begin{proof}
Use $Y=X$ in the whole space. For $\alpha\ge0.385$,
\eqref{high-multiplicity} and Section~\ref{sec:steep} give the
result, using the crowded ball when $\alpha\ge0.976$.
For smaller slopes the first alternative in Lemma~\ref{grid}
suffices immediately. In the other alternative use $D_5=D>0$
and $e_2\le E_t$ to obtain
\[
 nA\le W(t)+E_t\le W(0)+0.9947D-0.01E_t<W(r).
\]
\end{proof}

\section{Simultaneous balance with a linear support radius}\label{sec:balance}
In this section $d\ge500$. Take $n\ge2$ and fix the diameter
segment of Lemma~\ref{newcells}. At every narrow site $p$ with
$\dist(p,K^c)\le1$ reserve a subset $P_p$ of $H_p\cap K_r\cap B_{1.4}(p)$
of volume $A$. At each of the two endpoints that is not a crowded
center, reserve a subset of the same region of volume $\frac{A+V}{2}$.
The lemma permits these choices after removing all Voronoi ties.
Write $P$ for the union of these pieces and $\mathcal J$ for the reserved
endpoints. Every remaining narrow site has its unit ball in $K$.

Take an arbitrary subset $Y$ of the remaining sites and choose
$\mu$ as before. Use the finite windows of Section~\ref{sec:window}.
Let
\[
 S=K_r\setminus(K\cup P),\qquad
 \nu=\mu\rest(K^c\cup P),\qquad
 f_j=\nu(C_j),\qquad \Delta_j=|C_j\cap S|.
\]
We prove for every center $z$ that
\begin{equation}\label{local}
 f_0+0.05 e_0\le0.04e_2+0.985\Delta_b+0.0098\Delta_5.
\end{equation}
If $f_0=0$, then $e_0=0$. Otherwise $Y'\ne\varnothing$.
Also $\partial K$ meets $C_b$, since any mass outside $K$ lies
within one unit of a site, and a reserved piece lies within $1.4$
of a site of depth at most one. With $R=L+5$, the projection
separation in Lemma~\ref{newcells} gives
\begin{equation}\label{reserve}
 P_5:=|P\cap C_5|\le[4(R+2)+1]A\le5RA .
\end{equation}

\subsection{Slow growth or a crowded center in the window}
Suppose either $\alpha\le0.385$ or some site of $Y'$ is a crowded
center. Then
\begin{equation}\label{big}
 |K_r\cap C_5|\ge\frac{1.09^d}{2}V .
\end{equation}
Indeed, in the first case $U(1.4)\ge\kappa_d\,1.4^d$ by the
presence of a site in $C_1$. By \eqref{tangent},
\[
 \frac{U(r)}{V}\ge
 \left[\alpha+(1-\alpha)\frac{r}{1.4}\right]^{-d}\ge1.2^d.
\]
In the other case the radius-$r$ balls about $M$ sites in the
crowded ball all lie in $C_5$. Any pair intersection lies in a
ball of radius at most $r\sqrt{0.75}$ about the midpoint.
Since $(M-1)0.75^{\frac{d}{2}}<1$, subtracting pair intersections proves
\eqref{big}.

The following argument estimates the cost of the reservations.
A supporting plane at a boundary point in $C_b$ gives a ball of
radius $1.2$ in $C_5\setminus K$ by moving its center $1.3$ units
in the outer normal direction. Put $U_0=|K\cap C_5|$, $H=|C_5|$,
$\xi=\frac{r}{2R}$. Then
\[
 (1-\xi)(K\cap C_5)+\xi C_5\subset K_r\cap C_5 .
\]
When $U_0>0$, Brunn--Minkowski and Bernoulli's inequality imply
\begin{equation}\label{expandshell}
 D_5\ge\xi U_0d\left[\left(\frac{H}{U_0}\right)^{\frac{1}{d}}-1\right]
 \ge\xi U_0\left(1-\frac{U_0}{H}\right)
 \ge\frac{\xi}{2}\min\{U_0,H-U_0\}.
\end{equation}
Here $d(x^{\frac{1}{d}}-1)\ge\log x\ge1-\frac{1}{x}$ for $x\ge1$.
If $U_0<\frac{1}{2}|K_r\cap C_5|$ use $D_5>\frac{1}{2}|K_r\cap C_5|$
directly. Otherwise use $H-U_0\ge\kappa_d\,1.2^d$ and \eqref{big}.
In either case
\[
 D_5\ge\frac{r\,1.09^dV}{16R},\qquad
 \frac{P_5}{D_5}\le\frac{80R^2}{rk\,1.09^d}<0.00002
\]
by \eqref{radii} and \eqref{reserve}. The resulting upper bound
decreases from $d=500$.

For $\alpha>0.385$, the crowded center permits use of
Section~\ref{sec:steep} together with \eqref{high-multiplicity}.
Thus $\#Y'A\le0.84U(r)\le0.935D$ by \eqref{tangent}.
For smaller slopes apply Lemma~\ref{grid}. Whenever
$\#Y'A\le0.935D$, we have $f_0+0.05e_0\le1.05\#Y'A<0.985D$.
In the other case
\[
 f_0+0.05e_0
 \le P_5+|(K_t\setminus K)\cap C_0|+1.05E_t
 \le P_5+0.985D+0.0097D_5+0.04 e_2 .
\]
Since $D_j\le\Delta_j+P_5$ for $j\le5$ and
$2P_5\le0.0001\Delta_5$, these bounds give \eqref{local}.

\subsection{Faster growth without an active crowded center}
Suppose $\alpha>0.385$ and no site of $Y'$ centers a crowded ball.
Put $\eta=0.615^d$. By \eqref{tangent} and \eqref{reserve},
\[
 U(0)\le\eta U(r)\le\eta[U(0)+\Delta_b+5RA],
 \qquad U(0)\le0.0001(\Delta_b+A).
\]
Write $m=\#Y'$. No diameter endpoint belongs to $Y'$. If $g$ of
these sites are wide, their regions of Lemma~\ref{newcells} lie in
$K_r\cap C_b$ and avoid $P$ up to null sets. The other sites
have their initial measures inside $K\cap C_b$. Hence
\[
 1.08gA\le\Delta_b+U(0),\qquad (m-g)A\le U(0).
\]
Thus $mA\le\frac{\Delta_b}{1.08}+2U(0)\le0.93\Delta_b$,
where we use $A\le mA$ and absorb the term in $mA$.
Since $1.05\cdot0.93<0.985$, this proves \eqref{local}.

\begin{proof}[Proof of Theorem~\ref{thm:balance} for $d\ge500$]
Integrate \eqref{local} over $z\in Y+(L+1)B$ and divide by
$\kappa_dL^d$. Every point of the support of $\mu$ has its
radius-$L$ ball in this domain. Write $e=\mu(K_r^c)$ and
$N=Y+(2L+6)B$. Fubini's theorem gives
\[
 \nu(\R^d)+0.05e\le
 0.04\left(1+\frac{2}{L}\right)^de+
 \left[0.985\left(1+\frac{2.4}{L}\right)^d+
       0.0098\left(1+\frac{5}{L}\right)^d\right]|N\cap S|.
\]
Use $(1+\frac{j}{L})^d\le(1-\frac{j}{500})^{-1}$ for $0\le j\le5$.
The coefficient of $e$ is below $0.05$, and the bracket is below one.
Adding the initial mass in $K\setminus P$ yields
\[
 \#Y\,A\le|N\cap(K_r\setminus P)|.
\]
By Lemma~\ref{flow} we may allocate $A$ to each remaining site
within distance $2L+6$. Restoring the reserved pieces gives
\eqref{quota}, as $2L+6\le1000d+26$. The total volume is
\[
 L_n(r)+\left(1-\frac{\#\mathcal J}{2}\right)(A-V)\ge L_n(r).
\]
A straight unit chain has $W(r)=L_n(r)$ and therefore requires
both deductions.
\end{proof}

\section{A whole-space estimate in dimensions 300 through 499}
\label{sec:finite}
Here $300\le d<500$, $Y=X$ and every window is the whole space.
Thus $U=W$ and $Y'=X$. We assume there is a crowded ball and
prove $W(r)>nA$. Section~\ref{sec:steep} applies for $\alpha\ge0.976$.

\subsection{Two further multiplicity estimates}
\paragraph{Slopes from $0.39$ to $0.976$.}
Let $w_0=0$. Use the list
$0.49999,0.663,0.69,0.70,0.705,\ldots,1.39$, with step $0.005$
from $0.70$ onwards. As above set $u_i=\sqrt{s^2-w_{i-1}^2}$,
including only $w_{i-1}<s$. The multiplicity integral gives
\[
 \frac{\#Y'A}{U(r)}
 \le \frac{\kappa_{d-1}}{\kappa_d}
 \sum_i N_i\frac{[(1-\alpha)r+\alpha u_i]^d}{r s^d}.
\]
Each summand is nondecreasing in $r$ because
$(d-1)(1-\alpha)r\ge299\cdot0.024\cdot0.7>1.39\ge\alpha u_i$.
Use $r=1$ and convexity in $\alpha$. For the three choices
\[
 (s,[\alpha_0,\alpha_1])=(1.02,[0.39,0.55]),\quad
 (1.21,[0.55,0.9]),\quad (1.39,[0.9,0.976]),
\]
the check at both endpoints in each dimension is
\[
 \sum_i N_i\left(\frac{1-\alpha+\alpha u_i}{s}\right)^d
 <0.95\sqrt{\frac{6.28}{d+1}}.
\]
The square roots $u_i$ are rounded upwards to the next multiple of
$10^{-5}$. Squaring the final inequality gives a rational comparison.

\paragraph{Slopes below $0.39$ with $\alpha\ge1.405r-1$.}
In this range take $c=1.405$ and write
\[
 (1-\alpha)r+\alpha u
 \le\frac{1-\alpha^2}{c}+\alpha u .
\]
Use $N_i$ as above with $N_0=0$ and put $L_i=N_i-N_{i-1}$.
All $L_i$ are nonnegative, as checked by the program.
The pointwise multiplicity is at most
$\sum_{w_{i-1}<s} L_i\indic_{K_{u_i}}$ up to a null set.
Indeed, if $w_{j-1}<\sqrt{s^2-u^2}\le w_j$, all indices up to $j$
contribute and their increments telescope to $N_j$.

For each slope interval $[l,h]$ bound $1-\alpha^2$ by the affine
function $1+lh-(l+h)\alpha+\frac{(h-l)^2}{4}$. This follows by
completing the square at the midpoint. Convexity of the powers of
these affine majorants reduces the check to $a=l,h$. We verify
\[
 \sum_{w_{i-1}<s}L_i
 \left(\frac{1-a^2+\frac{(h-l)^2}{4}+ca u_i}{cs}\right)^d
 <0.99\cdot0.7\sqrt{\frac{6.28}{d+1}} .
\]
Hence $\#Y'A<0.99 U(r)$ since $r\ge0.7$.
The successive slope knots, in thousandths, are
\[
 0,\ 30,\ 60,\ 80,\ 100,\ 125,\ 150,\ 180,\ 225,\
 265,\ 305,\ 345,\ 390 .
\]
Use $s=0.89$ through the knot $225$, then $0.92,0.95,0.98,1.01$
on the four remaining intervals. The increasing list of radii,
in units of $10^{-5}$, starts with
\[
 0,\ 49999,\ 66300,\ 69000,\ 70000,\ 72000,\ 74000,\ 76000,\
 78000,\ 80000,\ 81000,\ 82000,\ 83000.
\]
Continue from $83000$ to $86500,88500,89000,92000$ with successive
step sizes $500,100,50,300$, respectively. Finally use steps of
$500$ to $101000$. Round $u_i$ upwards as in the previous check.
\subsection{A weighted binomial comparison on normal rays}\label{sec:binweighted}
The following estimate applies to a whole hull in any dimension
with $0<r<1$. We use the unweighted case here and polynomial
weights for the lower range in Section~\ref{sec:weighted280}.
Put $\alpha=\frac{rW'(r)}{dW(r)}$, $0<\tau<1$, $t=\tau r$,
$q=\sqrt{1-t^2}$. Fix an integer $j\ge0$ and $\Lambda>0$,
requiring $\Lambda>1$ when $j=0$. Put
\[
 B_{m,j}=\prod_{i=1}^j\frac{2i}{m+2i},\qquad
 \epsilon=\Lambda k B_{d,j}(r^{-2}-\tau^2)^{\frac{d}{2}+j}.
\]
The empty product is one. Choose a convex sequence
$\bar c_0,\ldots,\bar c_d$ with $\bar c_0=1$ and
\begin{equation}\label{coeff280}
 \bar c_m\ge c_m:=\sup_{x\ge0}\left\{
 x^m-\Lambda B_{m,j}(x^2-\tau^2)_+^{\frac{m}{2}+j}
 \right\}\qquad(1\le m\le d).
\end{equation}
Set $F(a)=\sum_{m=0}^d\binom dm a^m(1-a)^{d-m} \bar c_m$.
This function is convex since its second derivative is a
nonnegative combination of the second differences of $\bar c_m$.

\begin{lemma}[Weighted comparison]\label{weighted280}
Suppose $0\le\eta<1$ and $\epsilon<1$. Then $W(r)>(1+\eta)nA$
whenever
\begin{equation}\label{bincondition}
 F(\alpha)+\epsilon\min\left\{1,\left(1+\frac{2-t}{r}\right)d\alpha
                    \right\}<1-\eta .
\end{equation}
\end{lemma}
\begin{proof}
Write $a_m$ for the contribution to $W(r)$ from the term of degree
$m$ in the Steiner polynomial, divided by $W(r)$. These weights
sum to one and have mean $d\alpha$. The Alexandrov--Fenchel
inequalities \cite[Chapter 7]{Schneider} imply log concavity of
$\frac{a_m}{\binom dm}$ with interval support. For $0<\alpha<1$
the ratios of the $a_m$ to the binomial probabilities of parameter
$\alpha$ are therefore log-concave. The indices where $a_m$ exceeds
the corresponding probability form an interval. If there are at least
two such indices, take the line through the values of $\bar c_m$ at the
outermost two. Convexity puts $\bar c_m$ below this line on the interval
and above it elsewhere. For one index use a supporting line there,
and for no indices the distributions agree. Subtracting the line
from both expectations leaves their difference unchanged, proving
$\sum_m a_m \bar c_m\le F(\alpha)$. At $\alpha=0,1$ the distributions
coincide.

Let $Y_0=\{p\in X:\dist(p,K^c)\le1-t\}$. On a normal ray
$y+u\omega$ as in Section~\ref{sec:tools}, let $H$ be the largest
distance covered by $X+B$, or zero on an empty ray. If $H>t$,
choose $p\in X$ with $|y+H\omega-p|\le1$. At least $H$ of the
segment from $p$ to $y+H\omega$ lies outside $K$, so $p\in Y_0$.
For $0\le u\le H$, the inequality $(y-p)\cdot\omega\ge0$ yields
\[
 q^2-|y+u\omega-p|^2\ge H^2-t^2-u^2 .
\]
Write $g_j(z)=(z_+)^j$ for $j\ge1$ and $g_0(z)=\indic_{\{z>0\}}$.
On rays of codimension $m$ absorb the constant $\frac{1}{m}$ into
the transverse measure, so the radial factor is $m u^{m-1}\dd u$.
The beta integral gives
\[
 m\int_0^s(s^2-u^2)^j u^{m-1}\dd u=B_{m,j}s^{m+2j}\qquad(s\ge0).
\]
Thus $B_{m,j}(H^2-t^2)_+^{\frac{m}{2}+j}$ is at most the radial
integral of $\sum_{p\in Y_0}g_j(q^2-|x-p|^2)$.
Using $x=\frac{H}{r}$ in \eqref{coeff280} and $\bar c_m\ge\tau^m$ gives
\begin{equation}\label{weightedheight}
 (H^m-t^m)_+\le r^m(\bar c_m-\tau^m)
      +\Lambda r^{-2j}B_{m,j}(H^2-t^2)_+^{\frac{m}{2}+j}.
\end{equation}
On integration, the second term costs at most
$\Lambda r^{-2j}\kappa_d B_{d,j}q^{d+2j}=\epsilon A$ per site
of $Y_0$. The degree-zero terms in the first contribution cancel.
Consequently
\begin{equation}\label{binleak}
 e:=|(X+B)\setminus K_t|
 \le W(r)F(\alpha)-W(t)+\epsilon\,\#Y_0\, A.
\end{equation}

By Lemma~\ref{torus}, $e+W(t)\ge nA$. Put $D=W(r)-W(0)$.
The inward prisms in the proof of \eqref{near}, applied to the
mass covering $K$ from $Y_0$, give
\[
 \#Y_0 A\le e+W(t)-W(0)+\frac{2-t}{r}D .
\]
Indeed the part in $K_t\setminus K$ costs at most $W(t)-W(0)$,
and the part beyond $K_t$ costs at most $e$.
If $W(r)\le(1+\eta)nA$, then $nA\ge(1-\eta)W(r)$.
Use $\#Y_0\le n$ in \eqref{binleak} and then use the prism
bound separately to obtain
\[
 \begin{aligned}
 (1-\epsilon)(1-\eta)&\le F(\alpha),\\
 (1-\epsilon)(1-\eta)&\le F(\alpha)-\epsilon
     +\epsilon\left(1+\frac{2-t}{r}\right)\frac{D}{W(r)} .
 \end{aligned}
\]
Since $\frac{D}{W(r)}\le\sum_m m a_m=d\alpha$, these inequalities
contradict \eqref{bincondition}.
\end{proof}

\paragraph{The unweighted coefficients.}
For the rest of Section~\ref{sec:finite} take $j=0$,
$\epsilon=\Lambda k(\frac{q}{r})^d$, and $\bar c_m=c_m$ with
\[
 c_m=\begin{cases}
 \tau^m,&0\le m\le2,\\
 \tau^m\left(1-\Lambda^{-\frac{2}{m-2}}\right)^{1-\frac{m}{2}},&m>2.
 \end{cases}
\]
For $m=1,2$, subadditivity of the power $\frac{m}{2}$ gives this
choice in \eqref{coeff280}, even for $\Lambda=1$ in these two
degrees alone. For $m>2$ the critical point of the difference
satisfies $1-\frac{\tau^2}{x^2}=\Lambda^{-\frac{2}{m-2}}$.
The resulting sequence is log-convex. Indeed with $v=\frac{m-2}{2}>0$,
$\log c_m-m\log\tau=v f(\frac{\log\Lambda}{v})$, where
$f(x)=-\log(1-e^{-x})$ is positive, decreasing and convex for $x>0$.
This expression is nondecreasing and convex in $v$ and tends to zero
at zero. It extends by zero to $v\le0$ as a convex function, as
required.

\subsection{The small-slope certificate in dimensions 300 through 499}

We prove $W(r)>nA$ whenever $0<\alpha\le0.39$, using also the
separate multiplicity bound in the range
$1.405r-1\le\alpha\le0.39$ for $r\ge0.7$.
The following details specify the finite tests in
\texttt{verify\_dimensions.py}. Put $s=0.915$ and form an increasing grid
$0=z_0<\cdots<z_J=1$ given, in units of $0.001$, by
\[
 0,2,\ldots,228,\quad 230,240,\ldots,540,\quad
 550,570,\ldots,690,\quad 900,1000 .
\]
For $0\le i<J$, let $H_i$ be a common upper bound on
$N_d(s\sqrt{1-z_i^2})^{\frac{1}{d}}$ for the 200 dimensions, rounded
up on a grid of mesh $10^{-10}$. Use the Levenshtein bound
except at $z_i=0.9$, where $s\sqrt{1-z_i^2}<\frac{1}{2}$ and $N_d=1$.
Take $H_J=0$ and enforce monotonicity by taking suffix maxima.
For $0\le a\le0.39$ and $v>0$ put
\[
 M(a,v)=\sum_{i=0}^{J-1}(H_i^{300}-H_{i+1}^{300})
  \left(\frac{(1-a)v}{s}+a z_{i+1}\right)^{300}.
\]
The test
\begin{equation}\label{grid300}
 M(a,v)<v\sqrt{\frac{6.28318}{301}}
\end{equation}
at $(a,v)=(\alpha,r)$ implies $W(r)>nA$.
Indeed the number of sites within distance $s$ of a point at
distance $u$ from $K$ is at most $H_i^d$ when
$sz_i\le u\le sz_{i+1}$. Integrating the step bound and applying
the tangent inequality gives
\[
 \frac{n\kappa_d r^d}{W(r)}
 \le\sum_{i=0}^{J-1}(H_i^d-H_{i+1}^d)
 \left(\frac{(1-\alpha)r}{s}+\alpha z_{i+1}\right)^d
 \le M(\alpha,r)^{\frac{d}{300}}.
\]
For the last inequality, set $p=\frac{d}{300}$, $h_i=H_i^{300}$ and let
$f_i$ be the $300$th power in $M$. For the suffix sums
$S_i=\sum_{j\ge i}(h_j-h_{j+1})f_j$ we have
$S_{i+1}\ge h_{i+1}f_i$ since $f_j$ is nondecreasing.
Convexity gives $S_i^p-S_{i+1}^p\ge(h_i^p-h_{i+1}^p)f_i^p$,
as required. For $0<v\le1$,
\[
 \left(v\sqrt{\frac{6.28318}{301}}\right)^{\frac{d}{300}}
 \le v\sqrt{\frac{6.28318}{d+1}}<v\frac{\kappa_d}{\kappa_{d-1}} .
\]
The first comparison follows by logarithmic differentiation in $d$.
For the last one use $3.141592<\pi<3.143$ and the gamma ratio bound.

The first row of the program verifies \eqref{grid300} at $a=0$
and $v=0.71524832$. Since $M(0,v)=(\frac{H_0 v}{s})^{300}$, the averaging
bound $\rho\kappa_d s^d\le H_0^d$ then gives
$\rho\kappa_{d-1}v^{d-1}<1$, hence $r>0.71524832$.

The rows partition the slopes into intervals $(a,b]$ from zero
to $0.39$. Each row specifies a dividing radius $R$. For $r\le R$,
if $1.405R-1\le a$, the separate multiplicity bound applies.
Otherwise \eqref{grid300} is checked at the four corners of
$[a,0.39]\times[0.4,R]$. This suffices since $\frac{M(a,v)}{v}$ is convex
in each variable separately, as seen by expanding in powers of $v$.

For $r\ge R$ use \eqref{bincondition} with $\eta=0$. For each dimension block
$D,D+1,\ldots,D+9$ with $D=300,310,\ldots,490$, the row supplies
$\tau$ and $L_0$ and we use $\log\Lambda=\frac{L_0(2D+9)}{600}$.
Since $r(r^{-2}-\tau^2)^{\frac{d}{2}}$ decreases with $r$, an upper bound on
$\epsilon$ is
\[
 B_d=\Lambda R\sqrt{\frac{6.286}{d}}\,
       (R^{-2}-\tau^2)^{\frac{d}{2}}.
\]
Write $F_d$ for $F$ in dimension $d$.
The program chooses one of $J_d=b(1+\frac{2}{R}-\tau)d$ and $J_d=\frac{b}{a}$
throughout the block, allowing the latter only for $a>0$.
It verifies
\[
 F_d(b)+J_d B_d<1-0.21b
\]
at both ends of the block. This also ensures $B_d<1$, since
$F_d(b)\ge(1-b)^d\ge1-db$ in the first case and $\frac{b}{a}\ge1$ in
the second. For a fixed row and block, $F_d(b)$ is convex in the
integer $d$. Its second difference is $b^2$ times the expectation
of the second difference of $c_m$ under the binomial law.
The program checks $\sqrt{R^{-2}-\tau^2}<0.995$, so that each of
$d^{\pm\frac{1}{2}}(R^{-2}-\tau^2)^{\frac{d}{2}}$ is convex for real $d\ge300$
by differentiation. Thus the endpoint tests suffice.
Finally $F_d(\alpha)\le1+\frac{\alpha}{b}(F_d(b)-1)$ by convexity.
Either choice of $J_d$ bounds the cost term in \eqref{bincondition}
by $\frac{\alpha}{b}J_d B_d$, proving strictness throughout the row.

All grid comparisons use integers. The binomial tests use directed
decimal rounding with 25 significant digits. For exponentials
and square roots the code takes the successor of the correctly
rounded value to obtain an upper bound. It uses a lower bound on
$\log\Lambda$ when bounding $c_m$ and an upper bound when computing
$B_d$, with reciprocals taken using lower bounds on denominators.

\begin{prop}\label{surplus}
For $d\ge300$, if a crowded ball exists, $W(r)>nA$.
\end{prop}
\begin{proof}
Use Proposition~\ref{largeglobal} for $d\ge500$. For $300\le d<500$
the whole-space slope is positive by \eqref{steiner}. The preceding
estimates exhaust $0<\alpha\le1$, with the crowded ball used for
$\alpha\ge0.976$.
\end{proof}

\section{Finite local balance in dimensions 300 through 499}\label{sec:local300}

We give a separate argument for $300\le d\le499$ with support
radius $3\cdot10^{26}$. It uses the whole-space inequalities in
balls of varying radii. Throughout this section put
\[
 \eta=10^{-7},\qquad L=10^{26},\qquad J=10^{13}.
\]

\subsection{A uniform surplus away from very small slopes}
Call $Z\subseteq X$ crowded if some ball of radius $2.15$ contains
at least $M$ sites of $Z$. For a crowded $Z$ put
$K^*=\conv Z$, $W^*(v)=|K^*+vB|$ and
$\alpha^*=\frac{r(W^*)'(r)}{dW^*(r)}$.
By Proposition~\ref{surplus}, $W^*(r)\ge\#Z\,A$, and in fact
\begin{equation}\label{uniform300}
 \alpha^*\ge5\cdot10^{-7}
 \quad\Longrightarrow\quad
 W^*(r)\ge(1+\eta)\#Z\,A .
\end{equation}
On every interval where the binomial certificate is used, the checked bound is
$F_d(b)+J_dB_d<1-0.21b$. Convexity therefore gives a gap at
least $0.21\alpha^*>\eta$ in \eqref{bincondition}.
Lemma~\ref{weighted280} therefore gives \eqref{uniform300} on
these intervals.
For \eqref{grid300} use $2\pi>6.283184$ instead of $6.28318$ in
the gamma ratio bound, which gives a relative gap larger than
$\eta$. For example, Machin's formula for $\pi$ with six terms of
the alternating series for $\arctan(\frac{1}{5})$ and three terms for
$\arctan(\frac{1}{239})$ yields the stated lower bound.
The remaining multiplicity and crowded-ball comparisons
already give a relative gap of at least $0.01$.

\subsection{The measures and the choice of radius}
Assume $n\ge2$. Reserve pieces for all narrow sites at depth at
most one and for each diameter endpoint that does not center a
crowded ball. A narrow site receives $A$ and a reserved endpoint receives
$\frac{A+V}{2}$. The pieces are chosen disjointly in the respective
Voronoi cells within distance $1.4$, as in Lemma~\ref{newcells}.
Let $P$ be their union. For an arbitrary subset $Y$ of the remaining
sites take the initial measures of Lemma~\ref{torus}, of sum
$\mu\le\lambda$ and mass $\#Y\,A$. Let
\[
 \widetilde\mu=\mu+\lambda\rest P,\qquad
 w_+-w_-=\lambda\rest K_r-\widetilde\mu
\]
be the Jordan decomposition of the difference. Thus $w_-\le\mu$
and $w_-$ is carried by $K_r^c\cup P$. We prove that for all
$z\in\R^d$, with $R_+=L+502J+500$,
\begin{equation}\label{signed300}
 w_+(B_{R_+}(z))\ge(1+\frac{\eta}{2})w_-(B_{L-10}(z)).
\end{equation}

Assume the right side is positive. Then $B_{L-10}(z)$ contains
a point within distance one of $Y$ which is either outside $K_r$
or in $P$. In both cases $\partial K$ meets $B_{L-6}(z)$.
Write $\mathcal D=\lambda\rest(K_r\setminus K)$.
On $B_{L-1}(z)$ both $\mu$ and $\widetilde\mu$ have mass at least
$A$ by the support of an initial measure, while $\mathcal D$
has mass at least $\frac{V}{2}$ by the exterior half-ball at a boundary
point. For some $0\le j<J$, put $R=L+502j$ and $C_i=B_{R+i}(z)$
so that
\begin{equation}\label{choice300}
 \sigma(C_{500})\le(1+\frac{\eta}{2})\sigma(C_{-1})
 \qquad(\sigma=\mu,\widetilde\mu,\mathcal D,\mathcal D+w_-).
\end{equation}
Indeed the product of the four masses would otherwise increase by
a factor greater than $(1+\frac{\eta}{2})^J$ from the smallest to the
largest ball. The factor is at most
$16(\frac{\kappa_d(2L)^d}{V})^4\le16(3L)^{4d}$ since $A\ge V$,
$r>0.715$, $\widetilde\mu\le2\lambda$ and $R_+<2L$.
But $J\log(1+\frac{\eta}{2})\ge \frac{J\eta}{4}> \log(16(3L)^{4d})$.

Since $w_-\le\mu$ and the initial measures have support radius
one, the set $Y'=Y\cap C_1$ is nonempty. Use the notation of
Section~\ref{sec:window} with base radius
$R$ and $b=500$. In particular $U(v)=|K_v\cap C_{500}|$ and
$D=\mathcal D(C_{500})$. Both \eqref{near} and \eqref{tangent}
hold unchanged for this larger window. Choose the tangent slope
$\alpha$ at $r$ as there. By Lemma~\ref{newcells} the number
of reserved sites with pieces meeting $C_{500}$ is at most $6L$,
so $|P\cap C_{500}|\le6LA$.

\subsection{The case of slopes at least \texorpdfstring{$10^{-6}$}{0.000001}}
The following two sufficient conditions for \eqref{signed300}
follow from \eqref{choice300} and $w_-\le\mu$.
\begin{align*}
 U(r)&\ge(1+\eta)\widetilde\mu(C_0),\qquad\text{or}\\
 U(r)-|P\cap C_{500}|&\ge(1+\eta)\mu(C_0).
\end{align*}
In fact either bound gives
$w_+(C_{500})-w_-(C_{500})\ge\frac{\eta}{2}w_-(C_0)$.

Take $Z=X\cap C_4$. It contains all sites in $Y'=Y\cap C_1$
and all sites with reserved pieces meeting $C_0$, so
$\#Z\,A\ge\widetilde\mu(C_0)$. Moreover $K^*_r\subset K_r\cap C_{500}$.
If $Z$ is crowded and $\alpha^*\ge5\cdot10^{-7}$,
\eqref{uniform300} proves the first sufficient condition.
If $Z$ is crowded with a smaller slope, use
\[
 (1-d\alpha^*)\#Z\,A\le (1-d\alpha^*)W^*(r)\le|K^*|
 \le U(0)\le(1-10^{-6})^d U(r).
\]
The middle lower bound on $|K^*|$ follows from the mean codimension.
Since $\frac{1-d\cdot5\cdot10^{-7}}{(1-10^{-6})^d}>1+\eta$ by
Bernoulli's inequality,
the first condition holds again.

If $Z$ has no crowded ball, no site of $Y'$ centers one in $X$.
Thus $Y'$ has no diameter endpoint. Every wide site of $Y'$ has
volume at least $1.08 A$ available in its Voronoi cell in
$(K_r\setminus P)\cap C_{500}$. If at least $99\%$ of $Y'$ is
wide, summation proves the second sufficient condition. Otherwise
$Y'$ contains a narrow site of depth greater than one. Now
$\#Y'\le600L$ by the projection bound for narrow sites and
\[
 U(r)\ge\kappa_d(1+r)^d\ge 2^d V>1000LA ,
\]
since $k>0.07$. Again the second condition holds.

\subsection{The case of slopes below \texorpdfstring{$10^{-6}$}{0.000001}}
Set $T=500$, $t=0.995r$ and $E_i=\mu(C_i\setminus K_t)$.
Since $C_{500}$ contains a ball of radius $20$ about a site in $Y'$,
the tangent estimate gives $U(r)\ge(0.051)^{-d}V$. As in Section~\ref{sec:balance}, a supporting plane at a
boundary point in $C_{-6}$ gives a ball of radius eight in
$C_{500}\setminus K$. With $H=|C_{500}|$, if $U(0)\ge \frac{U(r)}{2}$
put $\xi=\frac{r}{2(R+500)}$. Applying Brunn--Minkowski to
$(1-\xi)(K\cap C_{500})+\xi C_{500}\subset K_r\cap C_{500}$
gives
\[
 D\ge\xi U(0)d\left[\left(\frac{H}{U(0)}\right)^{\frac{1}{d}}-1\right]
 \ge\xi U(0)\left(1-\frac{U(0)}{H}\right).
\]
Here $d(x^{\frac{1}{d}}-1)\ge\log x\ge1-\frac{1}{x}$ for $x\ge1$. Thus
\[
 D\ge\frac{r}{4(R+500)}\min\{U(0),H-U(0)\}
 \ge \frac{r\,8^d V}{8(R+500)} .
\]
If $U(0)<\frac{U(r)}{2}$, the same bound follows from $D>\frac{U(r)}{2}$.
In particular $|P\cap C_{500}|\le10^{-100}D$.
The tangent estimate for $D(T)=U(T)-U(0)$ gives $D(T)\le1000D$.
Indeed for $0<\alpha\le10^{-6}$ the ratio is at most
\[
 1+\left(\frac{T}{r}-1\right)
 \left(\frac{1+\alpha(\frac{T}{r}-1)}{1-\alpha}\right)^{d-1}<1000 ,
\]
and for $\alpha=0$ the ratio is one.

For the mass contributing to $E_0$, separate the normal rays by
codimension. On the rays of codimension one or two the pointwise
estimate \eqref{weightedheight} applies with $j=0$, $\Lambda=1$
and $\bar c_m=(\frac{t}{r})^m$, by subadditivity in these two degrees.
Use $Y_0$ from \eqref{near}. Points counted in $E_0$ belong to
$Y'+B$. For a largest height $H'>t$ covered by $Y'+B$ the volume from $t$ to $H'$ is bounded by the volume up to
$\sqrt{(H')^2-t^2}$, covered by $Y_0+\sqrt{1-t^2}B$.
On rays of higher codimension the portion of distance at most one
has volume at most $T^{-3}$ times the volume to distance $T$.
Each such ray meeting $C_0$ at distance at most one stays in
$C_{500}$ up to distance $T$. By \eqref{near},
$\#Y_0 A\le E_2+3D$ since $\frac{2-t}{r}<2$. Consequently
\[
 E_0\le0.0006(E_2+3D)+\frac{1000D}{500^3}
 \le0.0006 w_-(C_2)+0.002409D .
\]
Here $\rho\kappa_d(1-t^2)^{\frac{d}{2}}
=k(r^{-2}-0.995^2)^{\frac{d}{2}}<0.0006$ since $k<0.145r$,
$r>0.715$ and $d\ge300$, by monotonicity of
$r(r^{-2}-0.995^2)^{\frac{d}{2}}$ in $r$. Also $E_2\le w_-(C_2)+D$.

Completing the normal rays meeting $(K_r\setminus K)\cap C_{-1}$
gives $|(K_r\setminus K_t)\cap C_0|\ge0.005\mathcal D(C_{-1})$.
It follows that
\[
 \begin{split}
 w_-(C_0)&\le E_0+10^{-100}D,\\
 w_+(C_{500})&\ge0.005\mathcal D(C_{-1})-E_0-10^{-100}D .
 \end{split}
\]
Applying \eqref{choice300} to $\mathcal D+w_-$ yields
\[
 w_-(C_2)\le(1+\frac{\eta}{2})w_-(C_0)+\frac{\eta}{2}D.
\]
Combining these bounds gives
$w_-(C_0)\le E_0+10^{-100}D<0.00242D$. Therefore
\[
 w_+(C_{500})\ge
 \left(\frac{0.005}{1+\frac{\eta}{2}}-0.00242\right)D
 >(1+\frac{\eta}{2})w_-(C_0).
\]
This proves \eqref{signed300} for all slopes.

\begin{proof}[Proof of Theorem~\ref{thm:balance} for $300\le d<500$]
Integrate \eqref{signed300} over $z\in Y+LB$. The measure $w_-$
is carried by $Y+B$, so every ball of radius $L-10$ about a point
carrying this measure lies in the integration region. On the other
side, $R_+<2L$. Fubini's theorem gives
\[
 \kappa_d R_+^d w_+(Y+3LB)
 \ge(1+\frac{\eta}{2})\kappa_d(L-10)^d w_-(\R^d).
\]
Since
\[
 \left(\frac{R_+}{L-10}\right)^d
 \le\left(1-d\frac{R_+-L+10}{L-10}\right)^{-1}
 <1+\frac{\eta}{2},
\]
it follows that
$w_+(Y+3LB)\ge w_-(\R^d)$. By the definition of the signed measure
and the support of $\mu$ this proves
\[
 \#Y\, A\le |(K_r\setminus P)\cap(Y+3LB)|.
\]
As $Y$ was arbitrary, Lemma~\ref{flow} with $w=1$ gives disjoint
pieces of volume $A$ for the remaining sites, within distance $3L$
of their respective sites. Restoring the reserved pieces proves
Theorem~\ref{thm:balance} for $300\le d<500$.
\end{proof}

\section{Polynomial weights in dimensions 280 through 299}
\label{sec:weighted280}
Throughout this section $280\le d\le299$. The proofs of
Theorems~\ref{thm:balance} and~\ref{thm:sausage} in this range use
two refinements. We separate two ranges of short distances in a
Voronoi cell, and we use $j\ge1$ in the weighted comparison of
Section~\ref{sec:binweighted}. A ball of radius $2.15$ is now
called crowded when it contains at least $M=\lceil1.094^d\rceil$
sites. All finite tests of this section are in
\texttt{verify\_280.py}. By Lemma~\ref{torus} and \eqref{range},
\[
 r^{d-1}\le\frac{\kappa_d}{\kappa_{d-1}}<0.15<0.994^{298},
 \qquad r<0.994.
\]

\subsection{The cell comparison}
Lemma~\ref{newcells} holds with this threshold and with the
wide-site gain $1.04$ in place of $1.08$. We give the changes
to its proof. By \eqref{range} the volume ratios satisfy
$\frac{\kappa_{d-2}}{\kappa_{d-1}}>6.65$ and
$\frac{\kappa_d}{\kappa_{d-1}}<0.15$.
For a narrow site the quadratic
$(1-1.12\gamma)(1+6.65\cdot0.23\gamma)$ still exceeds one at
$\gamma=0.225$, and the projection estimate is unchanged.

With at most $25$ other sites within distance $1.2$, the disk loss
is bounded by $25\cdot0.000008+0.011+0.000001=0.011201<0.012$,
where the last two terms already include the counting factors.
With $s=0.43$ the chord cylinder adds at least
$0.30(1-\frac{1}{281\cdot0.14^2})A_v>0.24A_v$ before cutting.
In the two-ray construction the resulting lower bound for
$\frac{J_p}{A_v}$ is
\[
 0.988\left(6.65 I+s-\frac{1}{281s}+b_0\right).
\]
As in Lemma~\ref{newcells}, use $(I,b_0)=(0.0967,0)$ or
$(0.074,0.24)$ as lower bounds for wide sites and $(0.041,0)$
at endpoints. The expression exceeds $1.04$ and $0.60$,
respectively.

Suppose instead that $26$ other sites are within distance $1.2$.
Take $(r_0,r_1)=(1,1.1)$ if at least $26$ are within distance
$1.1$, and $(r_0,r_1)=(1.1,1.2)$ otherwise. Choose the $26$
directions within distance $r_1$. The same angle comparison gives
$\tan(\frac{\xi}{2})\ge\frac{1}{\sqrt{4r_1^2-1}}$
for nonopposite directions. With $C_d$ as in Lemma~\ref{newcells}
and $t_i=0.20+0.002i$, bound the lost fraction on slab $i$ by
\[
 B_i=25C_d\left(\frac{t_i}{\sqrt{4r_1^2-1}}\right)
    +1.094^d C_d\left(\sqrt{\frac{r_0^2}{4}-t_{i+1}^2}\right)
    +25\indic_{\{r_0>1\}}C_d\left(\sqrt{0.25-t_{i+1}^2}\right).
\]
The last term accounts for the at most $25$ sites below $r_0$
in the second case. For both pairs of radii the program verifies
$26\cdot0.002\sum_{i=0}^{64}(1-B_i)_+>1.04$, rounding the
individual cap estimates upwards at mesh $10^{-7}$.
This proves the cell comparison. In particular the conclusion of
Corollary~\ref{sparse} holds with the new meaning of a crowded ball.

\subsection{Whole-space estimates for small slopes}
Use the whole-space slope $\alpha=\frac{rW'(r)}{dW(r)}$.
For $s=0.915$ define the knots $z_i$ in units of $10^{-3}$ by
\[
 0,2,\ldots,238,\quad 240,250,\ldots,540,\quad
 550,570,\ldots,690,\quad900,1000 .
\]
Write $z_J=1$. For $i<J$ take the maximum over the twenty
dimensions of the $d$th roots of the bounds on $N_d(s\sqrt{1-z_i^2})$
from Section~\ref{sec:window}, using $N_d=1$ at $z_i=0.9$ and
the Levenshtein bound otherwise. Round
up to multiples of $10^{-10}$ and take suffix maxima to give a
nonincreasing sequence $H_i$, with $H_J=0$. Write
\[
 M_{280}(u,v)=\sum_{i<J}(H_i^{280}-H_{i+1}^{280})
 \left(\frac{(1-u)v}{s}+u z_{i+1}\right)^{280}.
\]
The suffix sum argument following \eqref{grid300} gives
$\frac{nV}{W(r)}\le M_{280}(\alpha,r)^{\frac{d}{280}}$. Thus
\begin{equation}\label{grid280}
 M_{280}(\alpha,r)<r\sqrt{\frac{6.28}{281}}
 \quad\Longrightarrow\quad W(r)>(1+10^{-10})nA .
\end{equation}
Indeed the $\frac{d}{280}$ power of the right side of the
scalar test is at most $r\sqrt{\frac{6.28}{d+1}}$ by logarithmic
differentiation, and $2\pi>6.283184>6.28(1+10^{-10})^2$.
Testing first at $u=0$, $v=0.71338$ and using \eqref{averaging}
as in Section~\ref{sec:finite} gives
\begin{equation}\label{radii280}
 0.71338<r<0.994,\qquad k>0.07 .
\end{equation}
The last inequality follows from \eqref{range}.

For the second estimate use Lemma~\ref{weighted280}.
If $j\ge1$ the maximum in \eqref{coeff280} is attained at $x>\tau$.
Indeed the expression increases at $\tau$ and tends to $-\infty$
as $x$ tends to infinity. Substituting $w=1-\frac{\tau^2}{x^2}$
in the critical point equation gives
\[
 \left[\Lambda B_{m,j}\frac{m+2j}{m}\tau^{2j}\right]^2
 w^{m+2j-2}=(1-w)^{2j}.
\]
The two sides are strictly increasing and strictly decreasing,
respectively, so the root in $(0,1)$ is unique. The maximum is
\[
 c_m=\tau^m(1-w)^{-\frac{m}{2}}
       \left(1-\frac{mw}{m+2j}\right).
\]
This expression increases with $w$ since
$m+2j-2+(2-m)w>0$. The program takes an upper bracket on a
grid of mesh $10^{-9}$ and rounds the value upwards at mesh
$10^{-15}$ by squaring and taking integer square roots. Starting
with $\bar c_0=1$, use these upper estimates, raising each $\bar c_m$ for
$m\ge2$ to at least $2\bar c_{m-1}-\bar c_{m-2}$. This gives the required
convex majorant without any assumption on the second differences
of the exact maxima.

The $82$ rows of \texttt{DATA} partition the slopes into intervals
$(a,b]$ from zero through $0.39$. Each row gives $b,R,\Lambda,\tau,j$
in units of $10^{-6},10^{-7},10^{-5},10^{-5},1$, respectively.
For $r\le R$ test $M_{280}(u,v)<v\sqrt{\frac{6.28}{281}}$ at all
four corners of $[a,b]\times[0.7,R]$. This suffices by separate
convexity of $\frac{M_{280}(u,v)}{v}$.
For $r\ge R$ put
\[
 E=\Lambda R\sqrt{\frac{6.286}{d}}B_{d,j}
   (R^{-2}-\tau^2)^{\frac{d}{2}+j},\qquad
 J_*=\min\left\{b\left(1+\frac{2}{R}-\tau\right)d,\frac{b}{a}\right\},
\]
omitting the second entry when $a=0$. By \eqref{range} and
monotonicity in $r$, $\epsilon\le E$. The tests in each dimension
give $E<1$ and
\[
 F(b)+J_*E<1-0.01b .
\]
Since $F$ is convex with $F(0)=1$ and the penalty in
\eqref{bincondition} is at most $\frac{\alpha}{b}J_*E$,
the left side of \eqref{bincondition} is less than $1-0.01\alpha$.
Thus $W(r)>nA$ on every row.

\subsection{Larger slopes and the volume surplus}
For
\[
 (s,[l,h])=(1.02,[0.39,0.55]),\quad(1.20,[0.55,0.90]),
 \quad(1.39,[0.90,0.975])
\]
use the nested multiplicity estimate after \eqref{mult}, with
\[
 w_i=0,0.49999,0.65,0.68,0.69,0.70,0.705,0.706,\ldots,1.39 .
\]
Take $N_0=0$, $N_i$ the integer code bounds at $w_i$ for $i>0$,
and $u_i=\sqrt{s^2-w_{i-1}^2}$ for $w_{i-1}<s$.
The program checks $N_i\ge N_{i-1}$ and, for $x=l,h$,
\[
 \sum_{w_{i-1}<s} (N_i-N_{i-1})
 \left(\frac{(1-x)0.994+x u_i}{s}\right)^d
 <0.987\sqrt{\frac{6.28}{d+1}} .
\]
The square roots $u_i$ are rounded upwards at mesh $10^{-5}$.
After division by $r$ each original summand increases in $r$
since $(d-1)(1-\alpha)r>1.39$. Convexity in $\alpha$ and
\eqref{range} now give $\frac{nA}{W(r)}<\frac{0.987}{0.994}$.

Suppose a crowded ball exists and $\alpha\ge0.975$. Apply
the inward half-ball construction of Section~\ref{sec:steep}.
Use $(R,\beta,q)=(1.2,1.069,0.3033)$ if a site in the crowded ball
has at least $\lceil1.069^d\rceil$ sites, including itself,
within distance $1.2$. Otherwise use $(2.15,1.094,0.2332)$.
Take $\theta=0.694q$ as before. Since $\sqrt{6.28(d+1)}>41$,
the intersection losses per site in units of $\kappa_d q^d$
are bounded by
\[
 \frac{1.069^d(1-0.347^2)^{\frac{d}{2}}}{41\cdot0.347}
 +\frac{1.094^d(1-0.4164^2)^{\frac{d}{2}}}{41\cdot0.4164}
 <0.153+0.016 .
\]
At least $0.33$ remains from the half-ball. Hence
\[
 \frac{nA}{W(r)}\le\frac{\kappa_{d-1}}{0.33r\kappa_d}
 \left(\frac{1+0.025(\frac{r}{q}-1)}{\beta}\right)^d<0.95 .
\]
The last bound is checked at $r=0.994$, since the right side is
increasing throughout the interval in \eqref{radii280}.

Thus in the presence of a crowded ball we have
\begin{equation}\label{surplus280}
 W(r)>nA,\qquad
 \alpha\ge 5\cdot10^{-8}\ \Longrightarrow\
 W(r)>(1+10^{-10})nA .
\end{equation}
For the second assertion use $0.01\cdot5\cdot10^{-8}>10^{-10}$
in the weighted comparison, and the gaps in the other estimates.
The argument applies to every crowded subset with its own hull
and slope.

\subsection{Finite local balance}
\begin{proof}[Proof of Theorem~\ref{thm:balance} for $280\le d<300$]
Use the construction and notation of Section~\ref{sec:local300}
with
\[
 \eta=10^{-10},\quad L=10^{34},\quad J=10^{16},\quad b=T=2000,
 \qquad \alpha_0=10^{-7}.
\]
Fix a diameter and reserve the same pieces $P$, using the
cell comparison above. For each subset $Y$ of the remaining
sites form $\mu,\widetilde\mu,\mathcal D,w_+,w_-$ as in that
section. We prove \eqref{signed300} for
$R_+=L+(b+2)J+b$. If $w_-(B_{L-10}(z))>0$, use the radii
$R=L+(b+2)i$ for $0\le i<J$ and $C_j=B_{R+j}(z)$.
Exactly as in \eqref{choice300}, some choice gives
\[
 \sigma(C_b)\le(1+\frac{\eta}{2})\sigma(C_{-1})
 \qquad(\sigma=\mu,\widetilde\mu,\mathcal D,\mathcal D+w_-).
\]
Indeed $R_+<2L$ and $\frac{2}{r}<3$ by \eqref{radii280}. Thus the
product can grow by at most $16(3L)^{4d}$, whereas
$\frac{J\eta}{4}>\log(16(3L)^{4d})$. Put $D=\mathcal D(C_b)$,
$U(v)=|K_v\cap C_b|$ and take $\alpha$ from \eqref{tangent}.
Projection of the reserved sites gives $|P\cap C_b|\le6LA$.

\smallskip
\noindent\emph{Slopes $\alpha\ge\alpha_0$.}
Take $Z=X\cap C_4$, with $K^*,W^*,\alpha^*$ defined as in
Section~\ref{sec:local300}. If $Z$ is crowded and
$\alpha^*\ge\frac{\alpha_0}{2}$, \eqref{surplus280} gives
$U(r)\ge(1+\eta)\widetilde\mu(C_0)$. For crowded $Z$ with
$\alpha^*<\frac{\alpha_0}{2}$ use the mean codimension bound
as before, since
\[
 \frac{1-d\frac{\alpha_0}{2}}{(1-\alpha_0)^d}
 \ge \left(1-299\frac{\alpha_0}{2}\right)(1+280\alpha_0)
 >1+\eta .
\]
If $Z$ has no crowded ball and at least $99\%$ of $Y'=Y\cap C_1$
are wide, use $1.04\cdot0.99>1+\eta$. In the remaining case
$\#Y'\le600L$ and a site of depth greater than one gives
$U(r)\ge2^d V>1000LA$ by \eqref{radii280}. In either sparse case
$U(r)-|P\cap C_b|\ge(1+\eta)\mu(C_0)$. These are the same
sufficient conditions for \eqref{signed300} as before.

\smallskip
\noindent\emph{Slopes $\alpha<\alpha_0$.}
Set $t=0.99r$, $E_i=\mu(C_i\setminus K_t)$. As in
Section~\ref{sec:local300}, the radius-$20$ ball about a site of
$Y'$ and the supporting plane in $C_{-6}$ give
\[
 U(r)\ge(0.051)^{-d}V,\qquad
 D\ge\frac{r\,8^d V}{8(R+b)},\qquad
 |P\cap C_b|\le10^{-100}D .
\]
For the last bound use $R+b<2L$, $k>0.07$ and
$96L^2<10^{-100}\cdot0.71338\cdot0.07\cdot8^{280}$.
Also $D(T)\le4500D$ by the same tangent comparison, since
\[
 1+\left(\frac{T}{r}-1\right)
 \left(\frac{1+\alpha(\frac{T}{r}-1)}{1-\alpha}\right)^{d-1}
 <4500 .
\]

On codimension-one rays apply \eqref{weightedheight} with
$j=1$, $\Lambda=5$, $\tau=0.99$, $\bar c_1=c_1$ in the notation
of \eqref{coeff280}. Then $c_1<0.99171$ and $\epsilon<0.00045$.
Use the largest height covered by
$Y'+B$ on each ray meeting $C_0$ at a distance at most one
from $K$. Its interval up to $r$ lies in $C_b$, so the first
term $r(c_1-\tau)$ integrates to at most $0.00171D$. The
remaining term costs at most $\epsilon A$ per site of $Y_0$.
On rays of codimension at least two, the portion up to distance
one costs at most $\frac{D(T)}{T^2}$ in total. The inward prism
estimate \eqref{near} gives $\#Y_0 A\le E_2+3D$. As
$E_2\le w_-(C_2)+D$, we obtain
\[
 E_0\le0.00171D+0.00045(E_2+3D)+\frac{4500}{2000^2}D
 \le0.00045w_-(C_2)+0.00464D .
\]
Using growth of $\mathcal D+w_-$ gives
$w_-(C_2)\le(1+\frac{\eta}{2})w_-(C_0)+\frac{\eta}{2}D$.
Completing the normal rays from $C_{-1}$ as in
Section~\ref{sec:local300} now yields
\[
 \begin{aligned}
 w_-(C_0)&\le E_0+10^{-100}D<0.0047D,\\
 w_+(C_b)&\ge
 \left(\frac{0.01}{1+\frac{\eta}{2}}-0.0047\right)D
 >\left(1+\frac{\eta}{2}\right)w_-(C_0).
 \end{aligned}
\]
This proves \eqref{signed300}. Finally
$(\frac{R_+}{L-10})^d<1+\frac{\eta}{2}$, so the integration
and cut argument of Section~\ref{sec:local300} applies, giving
the asserted support radius $3L$.
\end{proof}

\section{The strong inequality and limiting parameters}\label{sec:strong}
\begin{proof}[Proof of Theorem~\ref{thm:sausage}]
A singleton satisfies the chain identity. Suppose $n\ge2$.
From \eqref{scale}, \eqref{range} and Lemma~\ref{torus} we have
\[
 L_n(r)=(n-1+k)A<nA<L_n(1).
\]
For the last inequality use $\kappa_{d-1}>\kappa_d\ge A$.
Consequently $r<r_n<1$ by strict increase of $L_n$.
If a crowded ball exists, Proposition~\ref{surplus} for $d\ge300$
and \eqref{surplus280} for $280\le d<300$ give
\[
 W(r_n)>W(r)>nA=L_n(r_n).
\]
Otherwise Corollary~\ref{sparse}, with the cell comparison of
Section~\ref{sec:weighted280} in the lower range, gives
$W(r_n)\ge L_n(r_n)$ with equality precisely for straight unit
chains. The normalized difference \eqref{normalized} propagates
this inequality and strictness for nonchains to $0<v\le r_n$.
For $v>r_n$, apply \eqref{growth} at $t=r_n$.
\end{proof}

\begin{cor}[Limiting parameters]\label{limit}
Let $d\ge280$. For every $v>0$, with the supremum taken over unit-separated
$n$-point sets, one has
\begin{equation}\label{limitformula}
 \lim_{n\to\infty}\ \sup_{\#X=n}\frac{n}{W(v)}
 =\max\left\{\frac{1}{\kappa_{d-1}v^{d-1}},\,\rho\right\}.
\end{equation}
The sausage parameter and the critical parameter of the unit ball
in the convention of \cite[Section 3]{HW} satisfy
\[
 \rho_s(B)=\rho_c(B)
 =2\left(\frac{1}{\rho_d\kappa_{d-1}}\right)^{\frac{1}{d-1}} .
\]
\end{cor}
\begin{proof}
Theorem~\ref{thm:sausage} bounds $\frac{n}{W(v)}$ by the larger of
$\frac{n}{L_n(v)}$ and $\rho$. The first term tends to $\frac{1}{A_v}$,
and chains attain it for each $n$ as a value of $\frac{n}{W(v)}$.

For the other lower bound, choose a periodic packing of number
density $\sigma$ arbitrarily close to $\rho$. Such packings are
obtained by taking increasingly large cubes in the definition of
upper density and repeating their contents with gaps of width one.
For each $n$, a translate of a cube of side
$(\frac{n}{\sigma})^{\frac{1}{d}}$ contains at least $n$ sites by averaging
over a period. For any $n$ of them,
\[
 W(v)\le\left[\left(\frac{n}{\sigma}\right)^{\frac{1}{d}}+2v\right]^d .
\]
Taking the lower limit gives at least $\sigma$ for the ratio in
\eqref{limitformula}. Now let $\sigma$ tend to $\rho$.
The two limiting terms meet at $v=r$. For $v\le r$, chains
are optimal for every $n$ by Theorem~\ref{thm:sausage} and $r<r_n$
for $n\ge2$. For $v>r$ their limiting density is strictly below
the optimum. Multiplying by $\frac{\kappa_d}{2^d}$ and using the
parameter $2v$ gives the claimed equality.
\end{proof}

\section{The spherical calculation}\label{sec:sph}
We now turn to the local chain bound, independently of
Sections~\ref{sec:cells}--\ref{sec:strong}. Return to the notation
of Theorem~\ref{thm:chain}, in particular the Voronoi cell $H_p$,
the uniform probability measure $\mu$ on $S^{d-1}$ and
\[
 a=\kappa_{d-1}v^{d-1},\qquad b=\kappa_d v^d,\qquad
 R=\sqrt{\frac{1}{4}+v^2}.
\]
We first work with $v>0$ when $d\ge5$, and with $0<v\le\frac{1}{\sqrt{2}}$
when $d=4$. Translate $p$ to zero. Write the other sites as
$\ell_j e_j$ with $\ell_j\ge1$ and $|e_j|=1$. If a direction repeats,
keep the shortest distance. Put
\[
 D=\frac{1}{2R},\quad s_j=\ell_jD,\quad
 Z=\{u\in S^{d-1}:u\cdot e_j\le s_j\ \forall j\},\qquad
 T(u)=\max(0,\max_j u\cdot e_j).
\]
Use $T=0$ for a singleton. The set $Z$ consists of the visible
directions at radius $R$ in $H_p$.
Every ray outside $Z$ hits a bisector at a distance less than $R$,
and the entire segment to that bisector lies in $K_v$. Indeed
its endpoint projects onto the midpoint of the corresponding pair
and has distance at most $\sqrt{R^2-\frac{1}{4}}=v$ from the midpoint.
For $u\in Z$ the radial volume per unit of $\mu$ retained in the
parallel body is at least
\[
 P(T(u)),\qquad
 P(t)=\kappa_d\min\left\{R^d,
                  \frac{v^d}{(1-t^2)^{\frac{d}{2}}}\right\},
 \qquad P(1)=\kappa_d R^d=:{\mathcal V}.
\]
For $0<T\le D$, the projection at the claimed radial endpoint
uses length at most $RD=\frac{1}{2}$ along a unit segment in $K$.
For $T\ge D$ its midpoint is within distance $v$ of $Ru$,
by $R^2+\frac{1}{4}-RT\le v^2$. In particular $P(t)={\mathcal V}$ for $t\ge D$.
The set $T=0$ lies in $Z$, has measure $N_p$ and contributes $bN_p$.

\subsection{A calibrated flux}
For $0\le t\le1$ set
\[
 q(t)=\frac{(d-1)\kappa_{d-1}}{d\kappa_d}
 (1-t^2)^{\frac{d-3}{2}},\quad
 c(t)=q(t)\sqrt{1-t^2},\quad C(t)=\int_t^1q(x)\dd x .
\]
Thus $C(t)$ is the probability of a cap defined by $u\cdot e\ge t$,
and $c(t)$ is the area of its boundary divided by $d\kappa_d$.
Define
\begin{align}
 H(t)&=\int_0^t (a-P(x))q(x)\dd x,\qquad H_+(t)=\max(0,H(t)),\label{h}\\
 G(s)&=\int_s^1\left[\kappa_d\left(\frac{Rs}{x}\right)^d-a\right]
              q(x)\dd x,\qquad D\le s<1.\label{g}
\end{align}
The latter is the volume minus $a$ times the angular measure
for the full cone from zero to a flat disk cut out of $RB$ by
a plane at distance $Rs$. In particular
\begin{equation}\label{cone}
 G(s)=\frac{\kappa_{d-1}}{d} R^d s(1-s^2)^{\frac{d-1}{2}}-aC(s).
\end{equation}

\begin{lemma}\label{cal}
One has $G(D)=H(D)$ and $G(s)\ge H(s)$ for $D\le s<1$.
The function $\frac{H_+(t)}{c(t)}$ is nonincreasing on $[D,1)$ and
$H(t)\le0$ for $\sqrt2 D\le t\le1$.
\end{lemma}
\begin{proof}
The identity
\[
 \int_0^D P(x)q(x)\dd x
  =\frac{d-1}{d}\kappa_{d-1}v^d\frac{D}{\sqrt{1-D^2}}
  =\frac{d-1}{2d}a
\]
gives $H(D)=\frac{a}{2d}-aC(D)=G(D)$. Subtracting the derivatives of
\eqref{g} and \eqref{h} for $s>D$ leaves the positive integral
of $d\kappa_d R^d s^{d-1}x^{-d}q(x)$ over $s<x<1$.

For $t\ge D$,
\[
 H(t)=\frac{a}{2d}-{\mathcal V}C(D)+({\mathcal V}-a)C(t).
\]
The first two terms have negative sum, since the full cone in
\eqref{cone} at $s=D$ has volume strictly smaller than ${\mathcal V}C(D)$.
If ${\mathcal V}\le a$, then $H$ is nonpositive there. Otherwise use the
decrease of $c$ and of $\frac{C}{c}$. The latter follows by differentiating
and using
\[
 C(t)\le \int_t^1 \frac{x}{t}q(x)\dd x
       =\frac{(1-t^2)q(t)}{(d-1)t}.
\]

For the last claim it remains to treat $\sqrt2D\le1$ and ${\mathcal V}>a$.
Put $x=\frac{D^2}{1-D^2}=\frac{1}{4v^2}\le1$. Then
\[
 {\mathcal V}[C(D)-C(\sqrt2D)]\ge
 \frac{{\mathcal V}q(D)(1-D^2)}{\sqrt2D(d-1)}
 [1-(1-x)^{\frac{d-1}{2}}].
\]
This follows by inserting the factor $\frac{t}{\sqrt2D}\le1$ in the
integral. The bracket is at least $\sqrt2D^2$. For $d\ge5$ use
$2x-x^2$ and $(2-x)(1+x)\ge2$. For $d=4$ use $x$ and
$x\ge\frac{1}{2}$. Thus the right side is at least
$\frac{\mathcal V q(D)(1-D^2)D}{d-1}=\frac{a}{2d}$.
It follows that $H(\sqrt2D)\le0$, as required.
\end{proof}

For each $s_j<1$ let $\nu_j$ be the fraction of azimuths
$\omega\in S^{d-1}\cap e_j^\perp$ with
$s_je_j+\sqrt{1-s_j^2}\omega\in Z$. Set $\nu_j=0$ for $s_j\ge1$.

\begin{lemma}\label{flux}
The spherical part satisfies
\[
 \int_{Z\cap\{T>0\}}(a-P(T))\dd\mu
       \le \sum_{s_j<1}H_+(s_j)\nu_j .
\]
\end{lemma}
\begin{proof}
On a patch where $T(u)=t=u\cdot e_i>0$ use the spherical field
\[
 Y_i=\frac{H_+(t)}{q(t)(1-t^2)}\nabla_S t.
\]
Since $|\nabla_S t|^2=1-t^2$ and $\Delta_S t=-(d-1)t$,
its divergence equals $\frac{H_+'(t)}{q(t)}$ almost everywhere.
This is at least $a-P(t)$ because $P$ is nondecreasing and $H(0)=0$.
The field vanishes near $t=1$ by $H(1)<0$ and has zero trace at $t=0$.

Apply the divergence theorem to the patches inside $Z$.
Write $f_i(u)=u\cdot e_i$. On the side where $f_i\ge f_j$ the outgoing conormal on the
interface is opposite to $\nabla_S(f_i-f_j)$. The two traces of
the scalar factor agree and are nonnegative, so the sum of the
two outgoing fluxes is nonpositive. At the exterior boundary
$u\cdot e_j=s_j$ we have $T\ge s_j\ge D$. By Lemma~\ref{cal}
the magnitude there is at most $\frac{H_+(s_j)}{c(s_j)}$.
The normalized area of this part of the boundary is $c(s_j)\nu_j$.
Summing proves the assertion. The patches have piecewise smooth
boundaries. Ties along lower-dimensional seams have zero boundary
area, and the positive part can equivalently be handled by splitting
at the zeros of $H$.
\end{proof}

\section{A subdivision of the flat part}\label{sec:flat}
We give the geometric estimate in a form that also identifies
the missing term at the finite crossing. Define
\[
 T_d(R)=\sum_{i,j=1}^d\min\{t_{\min(i,j)},R^2\}\lambda_i\lambda_j,
 \qquad \mathcal R_d(R)=\frac{\kappa_d}{\mathbb E T_d(R)^{-\frac{d}{2}}} .
\]
Here $\mathcal R_d(R)=\mathcal R_d$ whenever $R^2\ge t_d$.
In the notation at the site $p$ let
$\mathcal J_p=\{j:s_j<1,\ H(s_j)>0\}$.
By Lemma~\ref{cal}, $\ell_j<\sqrt2$ for $j\in\mathcal J_p$.
The midpoint $m_j=\frac{1}{2}\ell_j e_j$ then belongs to the
relative interior of the bisector facet in $H_p$. Indeed, for
any third site $z$ the parallelogram identity gives
$|z-m_j|^2\ge1-\frac{\ell_j^2}{4}>\frac{\ell_j^2}{4}$.

For $j\in\mathcal J_p$ take the part of that facet swept out by
the radial segments from $m_j$ to its visible spherical rim
at distance $R$ from zero. Call its cone from the origin $B_j$.
Each segment belongs to the facet by convexity. Rotational
integration in the bisector plane gives
\begin{equation}\label{rim}
 |B_j|-a\,\mu(\mathrm{dir}\, B_j)=\nu_jG(s_j),\qquad
 \mu(\mathrm{dir}\,B_j)=\nu_j C(s_j),
\end{equation}
where $\mathrm{dir}$ denotes the set of directions of nonzero
points. These cones have disjoint interiors. Let $F_p$ be the
remainder of the flat part of $H_p\cap RB$, i.e., the portion
over directions outside $Z$ after removal of these cones.
Define
\[
 \chi_p=\mu(\mathrm{dir}\,F_p)
       =1-\mu(Z)-\sum_{j\in\mathcal J_p}\nu_j C(s_j).
\]
All such decompositions are understood up to null sets.

\begin{lemma}[Comparison on the remainder]\label{flags}
One has $|F_p|\ge \mathcal R_d(R)\chi_p$.
\end{lemma}
\begin{proof}
First replace $RB$ by circumscribed polytopes whose facets
are tangent to it, lying in $(R+\varepsilon)B$, with
$\varepsilon\downarrow0$. Such polytopes are obtained from finite
nets of unit normals. Intersect each with $H_p$. Its facets are
bisectors or auxiliary facets. Coincidences can be avoided by a
generic rotation of the net.

In each face of the resulting polytope, choose its point nearest
zero. Decompose the face into cones from this point to its facets,
omitting zero-volume cones, and continue recursively. A resulting
simplex has vertices $0,x_1,\ldots,x_d$, where $x_i$ is the chosen
point of a face of codimension $i$ in a nested flag. For $i\le j$,
\[
 x_i\cdot x_j\ge |x_i|^2\ge\min\{t_i,R^2\}.
\]
The first inequality is the projection condition. If the face
is contained in an auxiliary plane, its distance is at least $R$.
Otherwise it is contained in at least $i$ bisectors. Its points
are equidistant from $i+1$ sites at mutual distances at least one.
The sum of their squared distances from their centroid is at
least $\frac{i}{2}$, giving the second inequality.

For the simplex with opposite face point $y=\sum_i\lambda_i x_i$,
the volume fraction in the half-unit ball is
$2^{-d}\mathbb E|y|^{-d}$. Indeed, uniform volume in the simplex
uses a uniform point of the opposite face and an independent
radial multiplier of distribution function $s^d$ on $[0,1]$.
Every point of the opposite face has norm at least $\frac{1}{2}$.
The intersection with the half-unit ball is exactly its angular
sector there. Thus the volume divided by the fraction of
directions is
\[
 \frac{\kappa_d}{\mathbb E|y|^{-d}}\ge \mathcal R_d(R).
\]

It remains to justify which simplices can be removed. Discard
the flags whose first facet is auxiliary. For a first facet
$j\in\mathcal J_p$, its chosen point is $m_j$. Remove precisely
the cones in this facet terminating at an auxiliary second face,
together with their cones from zero. In particular we have removed
whole flags, so the comparison just proved holds on the remainder.

For clarity, fix the bisector of such a $j$. On its ray
$m_j+t\omega$ the radial endpoint imposed by the auxiliary
polytope tends uniformly to $\sqrt{R^2-|m_j|^2}$. The endpoint
imposed by the other bisectors is independent of the approximation.
Equality of the latter endpoint with this limit occurs only on
a finite union of sections of the rim by other bisectors, of
azimuthal measure zero. The indicator of termination at an
auxiliary face therefore tends almost everywhere to visibility
of the rim. The same comparison on rays from zero gives
convergence for the first facets. All the radii involved are
bounded, so volume and angular measure converge by dominated
convergence. This proves the assertion for $F_p$.
\end{proof}

\begin{prop}[A bound retaining the bulk term]\label{bulk}
Let $U_R=X+RB$. In the range of Section~\ref{sec:sph} one has
\begin{align}
 W(v)-L_n(v)
 &\ge |K_v\setminus U_R|+
 \sum_{p\in X}\left(|F_p|-a\chi_p+
 \sum_{j\in\mathcal J_p}\nu_j[G(s_j)-H(s_j)]\right) \label{retained}\\
 &\ge |K_v\setminus U_R|+(\mathcal R_d(R)-a)\sum_{p\in X}\chi_p . \label{bulk2}
\end{align}
In the first sum all angular quantities use their own site as
origin.
\end{prop}
\begin{proof}
At one site the integral on $Z$ gives at least
$a(\mu(Z)-N_p)+bN_p-\sum_{j\in\mathcal J_p}\nu_jH(s_j)$
by Lemma~\ref{flux}. Add \eqref{rim} and the remaining volume
$|F_p|$. This gives the local version of \eqref{retained}.
The truncated Voronoi cells partition $U_R$, and $\sum_p N_p=1$.
Summing and using Lemmas~\ref{cal} and \ref{flags} proves both
inequalities.
\end{proof}

\section{The simplex constant and the radius range}\label{sec:rog}
For brevity put $S_d=\sum_i\lambda_i^2$ for uniform simplex
coordinates as in \eqref{defs}, and $p_d=\mathbb E(1+S_d)^{-\frac{d}{2}}$.
We show
\begin{equation}\label{density}
 \frac{\kappa_d}{2^d \mathcal R_d}
    =(d+1)2^{-\frac{d}{2}}p_d,\qquad
 p_4<0.52,\qquad p_d<0.498\quad(d\ge5).
\end{equation}
To prove the identity, consider a regular unit simplex with vertices
$0,y_1,\ldots,y_d$. The coning subdivision of the previous section
about each vertex is the barycentric subdivision, using the nearest
vertex regions. More explicitly, order its barycentric coordinates
in decreasing order. The region for each order has as vertices the
centroids of the successive initial subsets, as follows by taking
successive differences of the coordinates. In a simplex of this
subdivision based at zero the Gram entries of the other vertices
are $t_{\min(i,j)}$. The half-ball at each vertex meets only its
nearest vertex region. The fraction covered by the vertex half-balls
is therefore $2^{-d}\mathbb E T_d^{-\frac{d}{2}}$. Alternatively compute
the contribution at zero on the whole simplex. Its opposite face
has distance greater than $\frac{1}{2}$, and
$|\sum_i\lambda_i y_i|^2=\frac{1+S_d}{2}$. Multiplying the resulting
fraction by $d+1$ gives \eqref{density}.

\paragraph{Monotonicity.}
Take $d+1$ coordinates $\lambda_i$, put $S=\sum_i\lambda_i^2$ and
$S^{(i)}=\frac{S-\lambda_i^2}{(1-\lambda_i)^2}$.
Then
\[
 \sum_i (1-\lambda_i) S^{(i)}
 =(d+1)S+\sum_i\lambda_i\frac{S-\lambda_i}{1-\lambda_i}
 \le(d+1)S .
\]
Indeed under weights $\lambda_i$ the mean of $\lambda_i$ is $S$,
and the covariance of $\lambda_i$ with $\frac{1}{1-\lambda_i}$ is
nonnegative by the two-copy covariance identity. For $x\ge0$ the
functions $f_d(x)=(1+\frac{x}{d})^{-\frac{d}{2}}$ decrease with $d$, and are
decreasing and convex in $x$. Hence
\[
 f_{d+1}((d+1)S)\le f_d((d+1)S)
 \le\sum_i\frac{1-\lambda_i}{d} f_d(dS^{(i)}).
\]
Conditionally on $\lambda_i$, the normalized remaining coordinates
are uniform on the simplex with $d$ coordinates. Taking expectations
therefore yields $p_{d+1}\le p_d$.

\paragraph{The two initial estimates.}
Integration of monomials over a simplex gives
\[
 \mathbb E S_d=\frac{2}{d+1},\qquad
 \operatorname{Var} S_d=\frac{4(d-1)}{(d+1)^2(d+2)(d+3)}.
\]
For example $\mathbb E\prod_i\lambda_i^{m_i}=
\frac{(d-1)!\prod_i m_i!}{(d-1+\sum_i m_i)!}$ for nonnegative integers
$m_i$. A two-point law on $x=\frac{1}{d}$ and
$y=\frac{2(d+6)}{(d+2)(d+3)}$ with mass
$w=\frac{4d^2}{4d^2+(d-1)(d+2)(d+3)}$ at $x$ has these same moments.
The quadratic interpolating $f(t)=(1+t)^{-\frac{d}{2}}$ at $x$ and
matching value and derivative at $y$ majorizes $f$ for $t\ge x$,
since the error has sign $f'''(\xi)(t-x)(t-y)^2\le0$.
As $S_d\ge x$, this gives
\[
 p_4\le\frac{32}{95}\left(\frac{4}{5}\right)^2+
       \frac{63}{95}\left(\frac{21}{31}\right)^2<0.52,\qquad
 p_5\le\frac{25}{81}\left(\frac{5}{6}\right)^{\frac{5}{2}}+
       \frac{56}{81}\left(\frac{28}{39}\right)^{\frac{5}{2}}<0.498 .
\]
These comparisons require only squaring positive numbers.

\begin{proof}[Proof of Theorem~\ref{thm:chain}]
Since $T_d\le t_d<\frac{1}{2}$ and $\frac{\kappa_d}{\kappa_{d-1}}<\sqrt2$
for $d\ge4$, one has $s_d<\frac{1}{\sqrt{2}}$. By \eqref{density},
$s_4>0.48$. For $d\ge5$,
\[
 (2s_d)^{d-1}>
 U_d:=\frac{\kappa_d}{2\kappa_{d-1}}
       \frac{2^{\frac{d}{2}}}{0.498(d+1)} .
\]
For $d=5,6$, the first factor is $\frac{8}{15}$ and $\frac{5\pi}{32}$ respectively,
giving $U_d>1.002^{d-1}$. The recurrence for ball volumes gives
$\frac{U_{d+2}}{U_d}=\frac{2(d+1)^2}{(d+2)(d+3)}>1.002^2$. This proves the
claimed radius bounds.

At $v=s_d$ one has $R^2\ge t_d$, so $\mathcal R_d(R)=\mathcal R_d=a$.
For smaller $v$, each function
\[
 v\longmapsto
 \frac{\min\{t_i,\frac{1}{4}+v^2\}}{v^{\frac{2(d-1)}{d}}}
\]
is nonincreasing on $(0,s_d]$. On the nonconstant numerator
branch this follows from $v^2\le\frac{d-1}{4}$. Consequently
$\frac{\mathcal R_d(R)}{v^{d-1}}\ge\frac{\mathcal R_d}{s_d^{d-1}}$ by its defining expectation.
The local inequality in the proof of Proposition~\ref{bulk}
now gives \eqref{chainquota}. If $\dim K\ge2$ then $V_2(K)>0$, so
the expression in \eqref{normalized} is strictly decreasing and is positive for
$v<s_d$. In dimension one the hull has length at least $n-1$,
with equality precisely for consecutive unit gaps. The singleton case is immediate.
\end{proof}

\section{Transfer and explicit density bounds}\label{sec:transfer}
\subsection{Transfer to a larger ambient space}\label{sec:affinetransfer}

Write $W_j(v)$ and $L_{n,j}(v)$ for the parallel volumes of the
given hull and the unit chain in ambient dimension $j$.
If $\dim K\le k\le d$ and $k\ge3$, then
\begin{equation}\label{affinetransfer}
 W_d(v)\ge L_{n,d}(v)
 \qquad\left(0<v\le\frac{s_k}{\beta_{k-1}}\beta_{d-1}\right).
\end{equation}
Indeed, $\beta_j=\frac{\kappa_{j-1}}{\kappa_j}$ is log-concave. The extension
$\frac{\Gamma(1+\frac{x}{2})}{\sqrt{\pi}\Gamma(\frac{x+1}{2})}$
has concave logarithm since
$(\log\Gamma)''(z)=\sum_{\ell\ge0}(z+\ell)^{-2}$ decreases on
$z>0$. Thus $\frac{\beta_{d-j}}{\beta_{k-j}}\ge\frac{\beta_{d-1}}{\beta_{k-1}}$ for
$1\le j<k$. Intrinsic volumes do not depend on the ambient space.
The normalized Steiner polynomial
\[
 \frac{W_d(v)-\kappa_d v^d}{\kappa_{d-1}v^{d-1}}
 =\sum_{i=1}^k V_i(K)\prod_{j=1}^{i-1}\frac{\beta_{d-j}}{v}
\]
therefore dominates the same polynomial in dimension $k$ at
$s_k$. The latter is at least $n-1$ by the chain bound in
dimension $k$. We justify the use of $k=3$ below.

\paragraph{The radii in dimensions three through eight.}
We use the following strict lower bounds $\frac{s_k}{\beta_{k-1}}>c_k$.
\[
\begin{array}{c|cccccc}
 k &3&4&5&6&7&8\\ \hline
 c_k&0.70&0.64&0.59&0.55&0.517&0.492
\end{array}
\]
To check them by rational arithmetic, apply the simplex moment
formula to $S_k=\sum_i\lambda_i^2$. The multinomial theorem gives
\[
 \mathbb E S_k^j=\frac{(k-1)!\,j!}{(k+2j-1)!}
 [z^j]\left(\sum_{m=0}^j\frac{(2m)!}{m!}z^m\right)^k .
\]
Set $u_0=1$, $u_{j+1}=u_j\frac{k+2j}{4j+4}$. Expanding in
$1-S_k\in[0,1]$ gives
\[
 2^{\frac{k}{2}}p_k\le
 B_k:=\sum_{j=0}^{30}u_j\mathbb E(1-S_k)^j+
 \frac{u_{31}}{1-\frac{u_{32}}{u_{31}}}
\]
since successive ratios of the $u_j$ decrease. By \eqref{density}
it suffices to check
$\kappa_k>(k+1)B_k\kappa_{k-1}(c_k \beta_{k-1})^{k-1}$.

To include $k=3$, note that the regular simplex identity
in \eqref{density} applies also to a tetrahedron. Jensen's
inequality gives $p_3\ge(\frac{3}{2})^{-\frac{3}{2}}$, hence $s_3<\frac{1}{2}$.
The bound just verified gives $s_3>0.70\beta_2$, and
$\frac{1}{4}+s_3^2>\frac{3}{8}$. Thus the local proof applies at $v=s_3$
in dimension three. Indeed $\sqrt2 D>1$ so the last comparison
in Lemma~\ref{cal} is vacuous, and the other steps use only
the decrease of $c(t)$ and $\frac{C(t)}{c(t)}$, the flux calculation
and the flag comparison, all valid for $d=3$. In particular
$\mathcal R_3(R)=\mathcal R_3$ since $R^2>\frac{3}{8}$.

\paragraph{The finite crossing for a proper affine subspace.}
For $4\le d\le9$ the strong sausage alternative holds whenever
$\dim K<d$. To see this, use the following lower bounds $h_d$ on
the optimal number density, in order of increasing $d$,
\[
 2,\qquad\sqrt{8},\qquad4,\qquad8,\qquad16,\qquad\sqrt{512}.
\]
For $d=4,5,6$ take $\frac{1}{\sqrt{2}}D_d$, where $D_d$ consists of integer
vectors of even coordinate sum. In dimension seven take
$\mathbb Z^7+\frac{1}{2} C$, where $C$ is the binary code formed by
evaluating all eight linear functionals on the seven nonzero
vectors of $\mathbb F_2^3$. Each nonzero word has weight four.
For $d\ge8$ the union of $D_d$ and its translate by
$(\frac{1}{2},\ldots,\frac{1}{2})$, scaled by $\frac{1}{\sqrt{2}}$, has minimum
distance at least one since $\frac{\sqrt d}{2}\ge\sqrt2$ before
scaling. Its number density is $2^{\frac{d}{2}}$.

For each row below set $T=c_k \beta_{d-1}$. The last column is a
strict lower bound for $\frac{h_d L_{n_0,d}(T)}{n_0}$.
\[
\begin{array}{c|c|r|c}
 d&k&n_0&\text{lower bound}\\ \hline
 4&3&3&1.05\\
 5&4&3&1.045\\
 6&5&6&1.007\\
 6&4&3&1.30\\
 7&6&3&1.070\\
 8&7&3&1.038\\
 9&8&9&1.0002\\
 9&7&3&1.177
\end{array}
\]
In every row $h_d\kappa_{d-1}T^{d-1}>1$, so
$h_d L_{n,d}(T)>n$ for all $n\ge n_0$. The calculations in
\texttt{check\_affine\_transfer} square the positive quantities
and use $3.14159265<\pi<3.14159266$.
Since $\dim K\le n-1$, each $n\ge3$ with $\dim K<d$ admits a
row with $\dim K\le k$ and $n\ge n_0$. Use \eqref{affinetransfer}
up to $T$ and monotonicity of $W_d$ above $T$. Singletons and
pairs satisfy the chain inequality directly.

\subsection{Lower bounds on number density above dimension nine}
\label{sec:rank}
For $10\le d\le279$ we use the following additional packings.
Let $p$ be the least prime greater than $d$. In the hyperplane
$\sum_{i=0}^d x_i=0$ consider the integer vectors satisfying
\[
 \sum_{i=0}^d i^\ell x_i\equiv0\pmod p\qquad(1\le\ell<j),
 \qquad 1\le j<p.
\]
The original integer lattice in the hyperplane has covolume
$\sqrt{d+1}$ by the Gram determinant of $e_i-e_0$ for $1\le i\le d$.
The congruences increase this by a factor at most $p^{j-1}$.
A vector of squared norm below $2j$ would have
$\sum_i |x_i|<2j$. Its positive and negative parts then define
two multisets of indices of the same cardinality below $j$.
By Newton's identities over $\mathbb F_p$ the congruences give
identical monic polynomials with these multisets of roots.
Since $p>d$, the multisets agree and the vector is zero.
Rescaling by $\frac{1}{\sqrt{2j}}$ and using the two-coset construction
above therefore gives $\rho_d\ge h_d$ where
\[
 h_d^2=\max\left\{2^d,\max_{1\le j<p}
      \frac{(2j)^d}{(d+1)p^{2j-2}}\right\}.
\]

\section{Using the perpendicular directions in the facet bound}
\label{sec:perp}

\begin{prop}\label{two-thirds}
For $10\le d\le279$ the strong alternative holds for every
radius if, at each site $p$, the sites of $X\cap(p+\sqrt5 B)$
lie in some affine space of dimension $\lfloor\frac{2d}{3}\rfloor$.
\end{prop}
\begin{proof}
Assume $n\ge3$. With $h_d$ as in Section~\ref{sec:rank}, use
one of the two pairs
\[
 (k,n_0)=\left(\left\lfloor\frac{d}{2}\right\rfloor,3\right)
 \quad\text{or}\quad
 \left(\left\lfloor\frac{2d}{3}\right\rfloor,
                   \left\lfloor\frac{d}{2}\right\rfloor+2\right).
\]
Use the first if $n\le\lfloor\frac{d}{2}\rfloor+1$, the second
otherwise. Then $n\ge n_0$ and each such neighborhood lies in
an affine $k$-space $E$ since $\dim K\le n-1$ in the first case.
Let $T$ be the smallest positive multiple of $10^{-6}$ with
$(n_0-1)h_d\kappa^-_{d-1}T^{d-1}> n_0$, where $\kappa_i^-$
uses $\pi=3.14159265$ in the ball volume recurrence.
Then $L_n(T)>\frac{n}{\rho_d}$. We prove $W(v)\ge L_n(v)$ at the
slightly larger radius $v=\frac{2000}{1999}T$ to obtain a
margin for the projection argument. Use the notation of the
spherical calculation, and write $b'=d-k$.

\paragraph{Reduction to the flat cones.}
The program verifies $\frac{1}{2}<v<1$ and
$2\beta_d(1-D^2)^{\frac{d-1}{2}}<D$.
Thus the cap estimate in Lemma~\ref{cal} gives $C(D)<\frac{1}{2d}$
and hence $G(D)>0$. Also $\frac{G(s)}{C(s)}$ is nondecreasing for $D\le s<1$.
Indeed the volume per solid angle of a cone over a disk in a plane
at distance $Rs$ is $\frac{\kappa_d}{\mathbb E|y|^{-d}}$ for a uniform
base point $y$, and $\frac{|y|^2}{R^2}=s^2+(1-s^2)U$ with
$U$ distributed as the squared radius in a unit $(d-1)$-ball.
Consequently the proof of \eqref{retained} permits removing
the rim cones $B_i$ for \emph{all} $\ell_i<\sqrt2$, since
$G(s_i)\ge H_+(s_i)$. On the remaining flat cones we prove
$\mathbb E|y|^{-d}\le\frac{\kappa_d}{a}$ for uniform base points, which
will finish the proof.

\paragraph{Description of a base.}
Translate the site to zero. Only sites at distance at most
$2R<\sqrt5$ can cut its cell in $RB$. The cell of this restricted
set is a product of its cell in $E$ with $E^\perp$. We use this
product only inside $RB$. The spherical flux still uses all sites. Consider first a bisector at distance
$\frac{\ell_i}{2}<\frac{1}{\sqrt{2}}$ and put $m=m_i$. After the rim cones are
removed, its base splits into cones from $m$ to
\[
 \{x+z:x\in\Gamma,\ |x|\le R,\ z\in E^\perp,\
                       |z|^2\le R^2-|x|^2\},
\]
where $\Gamma$ runs through the $(k-2)$-faces of the bisector
facet in $E$. Indeed the rays from $m$ terminate either at the
spherical rim or at one of these faces extended in $E^\perp$.
The cone height is constant on each piece. Thus the base point is
$y=m+S(x+z-m)$, where $S$ has density $(d-1)s^{d-2}$ on $[0,1]$,
and $x$ has density proportional to $(R^2-|x|^2)^{\frac{b'}{2}}$
on the indicated part of $\Gamma$. Given $x$, $z$ is uniform
in its perpendicular ball. In particular
${U_\perp}=\frac{|z|^2}{R^2-|x|^2}$ has law $\operatorname{Beta}(\frac{b'}{2},1)$,
independently of $x,S$. Here $\operatorname{Beta}(u,w)$ has
density proportional to $t^{u-1}(1-t)^{w-1}$ on $[0,1]$. We have
\[
 1-\frac{|y|^2}{R^2}
 \le c_0(1-S^2)+S^2(1-{U_\perp})\left(1-\frac{|x|^2}{R^2}\right),
 \qquad c_0=1-\frac{1}{4R^2}.
\]

\paragraph{A weighted flag comparison.}
Omit pieces of zero $(k-2)$-volume. Subdivide $\Gamma\cap RB$
as in Lemma~\ref{flags} into simplices with vertices $x_2,\ldots,x_k$.
For precision one may first cut by polytopes between
$(R-\varepsilon)B$ and $RB$ in $E$, with $R-\varepsilon>\frac{1}{\sqrt{2}}$.
Thus $x_i\cdot x_h\ge t_{\min(i,h)}$ also for flags involving
cutting planes. Passing to the limit is justified by bounded
convergence since $|y|\ge\frac{1}{2}$.
For $x=\sum_{i=2}^k\lambda_i x_i$ put $j=\lfloor\sqrt d\rfloor$
and $P=\sum_{i=j+1}^k\lambda_i$. Then
\[
 |x|^2\ge\frac{1}{3}+\left(t_{j+1}-\frac{1}{3}\right)P^2.
\]
For ordinary uniform volume on this simplex, $P$ has
law $\operatorname{Beta}(k-j,j-1)$ independently of the normalized
weights within the two groups. This follows by the simplex change
of variables. Fixing these normalized weights, $x$ is affine in
$P$, so $g(P)=R^2-|x|^2$ is nonnegative and concave.
Consequently $\frac{g(P)}{1-P}$ is nondecreasing. The density tilted
by $g(P)^{\frac{b'}{2}}$ divided by the density of
$\operatorname{Beta}(A,B)$, where
\[
 A=k-j,\qquad B=j-1+\frac{b'}{2},
\]
is therefore nondecreasing. By the covariance inequality, every
decreasing function of $P$ has expectation under the tilted law
at most its expectation under this beta law.

Put $q=\frac{7}{10}$, $C_*=\frac{t_{j+1}-\frac{1}{3}}{R^2}$,
$G_*=1-\frac{1}{3R^2}+C_*q^2$, $H_*=2C_*q$. Using $P^2\ge 2qP-q^2$,
it suffices to check
\begin{equation}\label{perp-test}
 a\,\mathbb E(1-W)^{-\frac{d}{2}}<\kappa_d R^d,\qquad
 W=c_0(1-S^2)+S^2(1-{U_\perp})(G_*-H_*P),
\end{equation}
where $P\sim\operatorname{Beta}(A,B)$ is independent of $S,{U_\perp}$.
Indeed the integrand is decreasing in $P$. For the remaining
bisectors, $\ell_i\ge\sqrt2$, take the whole base and condition
on its projection $x$ to $E$. Now $|x|^2\ge\frac{1}{2}$, so the left
radial deficit $1-\frac{|y|^2}{R^2}$ is at most $(1-{U_\perp})(1-\frac{1}{2R^2})$.
This is bounded by $W$ since $1-\frac{1}{2R^2}\le G_*-H_*\le c_0$.

\paragraph{Positive recurrences.}
Write $(u)_i$ for the rising factorial. Put $Z=G_*-H_*P$ and set
\[
 (I_i,J_i)=\frac{(\frac{d}{2})_i}{(1+\frac{b'}{2})_i}
          \mathbb E\big[(1,1-P)Z^i\big],\qquad
 M_i=\frac{(\frac{d}{2})_i}{i!}\mathbb E W^i .
\]
Start with $I_0=M_0=1$, $J_0=\frac{B}{A+B}$.
For $i\ge1$ put $p_i=d+2i-2$, $u_i=\frac{p_i}{b'+2i}$. Then
\[
\begin{aligned}
 I_i&=u_i\big[(G_*-H_*)I_{i-1}+H_*J_{i-1}\big],\\
 J_i&=\frac{B I_i+iG_*u_iJ_{i-1}}{A+B+i},\\
 M_i&=\frac{p_i c_0 M_{i-1}+(d-1)I_i}{d-1+2i}.
\end{aligned}
\]
The first follows by multiplication by $Z$. The second follows
by integrating the derivative of $P^A(1-P)^B Z^i$.
For the third expand $W^i$, using $\mathbb E(1-{U_\perp})^h=\frac{h!}{(1+\frac{b'}{2})_h}$
and $\mathbb E S^{2h}(1-S^2)^{i-h}
=\frac{(\frac{d-1}{2})_h(i-h)!}{(\frac{d+1}{2})_i}$. Separating the term $h=i$
gives the displayed recurrence.

The function \texttt{check\_rank\_two\_thirds} verifies
$0<G_*-H_*<G_*\le c_0$ and uses upward rounding of these
three positive coefficients, $H_*$ and each recurrence output
at mesh $10^{-20}$. With $N=1200$ it checks
$\frac{c_0(d+2N)}{2N+2}\le0.9$. As $0\le W\le c_0$, this bounds
the ratio of successive $M_i$ from $i=N$ onward. The program
checks \eqref{perp-test} by replacing the expectation by
$\sum_{i=0}^N M_i+9M_N$ and squaring. This completes the comparison.
\end{proof}

\section{Nearly isometric projections}\label{sec:thin}
We prove the second assertion of Theorem~\ref{thmb}. Set
$m=m_d$, $\sigma=0.99995$ and $\delta=0.9995$.
We can assume $n\ge m+2$. The previous sections give radii
$T=\delta v_0$ such that
\begin{equation}\label{margin}
 T\ge r_n,\qquad \beta_{d-1}\ge T,\qquad
 W_d(v_0)\ge L_{n,d}(v_0)
\end{equation}
for \emph{every} unit-separated set of $n$ sites of affine dimension
at most $m$, with the last inequality referring to that set.
For $4\le d\le9$ take $v_0=c_{d-1}\beta_{d-1}$.
At $T$ the tests $h_d\kappa_{d-1}T^{d-1}>1$ and
$h_d L_{d+1,d}(T)>d+1$ are checked in
\texttt{check\_affine\_transfer}. For $10\le d\le279$ take $v_0$
from the second pair in Proposition~\ref{two-thirds}.
Here $\beta_{d-1}>1$ by the ball recurrence and $v_0<1$.

Write $\Pi$ for the projection in the hypothesis. We use
$V_i(\Pi K)\le V_i(K)$. To see this for a projection dropping
one coordinate, scale that coordinate by $s\in[-1,1]$.
For each fixed $i$-space, the $i$-volume projected there is
convex in $s$. Indeed the moving coordinate projects in one fixed
direction. Over every fiber parallel to that direction the length
is a supremum of affine functions minus an infimum of affine
functions, with fixed transverse projection. The zero projected
direction gives constant volume. By the Kubota formula
\cite{Schneider} the average is proportional to $V_i$ and is even
by reflection. Its minimum is therefore at zero. Iterate this
argument for general $\Pi$.

Let $B_i=\frac{\kappa_{d-i}}{\kappa_{d-1}T^{i-1}}$.
Apply \eqref{margin} to $\sigma^{-1}\Pi X$. By homogeneity,
\[
 n-1\le\sum_{i=1}^d B_i\delta^{i-1}\sigma^{-i}V_i(K)
 \le \frac{V_1(K)}{\sigma}
       +\frac{\delta}{\sigma^2}\sum_{i=2}^d B_i V_i(K).
\]
Here $B_1=1$ and $B_2\ge1$.
Take a diameter segment $I$ of length $\ell\ge1$, let $P$ be
projection perpendicular to it and put $w=\operatorname{diam}(PK)$,
$Y=V_1(PK)$. Then
\[
 V_1(K)\le\ell+Y,\qquad 2V_2(K)\ge\ell Y,\qquad Y\ge w.
\]
The first follows from containment in a translate of $I+PK$.
For the second compare the coefficient of $v^{d-2}$ in
\[
 |K+tI+vB|=|K+vB|+t\ell\,|PK+vB^{d-1}|_{d-1},\quad t\ge0.
\]
The derivative of $V_2(K+tI)$ at $t=0$ is $\ell Y$, at most
$2V_2(K)$ by monotonicity of mixed volumes and $I\subset K$.

If $w>\frac{1}{2}$ these estimates give $V_1(K)\le6 V_2(K)$.
Since $6(\sigma^{-1}-1)<1-\frac{\delta}{\sigma^2}$,
the preceding Steiner sum at $T$ is at least $n-1$.
If $w\le\frac{1}{2}$, order the sites along $I$. Consecutive
projected gaps are at least $\sqrt{1-w^2}$, whence
\[
 V_1(K)+B_2 V_2(K)\ge \ell\left(1+\frac{w}{2}\right)
 \ge (n-1)\sqrt{1-w^2}\left(1+\frac{w}{2}\right)\ge n-1 .
\]
The last inequality follows by squaring on $[0,\frac{1}{2}]$.
This proves the desired comparison at $T$ in both cases.
Finally $1-0.0099^2>\sigma^2$, which proves the stated diameter
criterion by Pythagoras.

\section{A condition on sets of nearest sites}\label{sec:nearest}
For $4\le d\le279$ use the first column whose upper endpoint
is at least $d$ in the following table.
\[
\begin{array}{c|rrrrrrrrr}
 \text{upper endpoint}&9&21&39&59&99&139&179&219&279\\ \hline
 c&49&26&23&20&18&16&15&14&13\\
 100t&58&70&76&80&85&89&91&93&95
\end{array}
\]
Put $k=\lfloor\frac{cd}{100}\rfloor$.
The last assertion of Theorem~\ref{thmb} holds even if the
distance cutoff is decreased to $\sqrt{\frac{1}{4}+t^2}$ and the
dimension bound increased to $k$. This test concerns only the
sites tied for \emph{minimum} distance. It puts no direct
restriction on the total number of sites in the ball.

\begin{proof}
Take $n_0=d+1$ for $d\le9$ and $n_0=\lfloor\frac{d}{2}\rfloor+2$
otherwise. The case $n<n_0$ follows from the first assertion.
Let $v$ be the least positive multiple of $10^{-6}$ satisfying
$(n_0-1)h_d\kappa_{d-1}^- v^{d-1}>n_0$, so $v>r_n$.
The program checks $\frac{1}{2}<v\le t$. Put $R=\sqrt{\frac{1}{4}+v^2}$.

In Lemma~\ref{flags}, a face of codimension $i>k$ must have
distance at least $R$ from the site. This is automatic for faces
on an auxiliary plane. Otherwise the normals of its bisector
planes span an $i$-space. A point of that face at distance below
$R$ would have nearest sites of affine dimension at least $i$.
Thus in the Gram comparison replace $t_i$ by $R^2$ for every
$i>k$. Let $Q$ be the resulting quadratic form on the probability
simplex, so that it suffices to check
\begin{equation}\label{nearcheck}
 a\,\mathbb E(1-Z_1)^{-\frac{d}{2}}<\kappa_d R^d,
 \qquad Z_1=1-\frac{Q}{R^2}.
\end{equation}
The same argument applies when some sites have no such faces.

Here are the recurrences for the check. Put
$c_i=1-\frac{t_i}{R^2}$ for $1\le i\le k$. In the uniform simplex,
the ratios $\frac{\sum_{j>i}\lambda_j}{\sum_{j\ge i}\lambda_j}$
are independent variables $U_i$ with densities $(d-i)u^{d-i-1}$
on $[0,1]$, by successive conditioning on the first coordinate.
The minimum-index structure of the Gram matrix gives
\[
 Z_{k+1}=0,\qquad Z_i=c_i(1-U_i^2)+U_i^2 Z_{i+1}.
\]
In particular $0\le Z_i\le c_i$. For
$M_{i,j}=\frac{(\frac{d}{2})_j}{j!}\mathbb E Z_i^j$ use $M_{i,0}=1$,
$M_{k+1,j}=0$ for $j>0$. Integrating the derivative of
$u^{d-i}[c_i+(Z_{i+1}-c_i)u^2]^j$ gives
\[
 M_{i,j}=\frac{(d-i)M_{i+1,j}+(d+2j-2)c_i M_{i,j-1}}{d-i+2j}.
\]
The function \texttt{check\_nearest\_faces} runs this recurrence
downwards in $i$ and upwards in $j$ to $N=1200$, rounding each
$c_i$ and each result upwards on the grid $10^{-20}$.
Since $c_1\frac{d+2N}{2N+2}\le0.9$, the sum of
$M_{1,j}$ for $j>N$ is at most $9M_{1,N}$. The squared test
\eqref{nearcheck} with this upper bound proves the claim.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thmb}]
Section~\ref{sec:affinetransfer} proves the first assertion for
$d\le9$. For $d\ge10$ it is a special case of the third assertion,
which is Proposition~\ref{two-thirds}. Section~\ref{sec:thin}
gives the second assertion. For its diameter criterion use
$\sqrt{1-0.0099^2}>0.99995$. The preceding nearest-site
comparison proves the fourth assertion.
\end{proof}

\section{Counting nearby sites in dimensions four through nine}\label{sec:annulus}

For $4\le d\le9$ there is also an all-parameter result independent
of the affine rank. Use the following radii and integers.
\[
\begin{array}{c|rrrrrr}
 d &4&5&6&7&8&9\\ \hline
 1000v &507&528&552&544&544&573\\
 N&5&7&8&13&19&17
\end{array}
\]
If each site has at most $N-1$ other sites at distances less than
$2R=2\sqrt{\frac{1}{4}+v^2}$, the strong alternative holds for every
radius. In particular it holds whenever $n\le N$.
By the proper affine subspace result we may take $n\ge d+1$.
The certificate below checks $h_d a>1$ and
$h_d L_{d+1,d}(v)>d+1$, so it suffices to prove the local
inequality \eqref{chainquota} at this one radius. Here $h_d$ is the
number density lower bound used in Section~\ref{sec:affinetransfer}.

\paragraph{Removing distant directions.}
The following argument works in the entire range of Section~\ref{sec:sph}. At a fixed site put
$F(E)=\int_{T_E>0}(P(T_E)-a)\dd\mu$,
where $T_E(u)=\max(\{0\}\cup\{u\cdot e:e\in E\})$ for a finite set
of unit vectors, so $T_{\varnothing}=0$. Adding a direction cannot decrease $F$.
Indeed, for a new direction $e$ write
$u=e\sin\phi+\omega\cos\phi$, $0<\phi<\frac{\pi}{2}$.
For each azimuth the old maximum is a positive part of a maximum
of functions $A\sin\phi+B\cos\phi$ with $A^2+B^2\le1$.
The old zero set on this meridian is an interval
$[\beta,\alpha]$ up to endpoints, since it is an intersection
of linear inequalities in $\tan\phi$. If it has zero length there is no loss.
On $\phi\ge\alpha$ the old maximum is at most
$\sin(\phi-\alpha)$ by resolving each linear form in the frame
at $\alpha$. On $[\beta,\alpha]$ it vanishes. Let $f(\phi)=P(\sin\phi)$,
$w(\phi)=\cos^{d-2}\phi$ on $[0,\frac{\pi}{2}]$, and zero beyond for $w$.
The gain is at least
\[
 \int_{\beta}^{\alpha}(f(\phi)-a)w(\phi)\dd\phi
 +\int_{\alpha}^{\frac{\pi}{2}}(f(\phi)-f(\phi-\alpha))w(\phi)\dd\phi .
\]
If $f(\beta)\ge a$ this is nonnegative. Otherwise it suffices to
put $\beta=0$. In that case the expression equals
\[
 \int_0^{\frac{\pi}{2}} f'(\theta)\int_0^\alpha w(\theta+y)\dd y\dd\theta
 -(a-b)\int_0^\alpha w(y)\dd y .
\]
After division by the last integral its minimum is at
$\alpha=\frac{\pi}{2}$, since $\frac{w(\theta+y)}{w(y)}$ is nonincreasing in $y$.
There the sign is that of $\int_0^1(P-a)q=-H(1)>0$.

Call the sites at distances $\ell_i<2R$ near. The radial loss
due to the bisectors from the lower bound $P(T)$ is independent
of all other directions. Indeed only near bisectors cut the ball,
and on every cut ray $P(T)={\mathcal V}$ even if $T$ uses only near sites.
Thus in the local surplus we can discard all distant directions
by the preceding monotonicity.

More precisely, if $\rho(u)$ is the radius of the cell cut off
at $R$, the local excess in \eqref{chainquota} is bounded below by
\[
 F(E)-\int_{Z^c}({\mathcal V}-\kappa_d\rho(u)^d)\dd\mu .
\]
Only the first term changes when distant directions are restored.
This observation will be used again in Section~\ref{sec:sparse}.

\paragraph{Weighted angular regions.}
For near sites put $x_i=\min(\ell_i,\frac{5}{4})$. Split the positive
directions by the largest value of $\frac{u\cdot e_i}{x_i}$.
In the region of $j$ put $x=x_j$ and $t=u\cdot e_j$.
The retained radial volume is at least
$\min\{P(t),\kappa_d(\frac{x}{2t})^d\}$.
Write $s=\cos\angle(e_i,e_j)$ for $i\ne j$.
The separation condition and $\ell_i,\ell_j\in[1,1.53]$
give $s<\frac{4}{5}$ by maximizing
$\frac{\ell_i^2+\ell_j^2-1}{2\ell_i\ell_j}$ at the four corners.
Thus $x_i-xs>0$. With $f_i$ the normalized projection of
$e_i$ on $e_j^\perp$, the region on the azimuth $\omega$
begins at $t=\frac{U}{\sqrt{1+U^2}}$, where
\[
 U=\max\big(\{0\}\cup\{c_i\omega\cdot f_i:i\ne j\}\big),
 \qquad c_i=\frac{x\sqrt{1-s^2}}{x_i-xs}.
\]
Zero projections give zero terms. The surplus on this meridian,
in units of $a$, is at least
\[
 J_x(U),\qquad
 J_x(z)=\int_{\frac{z}{\sqrt{1+z^2}}}^1
   \left(\frac{\min\{P(t),\kappa_d(\frac{x}{2t})^d\}}{a}-1\right)q(t)\dd t .
\]
One has $J_1(0)=0$ by Lemma~\ref{cal}, and $J_x$ increases
pointwise with $x$. Since $b<a<{\mathcal V}$, its successive monotonicities
in $z$ are increasing, decreasing, then increasing to zero, the
last interval being absent for $x\ge\lambda=2(\frac{a}{\kappa_d})^{\frac{1}{d}}$.
Consequently $J_x\ge0$ for $x\ge\lambda$. The table gives
$\lambda<\frac{5}{4}$.

For $x<\lambda$ one has $x=\ell_j$ and
\[
 c_i\le M(x)=\frac{x\sqrt{1-\frac{x^2}{4}}}{1-\frac{x^2}{2}}.
\]
Indeed $c_i$ increases with $s$ since $x-x_i s>0$.
If $x_i=\ell_i$, substitution of the separation bound gives
$1+c_i^2\le\frac{4x_i^2}{(x_i^2+1-x^2)^2}$, largest at $x_i=1$.
Otherwise $\frac{c_i}{x}\le\frac{\frac{3}{5}}{\frac{5}{4}-\frac{4x}{5}}$, at most
$\frac{\frac{7}{10}}{1-\frac{x^2}{2}}$ by a quadratic comparison.
The function $M$ increases on $[1,\frac{5}{4}]$.

\paragraph{The scalar test.}
Cover $1\le x<\lambda$ by intervals $[A,B]$ and use
$M=M(B)$. Let $z_*$ minimize $J_A$ and put $-m=J_A(z_*)$.
Use the lower bound $\widetilde J(z)=J_A(\min\{z,z_*\})$.
Choose $0\le l<h$ with $h$ past the first maximum of $\widetilde J$
and $0<g\le\min(\widetilde J(l),\widetilde J(h))$. Write
$p=\Pr(U\ge l)$, $r=\Pr(U\ge h)$, and
$\tau=\frac{4(h-l)}{\pi M}$.
The function $U$ is $M$-Lipschitz on the azimuthal sphere.
The shorter great-circle arc between two independent uniform
points has mean length $\frac{\pi}{2}$. Its expected length in the band
$l\le U<h$ is $(\frac{\pi}{2})(p-r)$ by rotation invariance.
If the endpoints are on opposite sides this length is at least
$\frac{h-l}{M}$. Hence $p-r\ge\tau r(1-p)$.
When $p\le1-\frac{m}{\tau g}$ we obtain
$\mathbb E\widetilde J(U)\ge g(p-r)-mr\ge0$.

In all remaining cases $gp\ge g-\frac{m}{\tau}$ and $gp=g$ if $l=0$.
Define $D_*(z)=0$ if $z\le h$ and $D_*(z)=(g-\widetilde J(z))_+$
otherwise. Since $D_*$ is nondecreasing,
the maximum defining $U$ gives
\[
 \mathbb E\widetilde J(U)\ge gp-(N-2)\mathbb E D_*(MZ).
\]
Here $Z$ is a coordinate of a uniform point on $S^{d-2}$.
The program \texttt{check\_annulus} verifies positivity using
the upper sum on the 160 equal subintervals of $0\le Z\le1$,
with exact cap probabilities enclosed by rational intervals.
The tuples in the program specify $(1000B,100l,100h)$,
starting at $A=1$ and reusing the preceding $B$ as $A$.
This proves the local inequality after summing the regions.

\paragraph{Evaluation of the integrals.}
For $s=AD$ put
\[
 B(t)=\frac{\mathcal V}{a} C(t)
       -\frac{R^d}{dv^{d-1}}t(1-t^2)^{\frac{d-1}{2}} .
\]
Then for $t=\frac{z}{\sqrt{1+z^2}}$,
\[
 J_A(z)=
 \begin{cases}
 B(D)-B(s)+\frac{1}{2}-C(t)-\frac{d-1}{d}vz,&t\le D,\\
 (\frac{\mathcal V}{a}-1)C(t)-B(s),&D<t\le s,\\
 \frac{A^d}{2d(2vz)^{d-1}}-C(t),&s<t .
 \end{cases}
\]
These formulas follow from \eqref{cone} and the integral of $Pq$
in Lemma~\ref{cal}. For $A<\lambda$ the minimum is at
$z=\frac{A}{\sqrt{\lambda^2-A^2}}$. For cap probabilities in dimension
$r$, start at $C_2(t)=\frac{\arccos t}{\pi}$ or
$C_3(t)=\frac{1-t}{2}$ and integrate by parts to get
\[
 C_{r+2}(t)=C_r(t)
   -\frac{\kappa_{r-1}}{r\kappa_r}t(1-t^2)^{\frac{r-1}{2}} .
\]
The code encloses these quantities with outward rounding at
mesh $10^{-36}$. It uses integer roots and two half-angle
reductions followed by 28 terms of the alternating arctangent
series with the next term as an error bound.

\section{A bound in terms of the number of directions}\label{sec:sparse}
The flux across the interfaces in Lemma~\ref{flux} yields
a further local criterion. Write $Q=(1-D^2)q(D)$.
\begin{prop}\label{dircount}
Suppose $d\ge5$, $v<1$ and
\[
 2b\le a,\qquad
 Q\left(\frac{1}{(d-1)D}+\frac{D}{2}\right)\le\frac{1}{2d}.
\]
The local bound \eqref{chainquota} holds at a site with $m$ distinct
directions to sites of distance less than $2R$ if
\begin{equation}\label{sparse-test}
 m Q\left(1+\frac{2}{(d-1)D^2}\right)\le\frac{1}{2\pi}.
\end{equation}
\end{prop}
\begin{proof}
By the removal argument of Section~\ref{sec:annulus}, it
suffices to show that the lower estimate $F(E)$ minus the loss
on the cut rays is nonnegative for the near directions alone.
All flux and flat-cone estimates below apply to exactly this
lower estimate. If $m=0$ it is zero. For $0\le t\le D$ we have
\[
 J(t):=H(t)-\frac{a}{2} t q(t)(1-t^2)\ge0.
\]
Indeed $J(0)=0$ and $J(D)\ge0$ by the cap estimate in
Lemma~\ref{cal}. Also $\frac{J'(t)}{a q(t)}=\frac{1+dt^2}{2}-\frac{P(t)}{a}$
is concave in $t^2$ and nonnegative at zero.
Thus $J$ first increases and then decreases, allowing empty intervals.

Use the distributional measure
$M_T=\Delta_S T+(d-1)T$, with normalized area as reference.
It is nonnegative, supported on the interfaces of the linear
pieces of $T$. Indeed, inside each piece the expression vanishes,
and integration by parts gives the norm of the jump of the
gradient as density on each interface, with area normalized by
$d\kappa_d$. The same statement holds for any maximum of
finitely many linear functions. In particular
$\int U\dd M_T=\int T\dd M_U$ for any two such functions,
by integration by parts. Since $\{T<D\}\subset Z$, the
interface terms discarded in Lemma~\ref{flux} give a surplus
of at least
\[
 \frac{a}{2}\int_{0<T<D}T\dd M_T.
\]
For the complementary integral, integration by parts with
$T\mathbf{1}_{T\ge D}$, approximating the indicator by
nondecreasing Lipschitz functions, gives
\[
 \int_{T\ge D} T\dd M_T
 \le\int_{T\ge D}(dT^2-1)\dd\mu
 \le m\int_D^1(dt^2-1)q(t)\dd t=mD Q.
\]
For the middle inequality we enlarged each maximizing piece
to its cap, using $dD^2\ge1$ since $v<1$.

If two distinct bisectors meet inside $RB$, the triangle of
their two sites and the origin has circumradius at most $R$
by orthogonal projection. Its angle $\theta$ at the origin
therefore satisfies $\sin\theta\ge D$.
Let $U$ be the maximum of zero and the two corresponding linear
forms with unit gradients. Since $0\le U\le T$,
\[
 \int T\dd M_T\ge\int U\dd M_T
 =\int T\dd M_U\ge\int U\dd M_U
 = d\int U^2\dd\mu-\mu\{U>0\}=\frac{\sin\theta}{2\pi}.
\]
For the last equality, the squared projection onto the plane
of these gradients has mean $\frac{2}{d}$, independently of its angle.
Each of the two positive pieces contributes
$\frac{1}{2\pi}\int_{-\frac{\pi}{2}}^{\frac{\theta}{2}}(2\cos^2 t-1)\dd t$.

The loss on the remaining flat part in \eqref{retained} is
at most $a\mu(Z^c)\le am C(D)\le \frac{amQ}{(d-1)D}$.
The interface surplus covers this by \eqref{sparse-test}.
If no two bisectors meet inside $RB$, each visible bisector
disk is complete. Thus its cone contributes the full $G(s_i)$,
which dominates $H_+(s_i)$ since $G(D)=H(D)\ge0$ and
$\frac{G(s)}{C(s)}$ is nondecreasing, as shown in the proof of
Proposition~\ref{two-thirds}. This proves the local bound
also in that case.
\end{proof}

In dimensions $36\le d\le279$, take
$n_0=\lfloor \frac{2d}{3}\rfloor+2$ and use the first positive multiple
$v$ of $10^{-6}$ with
$(n_0-1)h_d\kappa^-_{d-1}v^{d-1}>n_0$.
For $n\ge n_0$ this gives $v>r_n$, and for $n<n_0$ the affine
bound already suffices. The function \texttt{check\_sparse}
verifies $v<1$ and the hypotheses of Proposition~\ref{dircount}
with $m=2^{\frac{d}{7}}$. It squares the comparisons, using
$Q^2=(\frac{(d-1)\beta_d}{d})^2(1-D^2)^{d-1}$, and takes seventh powers
to remove the remaining fractional exponent.

\subsection{A necessary condition for local deficit}\label{sec:visibility}
The following estimate addresses the dense case directly. Keep
the radius $v$ just chosen, and put $\zeta=\mu(Z)$.
\begin{prop}\label{visibility}
In dimensions $60\le d\le279$, a failure of \eqref{chainquota} at
a site implies
\begin{equation}\label{vis}
 \zeta<3\frac{a}{\mathcal V}<0.0006,\qquad
 \sum_{s_j<1} C(s_j)\ \ge\ 1-\zeta .
\end{equation}
In particular \eqref{chainquota} holds if there are at most $1.143^d$
other sites at distance below $2R$.
\end{prop}
\begin{proof}
Write ${\theta_0}=\arccos D$ and $u=\mu\{T\ge D\}$, using all directions.
Suppose that there is a deficit. Then two bisectors meet inside
$RB$, by the complete disk case of Proposition~\ref{dircount}.
In its proof bound the interface tail by $(d-1)u$ and the flat
loss by $au$ since $Z^c\subset\{T\ge D\}$. The same
calculation shows that
\[
 u>\frac{D}{2\pi(d+1)}.
\]
Indeed the available surplus before the flat loss is at least
$\frac{a}{2}\big[\frac{D}{2\pi}-(d-1)u\big]$.

Let $\gamma$ be the angular radius of a spherical cap of measure $u$.
The set $\{T\ge D\}$ is a nonempty union of caps of radius ${\theta_0}$,
so $\gamma\ge {\theta_0}$. The following scalar bounds are verified below.
\begin{align}
 3\frac{a}{\mathcal V} &<\min\left\{0.0006,\frac{D}{2\pi(d+1)}\right\},
 &\frac{R}{0.4v}\left(1+\frac{v}{d}\right)&<3,\label{vone}\\
 (0.84)^{\frac{d-1}{2}}&>
      \left(1+\frac{d}{v}\right)(\sin {\theta_0})^{d-1},
 &1.143^d\frac{\beta_d}{dD}(\sin {\theta_0})^{d-1}&<0.9994 . \label{vtwo}
\end{align}
The second bound of \eqref{vtwo} implies $C(D)<\frac{0.9994}{1.143^d}$.
The strict inequality $\gamma>{\theta_0}$ also follows from
$C(D)\le\frac{R}{dDv}\frac{a}{\mathcal V}<3\frac{a}{\mathcal V}<u$.

For $0\le y\le\frac{\pi}{2}-{\theta_0}$ the spherical $y$-neighborhood
of $\{T\ge D\}$ is $\{T\ge\cos({\theta_0}+y)\}$ up to the endpoint
$y=\frac{\pi}{2}-{\theta_0}$, where only the positive side is needed.
By spherical isoperimetry \cite[Proposition 1]{BOW}, its measure
is at least that of a cap of radius $\min(\pi,\gamma+y)$.
Every ray with $T<D$ is visible. Using this distribution bound
in the integral of $P(T)$ over $T<D$, by integration of level sets,
gives a contribution at least
\[
 I=bq(0)\int_\gamma^{\min(\pi,\gamma+\frac{\pi}{2}-{\theta_0})}
 \frac{\sin^{d-2}\theta}{\sin^d(\theta+{\theta_0}-\gamma)}\dd\theta .
\]
In this comparison the inner cap of measure $u$ is subtracted
on both sides. Any mass outside the integration range can be
discarded because $P$ is positive. Substituting
$z=\cot(\theta+{\theta_0}-\gamma)$ gives
\[
 \frac{I}{a}=\frac{v}{d\sin(\gamma-{\theta_0})}
   \left[\left(\frac{\sin\gamma}{\sin {\theta_0}}\right)^{d-1}
      -\max(0,\cos(\gamma-{\theta_0}))^{d-1}\right].
\]
Indeed the transformed integrand, apart from the constant,
is $(\cos(\gamma-{\theta_0})+z\sin(\gamma-{\theta_0}))^{d-2}$ up to the first
zero when integrating downwards from $\cot {\theta_0}$.
The other visible rays have $T\ge D$ and contribute ${\mathcal V}$ per
unit of measure. Since $b<a$, a deficit implies
\[
 I+{\mathcal V}(\zeta-1+u)<a .
\]
In particular $I<a$, so
$(\sin\gamma)^{d-1}<(1+\frac{d}{v})(\sin {\theta_0})^{d-1}$.
By \eqref{vtwo}, $|\cos\gamma|>0.4$.
The cap estimate gives
\[
 \min(u,1-u)\le \frac{\beta_d}{0.4d}(\sin\gamma)^{d-1}
 < \frac{R}{0.4v}\left(1+\frac{v}{d}\right)\frac{a}{\mathcal V}<3\frac{a}{\mathcal V}.
\]
Thus the minimum is $1-u$. The integral formula also yields
\[
 I\ge\frac{av}{d}
 \left[\left(\frac{\sin\gamma}{\sin {\theta_0}}\right)^{d-1}-1\right]
 \ge {\mathcal V}\frac{0.4v}{R}(1-u)-\frac{av}{d}.
\]
As $1-u\le\zeta$, the deficit now forces
$\zeta<\frac{R}{0.4v}(1+\frac{v}{d})\frac{a}{\mathcal V}$, proving the first
claim. The second is the union bound on the cutting caps.
Combining it with \eqref{vtwo} proves the last assertion.

The function \texttt{check\_sparse} verifies \eqref{vone} and
\eqref{vtwo} using $\sin {\theta_0}=\frac{v}{R}$ and squaring positive
quantities. In addition to the count in Theorem~\ref{thmc},
this proof allows a site with arbitrary numbers of neighbors
whenever the sum of the cutting cap probabilities is at most
$1-3\frac{a}{\mathcal V}$.
\end{proof}

For $n\ge\lfloor\frac{2d}{3}\rfloor+2$ a counterexample to
\eqref{alt} in this range of dimensions must therefore
contain a site whose Voronoi cell reaches the radius $R$ on
less than $0.06\%$ of all directions. This conclusion says
nothing by itself about the volume of the cell in the remaining
directions.

Since $2R<\sqrt5$, these estimates and Section~\ref{sec:annulus}
prove Theorem~\ref{thmc}.

\section{The remaining deficit at the crossing}\label{sec:obstruction}
At $v=r_n$ the sufficient estimate left by \eqref{retained} is
\begin{equation}\label{gap}
 \sum_{p\in X}(a\chi_p-|F_p|)
 \ \le\ |K_v\setminus U_R|+
 \sum_{p\in X}\sum_{j\in\mathcal J_p}
 \nu_j\big[G(s_j)-H(s_j)\big].
\end{equation}
For $d\ge5$ this formulation has no restriction on $r_n$.
For $d=4$ and $n\ge3$, the bound $\rho_4\ge2$ gives
$r_n<\frac{1}{\sqrt2}$. The left side of \eqref{gap} counts
signed deficits, so a surplus in one cell can compensate for a
loss in another. The simplex comparison alone need not give
the required sign when $a>\mathcal R_d$. In particular $\mathcal R_d$ is a
simplex comparison constant. Its definition gives no identification
with the reciprocal optimal number density.

\paragraph{Scope of the comparison.}
The estimate \eqref{gap} is sufficient for \eqref{alt} at all
radii, by \eqref{normalized} and \eqref{growth}. It need not
be necessary, since some of the volume in the visible directions
was discarded. We have not established \eqref{gap} in general.
Theorems~\ref{thmb} and~\ref{thmc} leave configurations in
dimensions four through 279 untreated. In dimension four,
Appendix~\ref{app:four} proves Theorem~\ref{four:th} by an
alternative to \eqref{gap} using Li's sector inequalities.

\paragraph{A restriction on the method.}
The normal-ray estimates use the exponential decay of
$k(r^{-2}-\tau^2)^{\frac{d}{2}}$ whenever $r^{-2}-\tau^2$ stays
uniformly below one. The inequality
$r>\frac{1}{\sqrt{2}}$ is essential to that mechanism for $0<\tau<1$.
For example, in dimension four take the lattice
\[
 \frac{1}{\sqrt{2}}\{x\in\mathbb Z^4:\ \textstyle\sum_i x_i
       \text{ is even}\}.
\]
Before scaling, its index in $\mathbb Z^4$ is two and its minimum
distance is $\sqrt{2}$. After scaling, its covolume is $\frac{1}{2}$,
so $\rho_4\ge2$. Consequently $r\le(\frac{3}{8\pi})^{\frac{1}{3}}
<\frac{1}{\sqrt{2}}$ and $r^{-2}-\tau^2>1$ for every $0<\tau<1$.
Thus reducing the threshold to four would require an estimate that
does not rely on this exponential decay. This observation concerns
the method alone.

\paragraph{A limitation of the fixed truncation.}
The direct five-dimensional version of the union bound, using
the same truncation radius and the density of the rescaled
$D_5$ lattice, would assert
\[
 2^{\frac{3}{2}}\left|X+\frac{1}{\sqrt2}B\right|\ge n.
\]
This inequality is false. In $\Lambda=\frac{1}{\sqrt2}D_5$
the covolume is $2^{-\frac{3}{2}}$. Each point
$\frac{1}{\sqrt2}(m+(\frac{1}{2},\ldots,\frac{1}{2}))$, $m\in\mathbb Z^5$,
has distance at least $\sqrt{\frac{5}{8}}>\frac{1}{\sqrt2}$ from
$\Lambda$. Thus the periodic union omits a positive volume
fraction $\theta$. For $X=\Lambda\cap[0,s]^5$ the left side
is at most $2^{\frac{3}{2}}(1-\theta)s^5+O(s^4)$, whereas
$n=2^{\frac{3}{2}}s^5+O(s^4)$. These asymptotics follow by counting
fundamental cells intersecting the boundary. This example
concerns the truncated union and a specified lattice constant.
It leaves both the volume of the full parallel body and the
alternative with $\rho_5$ open.

\paragraph{The planar case.}
A literal extension of \eqref{alt} to dimension two would be false.
Take the vertices of a unit equilateral triangle and $v=\frac{9}{20}$.
Thue's circle packing theorem in the normalization of this paper
gives $\rho_2=\frac{2}{\sqrt{3}}$ \cite[Section 4]{HW}. The planar
parallel-area formula yields
\[
 W(v)=\frac{\sqrt{3}}{4}+3v+\pi v^2,\qquad L_3(v)=4v+\pi v^2 .
\]
Since $\frac{\sqrt{3}}{4}<v$, we have $W(v)<L_3(v)$, while
$W(v)<2.42<\frac{3\sqrt{3}}{2}=\frac{3}{\rho_2}$.
This example concerns the finite alternative. The two limiting
parameters in the plane do coincide \cite[Theorem 4.1]{HW}.

\section{Reproducing the numerical checks}\label{sec:checks}
The four programs distributed with this paper use Python 3.10 or
later and only the standard library. From the directory containing
the scripts and their reference logs, run
\begin{verbatim}
python3 verify_all.py --check-logs
\end{verbatim}
The driver runs the four programs in separate interpreters and
compares their outputs with the four reference logs. Omitting
\texttt{--check-logs} runs the same tests without this comparison.
A failed test or a discrepancy yields a nonzero exit status.
The proofs of Theorem~\ref{thm:chain} and
Corollary~\ref{ordinary} do not use any of the programs.

\paragraph{Dimensions at least 300.}
The program \texttt{verify\_dimensions.py} checks the constants
used in Sections~\ref{sec:cells}--\ref{sec:local300}.
\begin{itemize}
\item \texttt{certify\_cells} checks the estimates for the cylinders,
the angles and the disk cuts, using alternating Taylor bounds and
Machin's formula for $\pi$.
\item \texttt{counts}, \texttt{verify\_grid} and \texttt{verify\_high}
handle both tables of code bounds and the slope and radius subdivisions
for $d\ge500$. On each power-map rectangle the last three entries
in the corresponding row specify the first candidate $(m,T,\tau)$
in units of $1,10^{-2},10^{-3}$. The remaining candidates are
listed in \texttt{choices}.
\item \texttt{verify\_extra} checks the crowded-ball construction and
the first multiplicity estimate for $300\le d<500$.
\texttt{verify\_lower} and \texttt{verify\_small} finish that range.
The four columns of \texttt{DATA} give $b,R,\tau,L_0$ in units
of $10^{-6},10^{-8},10^{-7},10^{-6}$, respectively.
\item \texttt{check\_constants} verifies the remaining numerical
comparisons for the sphere-volume bounds and the integrated cuts.
The checks for the larger support radius are in
\texttt{check\_local300}.
\end{itemize}
These tests use integers and rational arithmetic, together with
directed decimal enclosures in the binomial comparison.

\paragraph{Dimensions 280 through 299.}
The program \texttt{verify\_280.py} uses integer and rational
arithmetic. The routines \texttt{certify\_cells} and \texttt{copies}
check the cell estimates and the inward half-ball construction.
The functions \texttt{upper280}, \texttt{grid280} and
\texttt{mid280} cover the slope and radius comparisons, including
the 82 rows of \texttt{DATA}. The routines \texttt{verify\_beta}
and \texttt{local\_checks} check the kernel and the remaining
constants for the local allocation.

\paragraph{Geometric conditions below dimension 280.}
The finite tests for Theorems~\ref{thmb} and~\ref{thmc} are in
\texttt{verify\_flux.py}.
The routines \texttt{check\_affine\_transfer},
\texttt{check\_rank\_two\_thirds} and \texttt{check\_nearest\_faces}
cover the transfer and face estimates. The routines
\texttt{check\_annulus} and \texttt{check\_sparse} handle the
counts and the visible area. All comparisons use integer or
rational arithmetic.

\paragraph{The four-dimensional estimates.}
The program \program{} is specific to Appendix~\ref{app:four}.
Its interval calculations are described in
Section~\ref{four:arith}. The four programs verify numerical
inequalities after the stated reductions. The geometric arguments
and the external results used in those reductions require separate
justification.

\clearpage
\appendix
\section{Finite local balance and the strong sausage inequality in dimension four}\label{app:four}
This appendix proves Theorems~\ref{four:balance} and~\ref{four:th}.
It uses the sector inequalities and angle summation in
\cite[Propositions 2.1, 3.1, 4.1 and 5.1, and Section 4]{Li}.
The proof adapts the flux method of \cite{LiuS}, using a second
isoperimetric comparison on the two-sphere of azimuths.

\subsection{Reduction to two radii}
Fix the ambient dimension at four. We use $r$ for the variable
radius denoted by $v$ in the main text. Thus
\[
 W(r)=|K+rB|,\quad L_n(r)=\kappa_3r^3(n-1)+\kappa_4 r^4,
 \quad \kappa_3=\frac{4\pi}{3},\quad \kappa_4=\frac{\pi^2}{2}.
\]
The truncation radius $R$ and the constants $A,b$ are local to
this appendix. The letter $d$ in the flux calculation denotes a
cutoff for a scalar product.

The alternative in Theorem~\ref{four:th} implies \eqref{alt} because
$\rho_4\ge2$ by the scaled $D_4$ lattice. In fact the estimate at
$r_*$ in Theorem~\ref{four:balance} gives $\rho_4\le2$.
Restrict an arbitrary packing to a cube of side
$s$ containing $n$ sites. Then
\[
 n-1+\pi^2 r_*^4\le 2W(r_*)\le 2(s+2r_*)^4.
\]
Divide by $s^4$ and pass to the upper limit. Thus $\rho_4=2$.

Put $a(r)=2\kappa_3 r^3$, $P_0(r)=\pi^2r^4$, and define $\widehat r_n$ by
\[
 a(\widehat r_n)(n-1)+P_0(\widehat r_n)=n.
\]
Here $\widehat r_n$ is defined directly using density two.
Since $a(r_*)=1$ and $P_0(r_*)<1$,
we have $\widehat r_n>r_*$. At $\widehat r_n$ the difference between the two sides of the equation for $n+1$ equals
$a(\widehat r_n)-1>0$. Thus the roots decrease, and division
by $n$ shows that their limit is $r_*$.
 To see why $W(\widehat r_n)\ge \frac{n}{2}$ suffices, write $V_i=V_i(K)$. The function
\begin{equation}\label{four:steiner}
 \frac{W(r)-\kappa_4 r^4}{\kappa_3r^3}=
 V_1+\frac{3V_2}{4r}+\frac{3V_3}{2\pi r^2}+\frac{3V_4}{4\pi r^3}
\end{equation}
is nonincreasing, whereas $W$ is strictly increasing. The chain
bound at $\widehat r_n$ therefore gives Theorem~\ref{four:th} and
the volume bound at $r_*$ in Theorem~\ref{four:balance}, since $r_*\le \widehat r_n$.
A singleton or pair is immediate. Three sites span at most a plane.
The first row of the transfer table in
Section~\ref{sec:affinetransfer} uses $h_4=2$ and gives the
comparison at $\widehat r_n$ and hence at $r_*$. We take $n\ge4$ below.

\paragraph{Proof strategy.}
The sector scores bound the cost of the part of the truncated
union outside $K+rB$. Calibration makes each site contribution
zero on a straight chain. Two estimates for the union of spherical
caps, selected according to the weight of nearby sites, settle
the cases $n<10$. For larger $n$ the sites that could contribute
negatively are deep inside the hull. We bound their number and
compensate for their deficit using neighboring sites.

We write $|\cdot|$ for four-volume of measurable subsets of $\R^4$ unless boundary measure is indicated. Below $r=r_*$ or $r=\widehat r_n$ with $n\ge4$, so $.49237<r_*\le r\le \widehat r_4<.510$.

\subsection{Finite balance and the cost of truncation}\label{four:sec:balance}
Write $R=\frac{1}{\sqrt2}$, $A=\frac{3}{2}$, $b=\frac{1}{48}$,
\[
 w(l)=\left(\frac{(\sqrt2-l)_+}{\sqrt2-1}\right)^3,\qquad
 m_p=\sum_{q\ne p}w(|q-p|),\qquad U=X+RB .
\]
We use Propositions 2.1, 3.1, 4.1 and 5.1 and the angle summation in Section 4 of \cite{Li}. Rescale its lengths by $\frac{1}{2}$ and scores by $\frac{1}{8}$. In this notation Li's results give $m_p\le24$ and
\begin{equation}\label{four:bal}
 \begin{aligned}
 2|U|-n&\ge b\sum_p(24-m_p)+\sum_C\gamma_C,\\
 \gamma_C&=2|C|-A\sum_{p\in S}a_C(p)+2b\sum_{e\subset S}w(l_e)a_C(m_e)\ge0.
 \end{aligned}
\end{equation}
Here $S$ labels a sector $C$, $e$ ranges over unordered pairs of sites in $S$, $m_e$ denotes the midpoint, and $a_C$ denotes the fraction of directions into the sector. The inequality follows by summing the incident fractions, whose sum is 1 at each site and at most 1 at each positive-weight edge midpoint. For a straight unit chain it is 1 at each such midpoint, since the two-site sector there has full azimuth.

We recall the geometry needed in using \eqref{four:bal}. Up to null sets the sectors partition $U$. Points of a sector lie on segments joining $\conv S$ to visible endpoints $z$ with $|z-p|=R$ for $p\in S$ and $|z-q|\ge R$ for all $q\in X$. The labeled simplex itself is included up to faces, even if there are no endpoints. The circumcenter $c_S$ belongs to the simplex. Thus distances to $K$ are at most $\sqrt{R^2-r_S^2}$ in the endpoint part, where $r_S$ is the circumradius. For three or more sites $r_S^2\ge\frac{1}{3}$, by averaging the squared distances of any triple from its centroid. Hence only one- and two-site sectors can lose volume outside $K+rB$.

Fix $p$. For $q_j\ne p$ write $l_j=|q_j-p|$, $v_j=\frac{q_j-p}{l_j}$. The one-site sector is the radius-$R$ cone on
\[
 Z=\{u\in\Sph^3:u\cdot v_j\le Rl_j\text{ for every }l_j<2R\}.
\]
Include all $v_j$, also those at long distances, in a list of directions. We may augment it by any finite list of unit vectors $v$ with $p+.51v\in K$. Put
\[
 T(u)=\max(0,\max_v u\cdot v),\qquad
 P(t)=\pi^2\min\left(R^4,\frac{r^4}{(1-t^2)^2}\right),\qquad P(1)=\frac{\pi^2}{4}.
\]
In the cone the retained length is at least $\min(R,\frac{r}{\sqrt{1-T^2}})$, taken as $R$ at $T=1$. Orthogonal projection onto the segment uses length at most $R\sqrt{1-2r^2}<.51$ up to the transition, and beyond it the same fixed point of the segment suffices. Thus $P(T)$ bounds twice the retained volume per unit normalized solid angle from below. Use probability measure $\mu$ on $\Sph^3$. The individual normal fractions $N_p=\mu\{T=0\}$ sum to 1, since almost every linear functional has a unique maximizing site. Added directions do not change them.

The normalized area of a spherical cap of radius $s$ and its derivative are
\[
 C(s)=\frac{s-\sin s\cos s}{\pi},\qquad c(s)=\frac{2\sin^2s}{\pi}.
\]
The meaning of $C$ as a cap function will be clear from its argument. Set $s_0=\frac{\pi}{4}$. For a pair of length $l<\sqrt2$, write $h_l=\sqrt{\frac{1}{2}-\frac{l^2}{4}}$, and let $\nu_{pj}$ be the visible fraction of its endpoint two-sphere. This is the fraction of azimuths on the corresponding face of $\partial Z$. The sector consists of two half cones on the visible part of the equatorial ball. Before truncation the score at each endpoint is $\nu_{pj}g(l)$, where
\[
 g(l)=\frac{\pi l}{3}h_l^3-A C(\arccos(Rl))+b w(l).
\]
Indeed the cone has height $\frac{l}{2}$, the site angle fraction is $C(\arccos(Rl))$ for full azimuths, and the midpoint term is shared equally. An upper bound on twice the lost volume per endpoint and full azimuth is
\[
 J(l)=4\pi l\int_r^{\max(r,h_l)}y^2(1-\frac{y}{h_l})\dd y
 =\frac{\pi l}{3h_l}(h_l-r)_+^2(h_l^2+2h_lr+3r^2).
\]
At transverse distance $y$ the available axial length is $(\frac{l}{2})(1-\frac{y}{h_l})$. Only $l<1.016$ can lose volume. Retain the scores for $l\le1.08$ and write
\[
 E_p=\sum_{l_j\le1.08}\nu_{pj}\big(g(l_j)-J(l_j)\big).
\]
Each half is assigned to its own endpoint. If $p+\frac{1}{2} B\subset K$, all its halves and its entire one-site cone are retained since they lie in $p+RB$. We may use their full scores instead.

\subsection{Calibration and spherical flux}
Let $q(t)=\frac{2\sqrt{1-t^2}}{\pi}$. In a unit chain the gap outside $U$ per consecutive step, measured in twice the volume, is
\[
 z=4\kappa_3\int_0^{\frac{1}{2}}\big(r^3-(R^2-x^2)^{\frac{3}{2}}\big)_+\dd x.
\]
In particular $z=0$ for $r\le\frac{1}{2}$. Put $a'=a(r)-z$, $B_0=A-a'$, $e=a'-1$, and define
\[
 H(t)=\int_0^t (a'-P(u))q(u)\dd u,\qquad
 F(t)=H(t)-B_0 C(\arccos t)+b.
\]
The calibration identity is
\begin{equation}\label{four:calib}
 F(R)=g(1)-J(1).
\end{equation}
To check it, take half of the tube between two consecutive chain sites, from a site to the midplane. Twice its volume inside $U$ is $\frac{a'}{2}$. Its one-site part contributes $\int_0^R qP$, and its two-site part $\frac{\pi}{24}-J(1)$. Substitution gives \eqref{four:calib}. Equivalently, up to $t_r=\sqrt{1-2r^2}$,
\begin{equation}\label{four:Fexpr}
 F(t)=\frac{a'}{2}-\frac{2\pi r^4t}{\sqrt{1-t^2}}-A C(\arccos t)+b,
\end{equation}
and subsequently $F'=q(A-\frac{\pi^2}{4})$. These formulas also evaluate $z$ without quadrature.

Use the site contribution
\begin{equation}\label{four:site}
 Q_p=B_0-bm_p+E_p+\int_Z(P(T)-A)\dd\mu+(a'-P_0)N_p .
\end{equation}
When the full version is available, replace $P$ by $\frac{\pi^2}{4}$ on $Z$ and put $J=0$ at this site. Summing \eqref{four:bal} after subtracting the losses gives
\begin{equation}\label{four:main}
 2W(r)-a(r)(n-1)-P_0(r)
 \ \ge\ \sum_p Q_p+2|(K+rB)\setminus U|-(n-1)z.
\end{equation}
For a unit chain each endpoint has one positive-weight direction and each interior site has two opposite ones. Per direction the cap has area $C(s_0)$ and full boundary visibility. On $T=0$ the normal term cancels the radial deficit against $a'$. Inserting \eqref{four:calib} shows that $Q_p=0$ at every site. The last two terms of \eqref{four:main} cancel exactly, also when $r>\frac{1}{2}$.

For a list of directions let $\cA(s)$ denote the normalized area of their union of caps of radius $s$, and $\cP(s)$ its boundary area divided by $2\pi^2$. Thus $\cP=\cA'$ on $(0,\frac{\pi}{2})$ by unit normal velocity and continuity. Continuity here also follows from parametrizing each boundary sphere by azimuth and using dominated convergence. Different boundary spheres meet in sets of zero boundary area. Repeated directions are removed.

\begin{lemma}[Two flux bounds]\label{four:flux}
Suppose $d$ is one of the cutoffs below, $F(d)>0$, $H(t)\ge0$ for $0\le t\le d$, and $\phi=\arccos d$. Write $c_0=\frac{b}{B_0}$. Then
\begin{equation}\label{four:low}
 Q_p\ge B_0\left(\cI_{\phi,c_0}-c_0m_p\right),\qquad
 \cI_{\phi,\eta}=\cA(\phi)-\frac{C(\phi)-\eta}{c(\phi)}\cP(\phi).
\end{equation}
One can also take $\phi=s_0$, independently of the other cutoffs. With $U_t=\mu\{T\le t\}$ and $u=U_R$, a second bound is
\begin{equation}\label{four:high}
 Q_p\ge B_0-bm_p+(P(R)-A)u-\int_0^R P'(t)U_t\dd t
                 +\frac{F(R)}{c(s_0)}\cP(s_0).
\end{equation}
\end{lemma}

\begin{proof}
On a patch where $T=t>0$ is one linear functional, use
\[
 Y_G=\frac{G(t)}{q(t)(1-t^2)}\nabla_{\Sph^3}t .
\]
Its divergence is $\frac{G'(t)}{q(t)}$ since $\Delta t=-3t$ and $|\nabla t|^2=1-t^2$. For $G\ge0$ the two outward interface fluxes sum to a nonpositive number. Indeed the outward conormal on the side $t_i\ge t_j$ is opposite to $\nabla(t_i-t_j)$. The divergence theorem applies to the finite partition into spherical patches. Lower-dimensional seams have zero boundary measure. On a regular level of $t$ the field has magnitude $\frac{G(t)}{c(\arccos t)}$, which gives the flux per unit boundary measure when both measures are normalized by $2\pi^2$.

Use $G=F_+$ on $Z\cap\{T>d\}$. There $\frac{G'}{q}\ge A-P$ almost everywhere because $F'=q(A-P)$ changes sign only once, from positive to negative, and $F(d)>0$. For $R\le t<1$, $\frac{F_+(t)}{c(\arccos t)}$ is nonincreasing and vanishes for $t\ge .76$, with continuous extension by zero at $t=1$. In fact $P(R)-A>.82$, $F(R)<.0155$ and the negative slope dominates the logarithmic derivative of $\frac{1}{1-t^2}$ up to $.76$ as checked in \texttt{flux}. At a face of $\partial Z$ belonging to $l$, one has $T\ge Rl$ and the normalized area element is $c(\arccos(Rl))$ times the probability element of azimuth. Its outgoing flux is therefore at most $F(R)$ per full azimuth, zero if $l>1.08$. This is paid by $g(l)-J(l)$, since $g$ increases on $[1,1.08]$ and $J$ does not increase there. For the latter claim, in the positive part the logarithmic derivative in $l$ of $l(1-\frac{y}{h_l})$ is negative for $y\ge r_*$, as $y l^2>4 h_l^2(h_l-y)$. For the first claim, use
\[
 \frac{g'(l)}{h_l}=\frac{\pi}{3}(\frac{1}{2}-l^2)+\frac{3}{\pi}
 -\frac{6b}{(\sqrt2-1)^3}\frac{(\sqrt2-l)^{\frac{3}{2}}}{(\sqrt2+l)^{\frac{1}{2}}} .
\]
This is concave because the final quotient is the product of two positive decreasing convex functions. Both endpoint values are positive.

The entire level $T=d$ lies in $Z$ when $d<R$, so integration gives
\[
 E_p+\int_{Z\cap\{T>d\}}(P(T)-A)\dd\mu
 \ge F(d)\frac{\cP(\phi)}{c(\phi)}.
\]
Take the one-sided limit to use $d=R$. For the part $0<T<d$ take $G=H$, for which $\frac{H'}{q}=a'-P$ and $H(0)=0$. The integral of $a'-P$ there is at most $H(d)\frac{\cP(\phi)}{c(\phi)}$. When $d=R$, $H\ge0$ on $[0,R]$ follows from its single maximum and $H(R)=F(R)+B_0C(s_0)-b>0$. On $T=0$ the normal fraction supplies $a'-P_0$. Combining proves \eqref{four:low}. Using only the upper patch at $R$, integrating by layers below $R$, and dropping the nonnegative normal term proves \eqref{four:high}.
\end{proof}

\paragraph{Monotonicity used below.}
For $0<\eta<C(\phi)$, $\cI_{\phi,\eta}$ cannot decrease when another cap of the same radius is added. In fact, for the intersection of the new cap with the old union, of measure $v\le C(\phi)$, spherical isoperimetry gives perimeter at least $c(C^{-1}(v))\ge v \frac{c(\phi)}{C(\phi)}$. Here and throughout $C^{-1}$ is taken on $[0,\pi]$. The last inequality follows from concavity of $c(C^{-1}(v))$. Thus the functional of the intersection is at most $\eta$. Perimeter additivity for union plus intersection holds here up to null seams, giving the assertion. We can drop directions in \eqref{four:low} for this comparison while keeping the true value of $m_p$.

For any retained list, set $M=\frac{\cP(\phi)}{c(\phi)}$. Integration along the rays of each nearest-center cell gives $\cA(\phi)\ge C(\phi)M$. For every $\eta\ge c_0$ we may therefore rewrite the bound as follows
\[
 Q_p\ \ge\ B_0(\cI_{\phi,c_0}-c_0m_p)
 =\frac{b}{\eta}(\cI_{\phi,\eta}-\eta m_p)
 +B_0(1-\frac{c_0}{\eta})\big(\cA(\phi)-C(\phi)M\big).
\]
The final term can always be dropped. This accounts for the factor $\frac{c_0}{\eta}$ in the small cases below.

\subsection{Weighted caps and a lower bound for their union}\label{four:caps}
Only the directions of positive weight are used in this section. Write $m=\sum_i w_i$ for any selected subset, with $w_i=w(l_i)$ and
\[
 D_i=\arcsin(\frac{l_i}{2})-\frac{\pi}{6},\qquad 0\le D_i<\frac{\pi}{12} .
\]
The angle between $v_i$ and $v_j$ satisfies
\begin{equation}\label{four:sep}
 \alpha_{ij}\ge\arccos\frac{l_i^2+l_j^2-1}{2l_i l_j}
 \ge \frac{\pi}{3}-D_i-D_j,\qquad \alpha_{ij}\ge\arccos(\frac{3}{4}).
\end{equation}
For the middle comparison the cosines agree on either side $l_i=1$ or $l_j=1$. The mixed derivative of the first cosine is
$-\frac{l_i^{-2}+l_j^{-2}+l_i^{-2}l_j^{-2}}{2}\le-\frac{5}{8}$ and that of the second is at least $-\frac{1}{2}$. Integrate twice. The first cosine is increasing in both variables on the square, giving the last assertion.

For cap radii $0<x,y\le\frac{\pi}{2}$ and separation $\max\{x,y\}<h<x+y$, the normalized lens has measure
\begin{equation}\label{four:lens}
 L(x,y,h)=\frac{1}{2\pi}\left[x+y-h-\sin x\cos x-\sin y\cos y
 +\frac{2uv-\cos h(u^2+v^2)}{\sin h}\right],
\end{equation}
where $u=\cos x$, $v=\cos y$. It is zero for $h\ge x+y$. To derive \eqref{four:lens}, differentiate in $x$ using the fraction of azimuths on $\Sph^2$ that lie in the second cap. This gives $\frac{\sin x(\cos(h-x)-\cos y)}{\pi\sin h}$, with zero initial value at $x=h-y$. The derivative in $h$ is $\frac{1}{2\pi}\left(-1+\frac{u^2+v^2-2uv\cos h}{\sin^2 h}\right)\le0$ in the intersecting range.

\begin{lemma}[Weighted area]\label{four:area}
For $\theta$ one of $34,36,38,39.5$ degrees and $\ell=L(\theta,\theta,\frac{\pi}{3})$,
\begin{equation}\label{four:area1}
 \cA(\theta)\ge m\left(C(\theta)-(m-1)\frac{\ell}{2}\right).
\end{equation}
At $34$ degrees we also have
\begin{equation}\label{four:area2}
 \cA(\theta)\ge .0351\, m .
\end{equation}
\end{lemma}

\begin{proof}
Shrink cap $i$ to radius $x_i$ determined by
\[
 C(x_i)=w_i(C(\theta)+(1-w_i)\frac{\ell}{2}).
\]
The right side increases with $w_i$ up to $C(\theta)$. Over the whole parameter square, including the axes, \texttt{checkLenses} verifies that
\begin{equation}\label{four:lenscheck}
 L(x_i,x_j,\frac{\pi}{3}-D_i-D_j)\le w_i w_j\ell,\qquad
 x_i\le\theta-2D_i\quad(\theta=34^\circ\text{ only}).
\end{equation}
The comparison separation is always beyond the larger radius, as checked in the same subdivision. The first two terms of inclusion-exclusion give \eqref{four:area1}. The extra term involving $1-w_i$ cancels the diagonal in the pair sum.

Here are details for the second estimate. Fix $i$ and list the $j$ whose shrunken caps meet its shrunken cap. Then $D_i+D_j\le8^\circ$ by \eqref{four:sep} and \eqref{four:lenscheck}. Their polar angles about $i$ lie in $[52^\circ,68^\circ]$. On the azimuth two-sphere the mutual angular distance of $j,k$ is at least
\[
 2(.569)-1.5(D_j+D_k)
\]
in radians. Indeed its cosine is bounded above by
\[
 \frac{\cos(\frac{\pi}{3}-D_j-D_k)-xy}{\sqrt{(1-x^2)(1-y^2)}},
 \qquad \cos68^\circ\le x,y\le\cos52^\circ.
\]
This takes its maximum at a corner, by the sign of the derivative in either variable. The corner $x=y=\cos68^\circ$ dominates at both endpoint values of the numerator's cosine, hence throughout by linearity. Its inverse cosine starts above $2(.569)$ and its absolute derivative is less than $1.5$ for $0\le D_j+D_k\le16^\circ$. Therefore disks of radii $.569-1.5D_j$ in azimuth are disjoint in their interiors. Each has area at least $w_j$ times the area at radius $.569$. To see this, $w(2\sin(\frac{\pi}{6}+D))$ is convex on $[0,8^\circ]$ and lies below its endpoint chord, whereas $1-\cos(.569-1.5D)$ lies above its tangent at zero. The required slope comparison is in \texttt{highdegree}. Consequently $\sum_j w_j\le\frac{2}{1-\cos .569}<12.7$. Charging half of each intersection to each end proves \eqref{four:area2}, since $C(34^\circ)-6.35\ell>.0351$.
\end{proof}

\subsection{A second isoperimetric comparison in azimuth}\label{four:azimuth}
The perimeter term in \eqref{four:low} is important when $m_p$ is small. In this section keep only the positive-weight centers and use $\eta\ge c_0$ with $\eta<C(\theta)$, $\theta<\phi<\frac{\pi}{2}$.

Fix a center $i$. Let $M_i(s)$ be the fraction of azimuths in which its spherical Voronoi cell reaches radius $s$. In polar coordinates about $i$ that cell consists of initial intervals, up to radius $\phi$. Its contribution to $\cI_{\phi,\eta}$ is
\[
 I_i=\int_0^\phi c(s)M_i(s)\dd s-(C(\phi)-\eta)M_i(\phi).
\]
Take $\alpha$ the closest angular separation at $i$, with value $\pi$ if alone. Call the center isolated for this estimate when $\alpha\ge2\theta$. For such a center $I_i\ge\eta$, because each ray either contributes $\eta$ or has cap measure at least $C(\theta)$.

Suppose $\alpha<2\phi$ and let $k=\tan(\frac{\alpha}{2})$. A competitor at distance $\alpha_j$ blocks a disk of radius
$\arccos(\frac{\tan(\frac{\alpha_j}{2})}{\tan s})$ in azimuth once $2s\ge\alpha_j$. In particular, for $\frac{\alpha}{2}\le s\le\phi$ the blocked set expands from $s$ to $\phi$ by at least the angular neighborhood
\[
 \Delta=\arccos(\frac{k}{\tan\phi})-\arccos(\frac{k}{\tan s})
\]
because the rate of expansion of a disk increases with the half-angle tangent. We claim
\begin{equation}\label{four:ray}
 M_i(s)\ \ge\ M_i(\phi)\frac{1+\frac{k}{\tan s}}{1+\frac{k}{\tan\phi}}.
\end{equation}
If $M_i(\phi)=0$ this is immediate. The angular neighborhood assertion is understood from the right at a first tangency, including the one-point disk. Otherwise write the measure of the final blocked set as $\frac{1-\cos v}{2}$. Spherical isoperimetry on $\Sph^2$ implies that the initial blocked set has measure at most $\frac{1-\cos(v-\Delta)}{2}$, with $v\ge\arccos(\frac{k}{\tan\phi})$. The ratio $\frac{\cos^2(\frac{v-\Delta}{2})}{\cos^2(\frac{v}{2})}$ increases with $v$. Its minimum gives \eqref{four:ray}.

For $\alpha<2\theta$ it follows that $I_i\ge\int_0^\theta c(s)M_i(s)\dd s$ if
\begin{equation}\label{four:shadow}
 C(\phi)-C(\theta)+\frac{k}{\pi}(\sin^2\phi-\sin^2\theta)
 \ \ge\ (C(\phi)-\eta)(1+\frac{k}{\tan\phi}).
\end{equation}
It is enough to check the two endpoints $k=\frac{1}{\sqrt7},\tan\theta$, by \eqref{four:sep}. Therefore all nonisolated centers together contribute at least the area of their union of $\theta$-caps. Isolated caps do not meet this union in positive area. With $m'$ the total weight of the nonisolated centers and $m=m_p$, this gives
\begin{equation}\label{four:margin}
 \cI_{\phi,\eta}-\eta m\ge
 m'\left(C(\theta)-(m'-1)\frac{\ell}{2}-\eta\right).
\end{equation}
For $0<m'<1$ use $C(\theta)-\eta$ instead. Each isolated center contributes at least $\eta$ against its charge of at most $\eta$.

For an isolated center with $2\theta\le\alpha\le120^\circ$, we can do better. Integrate \eqref{four:ray} from $\frac{\alpha}{2}$ to $\phi$, retaining $M_i(s)=1$ below $\frac{\alpha}{2}$. Since $0\le M_i(\phi)\le\frac{1+\frac{k}{\tan\phi}}{2}$, the lower bound for $I_i-\eta$ is the smaller of
\begin{equation}\label{four:isogain}
 C(\frac{\alpha}{2})-\eta,\qquad
 (C(\phi)-\eta)\frac{1-\frac{k}{\tan\phi}}{2}-\frac{L(\phi,\phi,\alpha)}{2} .
\end{equation}
The second expression is the net gain from one competitor only. Both lower bounds improve as $\eta$ decreases. As a function $E(k)$ of $k=\tan(\frac{\alpha}{2})$ the second expression satisfies
\[
 E'(k)=-\frac{C(\phi)-\eta}{2\tan\phi}
       +\frac{1}{2\pi}\left(\frac{1}{1+k^2}-\cos^2\phi\right).
\]
Thus $E$ is concave, so the angular tests require only the endpoints. The first expression increases with $\alpha$.

\paragraph{Parameters.}
In the last row use $\eta=c_0$. For \eqref{four:shadow} use $c_0\ge\frac{1}{24}$ and for \eqref{four:margin} use $c_0\le c_0(\widehat r_{11})$. When $n\ge25$, $c_0<.0432$. In all rows $\phi=\arccos d$. For $r_*$ always use the last row, independently of $n$.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$r=\widehat r_n$, range of $n$& $d$ & $\theta$ in degrees & $\eta$ & upper limit for $m'$\\
\midrule
4&.412&39.5&.05356&3\\
5&.412&39.5&.05356&4\\
6&.412&39.5&.04875&5\\
7&.412&39.5&.04756&6\\
8&.412&39.5&.04672&6.50\\
9&.416&39.5&.04645&6.60\\
10&.419&39.5&.04668&6.53\\
$\ge11$ or $r_*$&.453&38&$c_0$&6.55\\
\bottomrule
\end{tabular}
\end{center}
Here $F(d)>0$ follows from \eqref{four:Fexpr}, with $z$ bounded as in Section~\ref{four:smalln}. For fixed $z$ the expression is increasing in $r$ in these ranges. The bound $H(t)\ge0$ up to $d$ follows from $\int_0^t q\ge \frac{2t\sqrt{1-t^2}}{\pi}$, $a'\ge1$ and $r<.51$. The inequalities \eqref{four:shadow} and \eqref{four:margin} are tested by \texttt{smalltests}. In \eqref{four:margin} the quadratic is concave so only $1$ and the stated upper limit are needed.

For $4\le n\le9$ and $m'>0$ in the table the surplus $Q_p$ exceeds $\frac{n-1}{2}$ times the upper bound on $z$ in Section~\ref{four:smalln}. The tests allow a factor $\frac{3}{4}$ on the right side of \eqref{four:margin} for the replacement $\eta\mapsto c_0$ described after Lemma~\ref{four:flux}, since $\frac{c_0}{\eta}\ge\frac{1}{24\cdot0.05356}>\frac{3}{4}$. At $10\le n\le24$ the required surplus is zero. In the last row the bound is nonnegative in the displayed range.

\paragraph{The gap at eight sites.}
For $n=8$ and $6.50<m\le6.70$, an isolated center leaves $m'\le6$, already covered. Otherwise all seven centers contribute. We claim there is a pair at angular separation at least $77^\circ$. In fact, the dot products lie below $.543$. For any pair the sum of their weight deficits is at most $.5$. The excess of length over 1 is a convex increasing function of the deficit, vanishing at zero. Thus $l_i+l_j\le 1+\sqrt2-(\sqrt2-1)2^{-\frac{1}{3}}<2.086$. At fixed sum the upper bound for the dot product in \eqref{four:sep} is largest when one length is 1.
Suppose instead that all off-diagonal entries of the Gram matrix $G$ lie in $[v,u]$, with $v=\cos77^\circ$ and $u=.543$. Set $t=\frac{u+v}{2}$ and $H=(1-t)I+t\mathbf 1\mathbf 1^\top$. On the kernel of $G$, of dimension at least three, $\|(G-H)x\|\ge(1-t)\|x\|$. Consequently
\[
 3(1-t)^2\le\|G-H\|_{\rm F}^2\le\frac{42(u-v)^2}{4}<3(1-t)^2.
\]
Hence we have the required pair. We save at least
\[
 (m-6)\ell-L(\theta,\theta,77^\circ)
\]
in \eqref{four:margin}, since the pair weight product is at least $m-6$. The same endpoint tests and factor $\frac{3}{4}$ suffice.

\subsection{Large covered area}\label{four:large}
We use spherical isoperimetry in its neighborhood form. It follows by integrating the isoperimetric inequality for the perimeter of the expanding sets. If the area at angle $\theta<s_0$ is at least $s$, the complementary area at $s_0$ is at most $C(\beta)$ with $\beta=\pi-C^{-1}(s)-s_0+\theta$, truncated below at zero. More generally if $u=C(\beta)$ is the actual complementary measure at $s_0$, then
\[
 U_t\le C\left((\beta+s_0-\arccos t)_+\right),\qquad
 \cP(s_0)\ge c(\beta).
\]
Use these bounds in \eqref{four:high}. The lower bound becomes
\begin{equation}\label{four:dense}
 B_0-bm+\mathcal V_r(\beta)-A C(\beta)+f\,\frac{c(\beta)}{c(s_0)},
\end{equation}
where $f=.01528\le F(R)$, increased to $.01546$ for $\widehat r_8,\widehat r_9$, and
\[
 \mathcal V_r(\beta)=P(R)C(\beta)-
 \int_0^R P'(t) C((\beta+s_0-\arccos t)_+)\dd t.
\]
The two bounds for $f$ follow from \eqref{four:calib}, monotonicity of the loss in $r$, and \texttt{flux}. Expression \eqref{four:dense} is concave in $u$. Indeed $C((C^{-1}(u)-v)_+)$ is convex for $v\ge0$, as follows from its derivative $\frac{\sin^2(\beta-v)}{\sin^2\beta}$ on the positive branch. Also $c(C^{-1}(u))$ is concave. It suffices to check $u=0$ and the largest permitted $u$.

\paragraph{Why the weight endpoints also suffice.}
Let $D(u)$ denote the last three terms of \eqref{four:dense}, so $D(0)=0$. Define
\[
 d(v)=\min_{0\le u\le v}D(u)=\min\{0,D(v)\},\qquad
 \Psi_\delta(x)=C((C^{-1}(x)-\delta)_+).
\]
The function $d$ is concave and nonincreasing. Fix $\theta<s_0$, put $\delta=s_0-\theta$, and take a concave lower bound $s(m)$ on $\cA(\theta)$ from Lemma~\ref{four:area}. By the symmetry $C(\pi-t)=1-C(t)$ the upper bound on $u$ is $\Psi_\delta(1-s(m))$. It is convex in $m$ since $\Psi_\delta$ is convex and nondecreasing. Therefore
\[
 \quad B_0-bm+d\big(\Psi_\delta(1-s(m))\big)\quad
\]
is a concave lower bound on $Q_p$. Its minimum on a closed interval occurs at an endpoint. This argument applies separately on the two sides of $m=12$.

Here is an explicit evaluation at the nonzero endpoints used in the tests. Let $y=\beta+s_0$, $v=\max(s_0,\arccos t_r)$, $x=\cot v$, $z_0=\max(0,\cot y)$. In these tests $v<y<\pi$ and $z_0<x$. Integration by parts followed by $z'=\cot\alpha$ yields
\begin{align*}
 \mathcal V_r(\beta)={}&P_0\left(C((y-\frac{\pi}{2})_+)
 +\frac{2}{\pi}\int_{z_0}^{x}(\sin y\,z'-\cos y)^2\dd z'\right)\\
 &+\frac{\pi^2}{4}\left(C(\beta)-C(y-v)\right).
\end{align*}
For $r\le\frac{1}{2}$ the second line vanishes. If $u=C(\beta)\le.65<C(\frac{5\pi}{8})$, then $y<\frac{7\pi}{8}$.
At $r=\frac{1}{2}$ we have $x=1$ and $0\le z_0\le1$. By Cauchy--Schwarz,
$(\sin y\,z'-\cos y)^2\le1+(z')^2$, so
\[
 \mathcal V_{\frac{1}{2}}(\beta)
 \le\frac{\pi^2}{16}\left[C\left(\frac{3\pi}{8}\right)
       +\frac{2}{\pi}\int_0^1(1+z^2)\dd z\right]
 =\frac{\pi^2}{16}\left[C\left(\frac{3\pi}{8}\right)+\frac{8}{3\pi}\right]<.686.
\]
For fixed $\beta$, $\mathcal V_r$ is proportional to $r^4$ on this range. Thus its derivative with respect to $a(r)$ is $\frac{4\mathcal V_r}{3a(r)}<1$ on $[r_*,\frac{1}{2}]$. The smallest value of \eqref{four:dense} in a range of such radii is obtained by using the largest $r$. This step concerns the surrogate with fixed $f$.

\paragraph{Tests.}
In the following table $n_0$ means use $\widehat r_{n_0}$. Rows with $n_0\ge10$ remain valid for all smaller radii down to $r_*$. Use \eqref{four:area1} at $36^\circ$ for $m\le12$ and \eqref{four:area2} at $34^\circ$ for $m\ge12$. If the two prescriptions meet, each can be used at 12. The last column bounds $Q_p$ strictly from below throughout the indicated interval.
\begin{center}
\begin{tabular}{ccc}
\toprule
$n_0$ & interval of $m$ & lower bound\\
\midrule
8 & $[6.70,7]$ & $.000028$\\
9 & $[6.60,8]$ & $.000004$\\
10 & $[6.53,20]$ & 0\\
20 & $[20,22]$ & 0\\
23 & $[22,23]$ & 0\\
25 & $[6.55,23]$ & $.0033$\\
30 & $[6.55,23]$ & $.0044$\\
40 & $[6.55,23]$ & $.0080$\\
60 & $[6.55,23]$ & $.0088$\\
\bottomrule
\end{tabular}
\end{center}
Since $m\le n-1$, the small-$n$ rows suffice. The routine \texttt{coverage} splits rows crossing 12 and checks the two weight endpoints of each resulting interval. At $u=0$ one check at the larger weight suffices.

\subsection{Local conclusions and the short finite chains}\label{four:smalln}
For $n\ge25$ let $p_n$ be the last column of the preceding table at the largest of $25,30,40,60$ not exceeding $n$.

\begin{lemma}[Weighted count and depth]\label{four:depth}
For $1\le t<\sqrt2$,
\[
 m_p>24-w(t)\quad\Longrightarrow\quad p+(\frac{t}{2})B\subset K .
\]
\end{lemma}
\begin{proof}
Fix a unit vector $v$. If $p+tv$ were at distance at least one from every positive-weight neighbor of $p$, adding it to the set consisting of $p$ and these neighbors would violate the bound of 24 at $p$. Hence some such $q$ satisfies
\[
 (q-p)\cdot v>\frac{|q-p|^2+t^2-1}{2t}\ge \frac{t}{2}.
\]
The support function criterion for inclusion proves the result.
\end{proof}
Call a site deep if $m_p>23$, and write $D$ for the set of deep sites. By Lemma~\ref{four:depth} at $t=1$, $p+\frac{1}{2} B\subset K$ for every $p\in D$. In particular $D\ne\varnothing$ requires $n\ge25$.
Define
\[
 Y=\{p\in X\setminus D:\dist(p,D)<\sqrt2\}.
\]

\begin{lemma}\label{four:local}
At $r=r_*$ one can take $Q_p\ge0$ at every site. At $r=\widehat r_n$, $n\ge10$, one can take $Q_p\ge0$ off $D$ and $Q_p\ge p_n$ on $Y$. For $p\in D$, denoting by $a_p$ the actual three-dimensional area of its exposed radius-$R$ spherical patch, one can take
\[
 Q_p\ge b(24-m_p)-(a(r)-1)+\frac{\frac{\pi^2}{4}-A}{2\pi^2 R^3}\,a_p .
\]
Here a limiting choice of directions is allowed.
\end{lemma}
\begin{proof}
At deep sites use the full version of \eqref{four:site}. Here $N_p=0$, $z=0$, and $\mu(Z)=\frac{a_p}{2\pi^2R^3}$. The full pair scores are nonnegative. Sections~\ref{four:azimuth}--\ref{four:large} prove the conclusions off $D$, except for the extra margin on $Y$ when $m<6.55$. We give those details.

If the nonisolated weight $m'$ is in $[1.4,6.55]$, the bound $B_0$ times the right side of \eqref{four:margin}, with $\eta=c_0$, is at least $p_n$ by concavity and the endpoints. If $0<m'<1.4$, there are at least two nonisolated centers, so use their two full $38^\circ$ caps in the azimuth comparison. Their union has area at least $2C(\theta)-L(\theta,\theta,\arccos(\frac{3}{4}))$. Subtract at most $1.4b$ after scaling by $B_0$. The numerical inequalities are in \texttt{checkCoverage}.

If all weighted directions are isolated and there are at least three, some pair has separation at most $120^\circ$ by squaring the sum of three unit vectors. Each endpoint contributes an excess of at least $.0092$ in \eqref{four:isogain}. This is sufficient after multiplication by $B_0$. For this assertion, $C(38^\circ)-.0432>.0092$, and the second term is bounded by testing $76^\circ$ and $120^\circ$ using concavity in $k$. If there are at most two, choose $q\in D$ within $\sqrt2$ of $p$. Include a fine net of the disk of radius $\arcsin(\frac{1}{2\sqrt2})$ about the direction of $q$. All these directions meet $q+\frac{1}{2} B$ at distance at least $\sqrt{|p-q|^2-\frac{1}{4}}>.51$ along the ray, using the point of closest approach along the ray. With $\phi=s_0$ discard all other caps by monotonicity. The limiting cap has radius $t=s_0+\arcsin(\frac{1}{2\sqrt2})$, giving
\[
 Q_p\ge B_0 C(t)-(B_0 C(s_0)-b)\frac{c(t)}{c(s_0)}-2b>p_n .
\]
For clarity, perimeter convergence for the nets follows by squeezing the areas at all neighboring radii between the two concentric caps with radii differing by the mesh. The function $\frac{\cP(s)}{c(s)}=\sum_i M_i(s)$ of each finite net is nonincreasing. Its value at $s_0$ is squeezed by the two difference quotients of area with respect to $C(s)$, which converge to the same limit as the mesh and then the step tend to zero. The same argument works for the tubes used below. All uses of monotonicity drop caps after applying \eqref{four:low}, without changing the normal fraction in \eqref{four:site}.
\end{proof}

Using $r_*$ in \eqref{four:main} and Lemma~\ref{four:local} now gives, for every nonempty finite subset $X'$ including those of fewer than four points,
\begin{equation}\label{four:star}
 2\Vol_4(\conv X'+r_*B)\ge \#X'-1+P_0(r_*)>\#X'-.421 .
\end{equation}
This completes the proof of Theorem~\ref{four:balance}.

\subsubsection{Four to nine sites at the finite threshold}
Here $\widehat r_n>\frac{1}{2}$. The bounds for $10^6z$ used at $n=4,\ldots,9$ respectively are $647,264,104,36,8,1$. They follow by evaluating \eqref{four:Fexpr} at $t_r$ and continuing to $R$ with \eqref{four:calib}. We prove $\sum_pQ_p\ge(n-1)z$ when a direct diameter comparison does not suffice.

Let $L$ be the diameter and $h$ the maximum distance to its line. We can assume $L<n-1$ by \eqref{four:steiner}. If $h\le.24$, ordering the axial coordinates yields $L\ge(n-1)\sqrt{1-4h^2}$. Also $V_2\ge \frac{Lh}{2}$ by the triangle of maximum altitude. Hence $V_1+\frac{3V_2}{4\widehat r_n}\ge n-1$. Indeed, with $s=\sqrt{1-4h^2}$, the comparison is $\frac{4h}{1+s}\le \frac{3s}{8\widehat r_n}$, true even at $h=.24$, $\widehat r_n=.51$.

Suppose $h>.24$. In the triangle of the diameter and a point at height $h$, at least two angles are at most $\frac{\pi}{2}$. Each has sine at least $\frac{h}{L}$ by the area formula, so each is at least $\lambda=\frac{.24}{n-1}$ radians. We give a gain of $\frac{(n-1)z}{2}$ at each of those two sites. All other sites have nonnegative contributions by the tables. For cases in the tables where the weight is large or there are nonisolated centers, we need the slightly stronger margin $\frac{(n-1)z}{2}$ at these two sites. The checker explicitly tests this value, including the factor $\frac{3}{4}$ in the small-area comparisons.

For isolated centers with some pair at separation at most $120^\circ$, \eqref{four:isogain} gives at least $.005$ per endpoint before scaling by $B_0$. Otherwise there are at most two weighted directions and if there are two they are separated by more than $120^\circ$. If there are none, retaining one true cap suffices. If a true direction is at least $\lambda$ away from all weighted ones, either it supplies a disjoint $45^\circ$ cap, or we insert a length-$\lambda$ arc starting at the nearest weighted direction towards it. In the latter case the joining angle is at most $90^\circ$ and the arc lies more than $90^\circ$ from any other weighted direction. Each ray along this arc meets the unit chord at distance at least $R$. If instead all true directions are within $\lambda$ of weighted ones, the two directions forming the chosen triangle angle must be near the same weighted direction, since $120^\circ-2\lambda>90^\circ$ in consistent units. Use a subarc of length $\lambda$ between these two directions. Its entire shorter arc is in the angular $\lambda$-ball about that weighted direction and the chord again suffices. In this case we drop that weighted cap in the comparison and retain the arc and, if present, the other disjoint cap.

The radius-$s$ tube of a geodesic arc of length $\lambda$ on $\Sph^3$ has measure $C(s)+\frac{\lambda\sin^2(s)}{2\pi}$ near $s_0$. The two ends give two half caps, and in the middle the squared length of the projection onto the arc plane is uniform on $[0,1]$ with independent uniform argument. The additional boundary measure divided by $c(s)$ is $\frac{\lambda\cot(s)}{2}$. Take nets as in Lemma~\ref{four:local}. Thus \eqref{four:low} at $\phi=s_0$ yields at least
\[
 \lambda\left(\frac{B_0\sin^2s_0}{2\pi}
       -\frac{1}{2}(B_0 C(s_0)-b)\cot s_0\right)>\frac{(n-1)z}{2} .
\]
This finishes the small finite cases.

\subsection{Global compensation for the deep sites}
It remains to treat $D\ne\varnothing$. Write $j=\#D$, $y=\#Y$ and $e=a(\widehat r_n)-1$. Then $j+y\ge25$, since all positive-weight neighbors of any deep site lie in $D\cup Y$. Assume for a contradiction that $2W(\widehat r_n)<n$. The defining equation of $\widehat r_n$ gives
\[
 ne=a(\widehat r_n)-P_0(\widehat r_n)<.425
\]
since $a-P_0$ increases on $[r_*,\widehat r_{25}]$. We collect the sites that may incur a deficit by setting
\[
 D_-=\{p\in D:b(24-m_p)<e\},\qquad k=\#D_-\le j .
\]
If $k=0$, Lemma~\ref{four:local} and \eqref{four:main} already give a contradiction. Thus $k\ge1$.

\paragraph{Two depth bounds.}
If a nonempty $Z'\subset X$ satisfies $\conv Z'+(\frac{t}{2})B\subset K$, apply \eqref{four:star} to $Z'$ and then Brunn--Minkowski, using $\widehat r_n\ge r_*$. This gives
\[
 n^{\frac{1}{4}}>(\# Z'-.421)^{\frac{1}{4}}+\sqrt{\pi}\,\frac{t}{2} .
\]
Taking $Z'=D$ and $t=1$ gives the first bound below. If $n\ge64$, then $48e<\frac{20.4}{64}<w(1.13)$. Lemma~\ref{four:depth} applies at $t=1.13$ to $D_-$, and $\frac{1.13\sqrt{\pi}}{2}>1$. Consequently, with $J_c(n)=(n^{\frac{1}{4}}-c)^4+.421$,
\begin{equation}\label{four:budget}
 j<J_{.886}(n),\qquad k<J_1(n)\quad(n\ge64\text{ for the second bound}).
\end{equation}

\paragraph{Two nested unions.}
Take ordinary Voronoi cells intersected with radius-$R$ balls about their centers. Each has volume at least $v$ with $(\frac{v}{\kappa_4R^4})^{\frac{3}{4}}>.494$. Indeed, take first the ball of radius $s=.6$. A neighbor at length $l\le1.2$ removes at most
\[
 \kappa_3\int_0^h(2su-u^2)^{\frac{3}{2}}\dd u
 \le f(h)=\kappa_3(2s)^{\frac{3}{2}}\frac{2}{5} h^{\frac{5}{2}}
       \left(1-\frac{5h}{14s}\right),\qquad h=s-\frac{l}{2} .
\]
Use $(1-\frac{u}{2s})^{\frac{3}{2}}\le1-\frac{u}{2s}$. The ratio $\frac{f(s-\frac{l}{2})}{w(l)}$ decreases on $[1,1.2]$ by logarithmic differentiation on $[1,1.1]$ and $[1.1,1.2]$. Hence $v=\kappa_4s^4-24 f(.1)$ suffices.

Let $G,G'$ be the unions of the truncated cells on $D,D\cup Y$ respectively and let $A_D=\sum_{p\in D}a_p$. Divide areas by $S_R=2\pi^2R^3$. By Euclidean isoperimetry and the cell volume bound,
\begin{equation}\label{four:surface}
 .494\left(j^{\frac{3}{4}}+(j+y)^{\frac{3}{4}}\right)\le
 \frac{|\partial G|+|\partial G'|}{S_R}
 \le y+\frac{2A_D}{S_R} .
\end{equation}
Here $|\partial G|$ denotes three-dimensional measure. A spherical patch at a deep site occurs twice. Every other boundary piece is charged at most once to the surface of a cell on $Y$, since positive-area flat interfaces require separation below $\sqrt2$. Each such convex cell has surface area at most $S_R$. Combining Lemma~\ref{four:local} and \eqref{four:surface}, with $[x]_+=\max(x,0)$, gives
\begin{equation}\label{four:finalsum}
 \sum Q_p\ \ge\ -\frac{.425k}{n}+p_n y+
 \frac{\frac{\pi^2}{4}-A}{2}
 \Big[.494\big(j^{\frac{3}{4}}+(j+y)^{\frac{3}{4}}\big)-y\Big]_+ .
\end{equation}
Write $T(j,y)=.494\big(j^{\frac{3}{4}}+(j+y)^{\frac{3}{4}}\big)$ and $c_*=\frac{\frac{\pi^2}{4}-A}{2}>.48$. We show that
\[
 V=p_n y+c_*[T(j,y)-y]_+ >\frac{.425k}{n}.
\]

\paragraph{Up to 83 sites.}
For $n\le63$, use $j+y\ge25$ and integrality of $j$ in \eqref{four:budget}. For $64\le n\le83$ we always have $V\ge10p_n$. Indeed this holds for $y\ge10$. Otherwise $j\ge16$ and $j+y\ge25$, so $T(j,y)\ge .494(16^{\frac{3}{4}}+25^{\frac{3}{4}})>9.4$. Thus the surface term alone exceeds $10p_n$ even at $y=9$.

For $c=.886$ or $1$, $\frac{J_c(n)}{n}$ is increasing for $n\ge25$ since its derivative has the sign of $c(n^{\frac{1}{4}}-c)^3-.421$. The following five endpoint comparisons suffice. Write $N$ for the last integer in a row and $l$ for the stated lower bound on $\frac{V}{p_n}$. In the first four rows $J_c(N)<26-l$ implies $y\ge l$. In the last row use $k$ and the surface argument above.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$n$ & $c$ & $l$ & $p_n$ & lower bound for $lp_n-\frac{.425J_c(N)}{N}$\\
\midrule
25--29 & .886 & 21 & .0033 & .00105\\
30--39 & .886 & 18 & .0044 & .00084\\
40--59 & .886 & 12 & .0080 & .00192\\
60--63 & .886 & 11 & .0088 & .00010\\
64--83 & 1 & 10 & .0088 & .00086\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{At least 84 sites.}
Put $L=\frac{.425}{.0088}$ and $\lambda=\frac{L}{n}<.58$. If $y>\lambda k$, the term $p_ny$ suffices. For $0\le y\le\lambda k$, it is enough to show $T(k,\lambda k)>\lambda k$. Indeed $T(j,y)\ge T(k,y)$ and the derivative of $T(k,y)$ in $y$ is at most $.494(\frac{3}{4})$. Hence $T(k,y)-y$ is positive throughout this interval and $p_n y+c_*[T(k,y)-y]$ is decreasing there. Its value at the right endpoint exceeds $p_n\lambda k$.

To prove the required comparison, \eqref{four:budget} gives $k^{\frac{1}{4}}<n^{\frac{1}{4}}-.98$ since $(x-.98)^4-(x-1)^4>.421$ for $x\ge84^{\frac{1}{4}}$. By the secant bound $(1+\lambda)^{\frac{3}{4}}\ge1+.7\lambda$ on $[0,.58]$, it suffices that
\[
 .988 n>L(n^{\frac{1}{4}}-.98-.494\cdot .7).
\]
It holds at $n=84$, where the derivative on the left is already larger, and the derivative on the right decreases. Dividing by $n$ gives
$\lambda k^{\frac{1}{4}}<.494(1+(1+\lambda)^{\frac{3}{4}})$ as desired.

Thus \eqref{four:finalsum} gives $\sum_p Q_p>0$. Since $z=0$, \eqref{four:main} contradicts the assumed strict violation. This proves Theorem~\ref{four:th}.

\subsection{Interval arithmetic for the four-dimensional estimates}\label{four:arith}
The accompanying file \program{} runs with Python 3.10 or later and uses only the standard library. From its directory run
\begin{verbatim}
python3 sausage4_short_verify.py
\end{verbatim}
All terminating decimal thresholds in the text denote rationals. Angles in degrees are multiples of $\frac{\pi}{180}$. The code represents interval endpoints by integers with denominator $10^{14}$. Each operation rounds the lower endpoint down and the upper endpoint up. Intermediate products use Python's arbitrary-precision integers. Stored magnitudes are capped at $90000$. Strict comparisons require disjoint intervals. The guard \texttt{ck} remains active with \mbox{\texttt{python3 -O}}.

\begin{description}
\item[Elementary functions.] The interval for $\pi$ is checked using Machin's identity at higher precision. For each arctangent the first 16 alternating series terms have total integer truncation error at most 16 units at scale $10^{21}$, and the next term bounds the tail. Sine and cosine are evaluated at the rational midpoint through degree 33 or 32, using the next term as bounded by $10^{-14}$ when $x^2<11$, and the radius is added by the Lipschitz bound. Square roots use \texttt{math.isqrt} with both bounds checked by squaring. Inverse cap areas and inverse sines use floating point only to propose endpoints, which are certified by forward interval comparisons or range bounds. The root calculation for $\widehat r_n$ checks both final endpoints.
\item[Lens boxes.] The variables $D_i,D_j$ run independently from 0 to $\frac{\pi}{12}$. Endpoints of the inverse cap equation enclose $x_i,x_j$ by monotonicity. Where the cap volume is extremely small, a direct upper bracket is used. A box may pass by disjointness or by an upper estimate using the largest radii and least separation. On boxes entirely in the overlap region one may also bound
\[
 f=\ell w_i w_j - L(x_i,x_j,\frac{\pi}{3}-D_i-D_j)
\]
by the mean value estimate from its midpoint, using interval gradients on the entire box. Here
\[
 x'_i=\frac{w'_i(C(\theta)+\frac{\ell(1-2w_i)}{2})}{c(x_i)} .
\]
On boxes touching $(0,0)$ with both partials positive it suffices to use $f(0,0)=0$. Otherwise the longer coordinate is bisected. The one-dimensional check of $x_i\le\theta-2D_i$ uses the same endpoint or derivative logic. A failed depth bound stops the program.
\item[Other comparisons.] \texttt{flux}, \texttt{smalltests}, \texttt{highdegree}, \texttt{checkCoverage} and \texttt{global\_checks} correspond respectively to truncation, the azimuth and small-chain estimates, angular degree, area enlargement, and the five finite rows plus the large-$n$ comparison. Only the weighted lens and shrinkage estimates need adaptive interval subdivision. The diagnostic labelled \texttt{Small} gives the quadratic endpoint before the $\frac{3}{4}$ discount. The pass test includes that discount. The checker covers the stated numerical reductions only. In particular it does not recheck the cell inequalities in \cite{Li}.
\end{description}

\section*{Declaration of Generative AI Use}
The author proposed the idea of establishing finite local
balance theorems in four and higher dimensions and using
them to prove the strong sausage conjecture in higher
dimensions. GPT-6.3 Astra (OpenAI) formulated the main
theorems, developed new mathematical ideas, and completed
the principal proofs. In the course of this research,
GPT-6.3 Astra also discovered that the spherical flux
method developed in the author's earlier work~\cite{LiuS}
could be adapted to yield a new, purely analytic proof
of the ordinary sausage conjecture in every dimension
$d\ge5$.

At the time of writing, the author does not yet fully
understand the mathematical ideas and methods underlying
the proofs presented in this paper.

\section*{Formal Verification}
This paper presents a computer-assisted proof in natural language. Formal verification in Lean 4 will require additional time. Once completed, the Lean 4 formalization will be made publicly available at \url{https://github.com/Zihan-Liu-CNU/Strong-Sausage-4D-and-Higher}.

\pdfbookmark[1]{References}{refs}

\end{document}